\documentclass[12pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx,booktabs,placeins}
\usepackage[bottom]{footmisc}
\usepackage[affil-it]{authblk}
\usepackage[backend=biber,style=alphabetic,sorting=nyt,maxnames=99,
  giveninits=true,doi=true,url=false,isbn=false,eprint=true]{biblatex}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\newcommand{\E}{\mathbb E}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\hypersetup{pdftitle={Spectral Fluctuations and Occupation Memory in the Mass-Deformed SYK Model},pdfauthor={Zhenyu Sun}}
\title{Spectral Fluctuations and Occupation Memory\\in the Mass-Deformed SYK Model}
\author{Zhenyu Sun}
\date{November 19, 2026}
\begin{document}
\maketitle
\begin{abstract}
In the mass-deformed Sachdev--Ye--Kitaev model, fluctuations in the
norms of the quadratic and quartic couplings change both the spectral
width and the effective deformation. Fixing these norms removes the
order-$t^4$ variance of the normalized, unfiltered trace. At fixed even
$N\geq14$ we compute the surviving $t^6$ coefficient and the $t^8$
coefficient at the quadratic endpoint. Nested sampling at $N=14,18$
gives a positive estimate of the radius-averaged directional fourth
cumulant of the filtered trace at $\kappa=4$ and $t=4,16$. Radial
averaging gives a convolution in log coupling for scale-invariant
observables, with a derivative bound sharp over all bounded responses.
For the fixed-radius spacing ratio, the half-response coupling increases from
$8.46$ at $N=10$ to $29.29$ at $N=22$.

For quadratic normal-mode charges, dephasing determines the conserved
weight, and two exact frequency moments bound the Laplace-averaged
inelastic memory. In an isolated-pair ensemble with a regular
detuning density at resonance, the mean elastic deficit is asymptotic
to a constant times $\kappa^{-1}$. The inelastic curvature time
grows as $\kappa^{1/2}$, while the time to a fixed fractional loss
is of order $\kappa$. In the full model at $N=22$, summing the pair
contributions gives $97.1\%$ of the measured elastic deficit at
$\kappa=2048$. At $\kappa=64$ the normalized inelastic memory differs
from the pair prediction by about $0.20$ at an intermediate time.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:introduction}

The mass-deformed Sachdev--Ye--Kitaev (SYK) Hamiltonian interpolates
between random quartic and quadratic interactions. Even when the
relative strength of the two interactions is fixed in the ensemble,
each realization has its own spectral width and effective coupling.
How much of the variation in a spectral trace comes from these two
quantities? A second question arises near the quadratic limit, where
the occupations of the quadratic normal modes are almost conserved:
how long does the part of a charge orthogonal to its conserved
component retain memory?

Level statistics and out-of-time-order correlators probe the
chaotic--integrable crossover \cite{GarciaGarcia2018}. Unfolded and
energy-filtered spectral form factors detect changes on different
coupling scales \cite{Nosaka2018}, and even the quadratic model
exhibits an exponential ramp \cite{Winer2020}. In the quartic model,
fluctuations of the overall density and its smooth modes contribute to
long-range spectral correlations \cite{JiaVerbaarschot2020,Berkooz2021}.
Higher moments of the spectral form factor also depend on fluctuations
near the spectral edge \cite{LegramandiTalwar2025}. These results make
the choice of energy filter and the information held fixed important
for interpreting a measured fourth cumulant.

\subsection{Spectral fluctuations at fixed coupling norms}

Write $H_\kappa=(A+\kappa B)/\sqrt{1+\kappa^2}$, with quartic
part $A$ and quadratic part $B$. Let $R_4$ and $R_2$ denote the
norms of their Gaussian coefficient vectors in units of their
root-mean-square norms. The fixed-radius Hamiltonian $H_u^\circ$
uses the same directions and unit radii. Sample by sample,
\[
 H_\kappa=s_\kappa H^\circ_{\kappa R_2/R_4},\qquad
 s_\kappa^2=\frac{R_4^2+\kappa^2 R_2^2}{1+\kappa^2}.
\]
Dividing by $s_\kappa$ removes the change of width. The shift
$\eta=\log(R_2/R_4)$ in log coupling remains. For scale-invariant
observables this gives a convolution with a known density.
Its score, the logarithmic derivative of that density, expresses
the slope of the ensemble response in terms of radial fluctuations
at fixed directions (Theorem~\ref{thm:radial-susceptibility}).

For the unfiltered trace, the random width accounts for the order-$t^4$
variance. Once the radii are fixed, two uncorrelated cubic Clifford
invariants determine the $t^6$ coefficient for even $N\geq14$.
At the quadratic endpoint the cubic trace vanishes and the variance
starts at order $t^8$. Both coefficients enter the limit
$t=\theta/\kappa$, $\kappa\to\infty$, at fixed $N$.
For a filtered trace, the energy window alone can produce variance at
$t=0$. We estimate its fourth cumulant by sampling independent angular
directions at each of 192 radius pairs across two sizes. At $\kappa=4$
and $t=4,16$, the pointwise 95\% intervals for the mean conditional fourth cumulant lie above zero at both sizes. A separate regression on
the third through sixth spectral moments explains about $84\%$ and
$89\%$ of the held-out filtered-trace variance at $t=0$ and $\kappa=4$ for $N=14,18$, respectively.
Its residual measures the error of that particular predictor.

For the central adjacent-gap ratio, we normalize the crossover by
the measured quartic and quadratic endpoints. On the refined grid,
the fixed-radius half-response couplings are $8.46,11.85,20.45,29.29$
at $N=10,14,18,22$. The interquartile width in log coupling grows
from $0.905$ to $1.333$ between $N=10$ and $18$. At $N=22$ it is
$1.339$, and the interval for the last width difference includes zero.

\subsection{Charge memory near the quadratic limit}

A charge autocorrelation also depends on transition matrix elements.
Fock-space models relate eigenstate structure to spectral statistics
\cite{Monteiro2021}. Delayed thermalization has been observed in
mass-deformed SYK \cite{Nandy2022}, and finite-size prethermalization
in a number-conserving complex-fermion variant \cite{DieplingerBera2023}.
We follow the occupations of the quadratic normal modes in one parity
block. Projection onto the Hamiltonian gives one conserved component
\cite{Mazur1969,Suzuki1971}. Projection onto all energy-diagonal
blocks gives the full time-averaged weight. After subtracting this
weight, the second and fourth frequency moments bound the
exponentially averaged memory.

Near a resonance, a small quartic matrix element can mix two
occupations strongly enough to invalidate a fixed-sample perturbation
expansion. We solve the isolated-pair problem and average over a
detuning distribution under explicit hypotheses. Its normalized
inelastic curvature time is of order $\sqrt\kappa$, while the first
loss of any fixed fraction between zero and one takes time of order
$\kappa$. We compare the sum of the pair predictions with full-model
dephasing and dynamics on 672 disorder realizations. At $N=22$, the
predicted fraction of the elastic deficit increases from $0.886$ at
$\kappa=64$ to $0.971$ at $\kappa=2048$. The dynamical comparison at
$\kappa=64$ still shows a discrepancy of $0.20$ on the sampled time grid.

Appendices~\ref{sec:conditional_states}
and~\ref{app:lanczos_stability} give Haar-state references and
finite-depth Lanczos estimates for comparing different choices of
initial state. This dependence on the state is relevant to Krylov
diagnostics of deformed SYK and quantum chaos
\cite{Baggioli2025,Chapman2025,Chen2025,Balasubramanian2025,Huh2024,Erdmenger2026}.

\section{Model and spectral observables}\label{sec:model}

\subsection{Clifford normalization and symmetry blocks}

Let \(N\geq10\) be even, and let
\[
 \{\chi_i,\chi_j\}=\delta_{ij},\qquad \chi_i^\dagger=\chi_i.
\]
The full Hilbert space has dimension \(2^{N/2}\). Fermion parity is
\[
 \mathcal P=(-2i)^{N/2}\chi_1\cdots\chi_N,
 \qquad P_\pm=(I\pm\mathcal P)/2 .
\]
Both interaction terms preserve the two parity blocks. We work in one block of dimension \(D=2^{N/2-1}\), with
\[
 \Tr_D=\text{ordinary block trace},\qquad
 \tr_D=D^{-1}\Tr_D,\qquad
 \|X\|_{\mathrm{HS}}^2=\tr_D(X^\dagger X).
\]
For increasing index sets define the Hermitian involutions
\[
 \Gamma_I^{(4)}=4\prod_{i\in I}\chi_i,\qquad |I|=4,
 \qquad
 \Gamma_J^{(2)}=2i\prod_{j\in J}\chi_j,\qquad |J|=2 .
\]
Products within either degree and between the two degrees have normalized block trace zero unless the two monomials coincide. Indeed, their symmetric difference has degree at most eight, and a nonidentity Clifford monomial has zero full trace. Its block trace can differ only when multiplication by \(\mathcal P\) makes it the identity, which would require a symmetric difference of size \(N\). Thus these monomials are orthonormal in either parity block.

With the independent standard Gaussian coefficients in
\eqref{eq:gaussian-coordinates}, define
\begin{equation}
 H_\kappa=\frac{A+\kappa B}{\sqrt{1+\kappa^2}},
 \qquad 0\leq\kappa<\infty,\qquad H_\infty=B.
 \label{eq:model-hamiltonian}
\end{equation}
The normalization gives \(\E\tr_D A^2=\E\tr_D B^2=1\).
It is an ensemble normalization, leaving individual widths random.

For comparison with the conventional bare couplings
\[
 H_4^{(0)}=\sum_{i<j<k<l}J_{ijkl}\chi_i\chi_j\chi_k\chi_l,
 \quad
 H_2^{(0)}=i\sum_{i<j}K_{ij}\chi_i\chi_j,
\]
with \(\E J_{ijkl}^2=6J^2/N^3\) and \(\E K_{ij}^2=K^2/N\), the corresponding ensemble rms widths are
\begin{equation}
 v_4^2=\frac{J^2(N-1)(N-2)(N-3)}{64N^2},
 \qquad
 v_2^2=\frac{K^2(N-1)}8.
 \label{eq:bare-widths}
\end{equation}
Our \(A,B\) have the same joint law as \(H_4^{(0)}/v_4,H_2^{(0)}/v_2\). Consequently,
\[
 H_\kappa
 =\frac{H_4^{(0)}+\kappa_{\mathrm{bare}}H_2^{(0)}}
 {v_4\sqrt{1+\kappa^2}},
 \qquad
 \kappa_{\mathrm{bare}}=\kappa v_4/v_2.
\]
Times and temperatures must be converted by the same overall energy factor.

At \(\kappa=0\), the familiar \(N\bmod8\) classification gives GOE, GUE, GSE, and GUE for \(N\bmod8=0,2,4,6\), respectively, in the symmetry-resolved blocks \cite{YouLudwigXu2017}. The Clifford antiunitary \(\mathsf T\) satisfies
\[
 \mathsf T A\mathsf T^{-1}=A,\qquad
 \mathsf T B\mathsf T^{-1}=-B .
\]
It maps \(H_\kappa\) to \(H_{-\kappa}\), so it is generally not a symmetry of a fixed nonzero-\(\kappa\) sample. The classes \(N\bmod8=0,4\) therefore have an additional symmetry crossover; protected quartic-endpoint doublets must not be removed after they split \cite{Nosaka2018}. The numerical sizes \(10,14,18,22\) all have a GUE quartic block and avoid that extra crossover. This symmetry classification specifies the chaotic reference class, not the actual level statistics of every deformed sample.

\subsection{Windows, traces, and reference quantities}

For ordered block eigenvalues \(E_1\leq\cdots\leq E_D\), define
\[
 r_j=\frac{\min(E_{j+1}-E_j,E_j-E_{j-1})}
 {\max(E_{j+1}-E_j,E_j-E_{j-1})}.
\]
All three levels must lie in the chosen window. We average first within a sample and then over independent disorder samples. The principal numerical window is the central half by rank. It is invariant under an overall positive energy rescaling. Atas et al. give reference distributions for spacing ratios \cite{Atas2013}. A finite-size comparison also depends on the window and symmetry block.

For a nonnegative spectral filter, the amplitude and its connected form factor are
\begin{equation}
 Z_f(t)=\Tr_D[f(H)e^{-itH}],\qquad
 K_f^c(t)=\frac{\Var_{\mathbb C}Z_f(t)}
 {\E\Tr_D f(H)^2}.
 \label{eq:connected-filtered-sff}
\end{equation}
The denominator is a population mean. This convention is kept fixed when taking higher moments. A physical Gaussian filter is \(f(E)=\exp[-E^2/(2\sigma_f^2)]\); a sample-width filter instead uses \(f(H/s_\kappa)\). Equations~\eqref{eq:radial-filtered-amplitude} and
\eqref{eq:st-radial-conditional-law} specify their different radial transformations.

Long-range comparisons can use unfolded coordinates \(x_j=\overline{\mathcal N}(E_j)\), provided the smooth counting function and its fitting scale are fixed independently of the claimed crossover. Number-variance centers are sampled independently of the eigenvalues, and the expected local count is retained if the unfolded mean density is not constant. Proposition~\ref{prop:st-finite-window} gives the finite-window relation to spectral covariance. Our numerical results below avoid fitting a Thouless time and require no unfolding.

The exact quadratic trace provides another reference. In normal modes,
\[
 B=\sum_{a=1}^{N/2}\epsilon_a(n_a-\tfrac12).
\]
With parity orientation fixed consistently, its block traces are
\begin{equation}
 Z_\pm(t)=\frac12\left[
 \prod_a2\cos\frac{\epsilon_at}{2}
 \ \pm\ \prod_a2i\sin\frac{\epsilon_at}{2}\right].
 \label{eq:quadratic-parity-trace}
\end{equation}
This follows by inserting \(P_\pm\) and factorizing the occupation sums.
For \(f_{\mu,\Delta}(E)=\exp[-(E-\mu)^2/(2\Delta^2)]\),
\begin{equation}
 Z_{\pm,f}(t)=
 \frac{\Delta}{\sqrt{2\pi}}
 \int_{\mathbb R}e^{-\Delta^2u^2/2+i\mu u}Z_\pm(t+u)\,du.
 \label{eq:quadratic-gaussian-convolution}
\end{equation}
The Fourier representation of the Gaussian proves this identity by interchanging the finite spectral sum with the integral. The orientation sign in \eqref{eq:quadratic-parity-trace} changes if the normal-mode transformation reverses parity orientation. It has no effect on the full-space factorization, but it must be retained when assigning block labels.

\section{Radial disorder and the effective interaction}\label{sec:radial}

The coefficients of a Gaussian Hamiltonian fluctuate both in direction and in length. In a homogeneous SYK ensemble the latter changes the overall energy scale. With two interaction orders, the two lengths also change their relative strength. This distinction remains relevant after each spectrum is divided by its own standard deviation.

\subsection{Exact change of variables}

Put \(d_q=\binom Nq\), and write
\begin{equation}
 A=\frac1{\sqrt{d_4}}\sum_{|I|=4}g_I\Gamma_I^{(4)},\qquad
 B=\frac1{\sqrt{d_2}}\sum_{|J|=2}h_J\Gamma_J^{(2)},
 \label{eq:gaussian-coordinates}
\end{equation}
where all \(g_I,h_J\) are independent standard real Gaussians. The Clifford monomials and the normalized block trace \(\tr_D\) are specified in Section~\ref{sec:model}.
Define
\begin{equation}
 R_4^2=\frac1{d_4}\sum_I g_I^2,\quad
 R_2^2=\frac1{d_2}\sum_J h_J^2,\quad
 A^\circ=A/R_4,\quad B^\circ=B/R_2,
 \quad
 H^\circ_u=\frac{A^\circ+uB^\circ}{\sqrt{1+u^2}} .
 \label{eq:radial-definitions}
\end{equation}
All radii are positive almost surely. The superscript \(\circ\) denotes the ensemble in which the two coupling vectors have fixed lengths.

\begin{theorem}[Radial representation]\label{thm:radial-disorder}
Let \(N\geq10\) be even, and fix one parity block. The pair \((R_4,R_2)\) is independent of \((A^\circ,B^\circ)\), and
\[
 d_qR_q^2\sim\chi^2_{d_q},\qquad q=2,4,
\]
independently. For every realization with positive radii, an event of probability one, and \(0\leq\kappa<\infty\),
\begin{equation}
 s_\kappa^2:=\tr_D H_\kappa^2
 =\frac{R_4^2+\kappa^2R_2^2}{1+\kappa^2},\qquad
 H_\kappa=s_\kappa H^\circ_{u_\kappa},\qquad
 u_\kappa=\kappa R_2/R_4 .
 \label{eq:radial-identity}
\end{equation}
In particular, dividing by the sample width removes \(s_\kappa\) and leaves the random effective coupling \(u_\kappa\).
\end{theorem}
\begin{proof}
Gaussian polar coordinates make each radius independent of its uniformly distributed direction on the corresponding Euclidean sphere. Independence between the two coupling families gives the joint assertion. Orthogonality of the degree-two and degree-four Clifford monomials in the block implies
\(\tr_D A^2=R_4^2\), \(\tr_D B^2=R_2^2\), and \(\tr_D AB=0\). This proves the first identity. Substitution of \(A=R_4A^\circ\) and \(B=R_2B^\circ\), followed by division by
\(\sqrt{R_4^2+\kappa^2R_2^2}\), gives the remaining identities.
\end{proof}

The restriction on \(N\) ensures blockwise orthogonality without exceptional complementary Clifford monomials. The full-space version only requires the corresponding full-space trace identities. At the endpoints, \(H_0=R_4A^\circ\) and \(H_\infty=R_2B^\circ\).

For a deterministic filter \(f:\mathbb R\to\mathbb C\), introduce the sample-width-filtered amplitude
\begin{equation}
 Z_{\kappa,f}^{\mathrm{sw}}(t)
 =\Tr_D\!\left[f(H_\kappa/s_\kappa)e^{-itH_\kappa}\right],
 \qquad
 Z_{u,f}^{\circ}(t)
 =\Tr_D\!\left[f(H^\circ_u)e^{-itH^\circ_u}\right].
\end{equation}
The sample identity is
\begin{equation}
 Z_{\kappa,f}^{\mathrm{sw}}(t)
 =Z_{u_\kappa,f}^{\circ}(s_\kappa t).
 \label{eq:radial-filtered-amplitude}
\end{equation}
For a fixed physical-energy filter, the corresponding identity instead uses
\(f_s(E)=f(s_\kappa E)\) on the right-hand side. Thus the filter convention and the time convention enter separately. Appendix~\ref{sec:numerics} uses a fixed physical-energy Gaussian filter and also records unfiltered short-time amplitudes.

\subsection{An exact smoothing law for crossover curves}

An observable \(O(H)\) is scale invariant if \(O(cH)=O(H)\) for \(c>0\). Spacing ratios and spectral statistics defined by scale-equivariant unfolding have this property. A fixed physical-energy window generally does not. For \(x\in\mathbb R\), set
\[
 F_{\mathrm G}(x)=\E O(H_{e^x}),\qquad
 F_\circ(x)=\E_\circ O(H^\circ_{e^x}),\qquad
 \eta=\log R_2-\log R_4 .
\]

\begin{theorem}[Random-coupling convolution]\label{thm:radial-convolution}
Whenever the displayed expectations exist,
\begin{equation}
 F_{\mathrm G}(x)=\E_\eta F_\circ(x+\eta).
 \label{eq:radial-convolution}
\end{equation}
The same \(\eta\) shifts the entire logarithmic-coupling curve of a paired sample. With the analytic logarithm chosen to vanish at zero, its cumulant generating function is
\begin{align}
 \log\E e^{z\eta}
 ={}&\frac z2\log\frac{d_4}{d_2}
 +\log\frac{\Gamma((d_2+z)/2)}{\Gamma(d_2/2)}
 +\log\frac{\Gamma((d_4-z)/2)}{\Gamma(d_4/2)},\nonumber\\[-2mm]
 &\hspace{45mm} -d_2<\operatorname{Re}z<d_4 .
 \label{eq:radial-cgf}
\end{align}
Writing \(\psi\) and \(\psi_1\) for the digamma and trigamma functions,
\begin{align}
 m_\eta&:=\E\eta
 =\frac12\left[
 \psi(d_2/2)-\log(d_2/2)
 -\psi(d_4/2)+\log(d_4/2)\right],\label{eq:eta-mean}\\
 v_\eta&:=\Var(\eta)
 =\frac14\left[\psi_1(d_2/2)+\psi_1(d_4/2)\right].
 \label{eq:eta-variance}
\end{align}
If \(F_\circ\in C^2(\mathbb R)\) has bounded second derivative, then
\begin{equation}
 \sup_x\left|F_{\mathrm G}(x)-F_\circ(x+m_\eta)\right|
 \leq\frac12v_\eta\|F_\circ''\|_\infty.
 \label{eq:radial-curvature-bound}
\end{equation}
Moreover, convolution in \eqref{eq:radial-convolution} is injective on integrable response curves.
\end{theorem}
\begin{proof}
Scale invariance and Theorem~\ref{thm:radial-disorder} give
\(O(H_{e^x})=O(H^\circ_{e^{x+\eta}})\). Conditioning on the independent radii proves \eqref{eq:radial-convolution}.
For \(R_q^2\sim\operatorname{Gamma}(d_q/2,2/d_q)\),
\[
 \E R_q^z=(2/d_q)^{z/2}
 \frac{\Gamma((d_q+z)/2)}{\Gamma(d_q/2)},\qquad
 \operatorname{Re}z>-d_q.
\]
Multiplying \(\E R_2^z\) and \(\E R_4^{-z}\) proves
\eqref{eq:radial-cgf}; differentiating at zero proves
\eqref{eq:eta-mean}--\eqref{eq:eta-variance}.
Taylor's theorem about \(x+m_\eta\), followed by expectation, gives
\eqref{eq:radial-curvature-bound}; the linear term has zero expectation.
Finally, the characteristic function \(\E e^{i\omega\eta}\) is a product of gamma factors and a nonzero phase. The gamma function has no zeros and has no poles at the arguments occurring here. The multiplier is therefore nonzero for every real \(\omega\). Fourier transformation and uniqueness of the Fourier transform on \(L^1\) prove injectivity.
\end{proof}

Injectivity concerns exact response curves over the whole real line. It does not provide a stable numerical deconvolution from finitely many noisy values. For a bounded, locally absolutely continuous crossover curve with derivative in \(L^1(\mathbb R)\), the same Fourier argument applies to that derivative; a specified endpoint limit fixes the integration constant.
The size of the random displacement is
\begin{equation}
 v_\eta=\frac1{2d_2}+\frac1{2d_4}
 +O(d_2^{-2}+d_4^{-2})
 =N^{-2}+O(N^{-3}).
 \label{eq:eta-asymptotics}
\end{equation}
Consequently, the rms displacement in \(\log\kappa\) is of order \(N^{-1}\). This term is fixed by the coupling ensemble and can be separated from the directional spectral response.

\section{Radial fluctuations and spectral cumulants}
\label{sec:spectral-cumulants}

The radial representation of Theorem~\ref{thm:radial-disorder}
distinguishes fluctuations of the coupling norms from fluctuations of
their directions.  This distinction extends to the full distribution of
a filtered spectral trace.  We give exact second- and fourth-order
identities for this extension, together with finite-sample estimators.
The underlying Gaussian and cumulant identities are classical
\cite{Isserlis1918,Brillinger1969,Speed1986}; their role here is to
separate specific sources of fluctuations in the deformed SYK ensemble.

\subsection{Conditional covariance and fourth cumulants}
\label{subsec:conditional-spectral-cumulants}

Let
\begin{equation}
 Z(t)=\sum_{\alpha=1}^{D} f_\alpha e^{-itE_\alpha},
 \qquad 0\leq f_\alpha\leq1,
 \label{eq:st-filtered-trace}
\end{equation}
in a fixed parity block.  The weights may depend measurably on the
sample, as they do for windows defined using the sample center and
width.  Consequently all moments used below exist at finite $D$.
An overall deterministic normalization of $Z$ does not affect the
normalized quantities defined below.

For a centered complex random field $Y(t)$, define its covariance and
pseudocovariance by
\begin{align}
 C_Y(t,u)&=\mathbb E[Y(t)\overline{Y(u)}],
 &
 P_Y(t,u)&=\mathbb E[Y(t)Y(u)].
 \label{eq:st-covariance-pseudocovariance}
\end{align}
The fourth joint amplitude cumulant associated with the two intensities is
\begin{align}
 Q_Y(t,u)
 ={}&\mathbb E[|Y(t)|^2|Y(u)|^2]
       -C_Y(t,t)C_Y(u,u)\nonumber\\
    &\hspace{8mm}-|C_Y(t,u)|^2-|P_Y(t,u)|^2 .
 \label{eq:st-two-time-cumulant}
\end{align}
In particular,
\begin{equation}
 Q_Y(t,t)=\mathbb E|Y(t)|^4-2C_Y(t,t)^2-|P_Y(t,t)|^2.
 \label{eq:st-diagonal-cumulant}
\end{equation}
The pseudocovariance is needed even at infinite temperature: a complex
trace need not have a circularly symmetric distribution.  For every
centered jointly complex Gaussian field, including a noncircular one,
the real Gaussian pairing formula gives $Q_Y(t,u)=0$.
Vanishing of the fourth cumulants is a necessary condition for this Gaussian
description, and does not characterize the whole distribution.

Let $\mathcal G$ be a sub-$\sigma$-algebra representing specified
coarse information about a disorder realization, and set
\begin{equation}
 m_{\mathcal G}(t)=\mathbb E[Z(t)\mid\mathcal G],
 \qquad R(t)=Z(t)-m_{\mathcal G}(t).
 \label{eq:st-conditional-residual}
\end{equation}
Define the random conditional quantities
\begin{align}
 C_{\mathcal G}(t,u)&=\mathbb E[R(t)\overline{R(u)}\mid\mathcal G],\nonumber\\
 P_{\mathcal G}(t,u)&=\mathbb E[R(t)R(u)\mid\mathcal G],
 \qquad c_{\mathcal G}(t)=C_{\mathcal G}(t,t),\nonumber\\
 Q_{\mathcal G}(t,u)
 &=
 \mathbb E[|R(t)|^2|R(u)|^2\mid\mathcal G]
 -c_{\mathcal G}(t)c_{\mathcal G}(u)\nonumber\\
 &\quad -|C_{\mathcal G}(t,u)|^2-|P_{\mathcal G}(t,u)|^2 .
 \label{eq:st-conditional-moments}
\end{align}
For a complex random variable $V$, write
$\operatorname{Var}_{\mathbb C}(V)
=\mathbb E|V-\mathbb EV|^2$.

\begin{theorem}[Conditional decomposition of spectral fluctuations]
\label{thm:st-conditional-decomposition}
Suppose $Z(t)$ and $Z(u)$ have finite fourth moments.  Then
\begin{align}
 C_R(t,u)&=\mathbb E C_{\mathcal G}(t,u),
 &
 P_R(t,u)&=\mathbb E P_{\mathcal G}(t,u),
 \label{eq:st-conditional-second-order}\\
 Q_R(t,u)
 ={}&\mathbb E Q_{\mathcal G}(t,u)
 +\operatorname{Cov}\bigl(c_{\mathcal G}(t),c_{\mathcal G}(u)\bigr)
 \nonumber\\
 &+\operatorname{Var}_{\mathbb C}\bigl(C_{\mathcal G}(t,u)\bigr)
 +\operatorname{Var}_{\mathbb C}\bigl(P_{\mathcal G}(t,u)\bigr).
 \label{eq:st-conditional-fourth-order}
\end{align}
At equal times this becomes
\begin{equation}
 Q_R(t,t)
 =
 \mathbb E Q_{\mathcal G}(t,t)
 +2\operatorname{Var}\bigl(c_{\mathcal G}(t)\bigr)
 +\operatorname{Var}_{\mathbb C}\bigl(P_{\mathcal G}(t,t)\bigr).
 \label{eq:st-conditional-fourth-diagonal}
\end{equation}
\end{theorem}

\begin{proof}
The tower property gives~\eqref{eq:st-conditional-second-order}.
Taking expectations in the definition of $Q_{\mathcal G}$ yields
\begin{align*}
 \mathbb E[|R(t)|^2|R(u)|^2]
 ={}&\mathbb E Q_{\mathcal G}(t,u)
   +\mathbb E[c_{\mathcal G}(t)c_{\mathcal G}(u)]\\
 &+\mathbb E|C_{\mathcal G}(t,u)|^2
   +\mathbb E|P_{\mathcal G}(t,u)|^2 .
\end{align*}
Subtract the three products in~\eqref{eq:st-two-time-cumulant},
using~\eqref{eq:st-conditional-second-order}.  The resulting differences
are exactly the covariance and the two complex variances
in~\eqref{eq:st-conditional-fourth-order}.  At $t=u$, the covariance
term and the variance of $C_{\mathcal G}(t,t)$ coincide.
\end{proof}

The theorem separates a conditional fourth cumulant from the effect of
mixing conditional second moments.  If the conditional field is
Gaussian, then $Q_{\mathcal G}=0$, but $Q_R(t,t)$ can be positive.
Conversely, $Q_R(t,t)<0$ excludes every description of $R(t)$ as a
mixture of centered complex Gaussians with the stated conditioning.
This one-sided statement concerns equal times; the covariance term in
\eqref{eq:st-conditional-fourth-order} can be negative for $t\neq u$.
For a finite-dimensional random-matrix reference ensemble, its own
fourth cumulant is retained when making numerical comparisons.

\begin{corollary}[Radial specialization]
\label{cor:st-radial-cumulants}
Assume the radial representation
\begin{equation}
 H_\kappa=s_\kappa H^\circ_{u_\kappa},
 \qquad
 u_\kappa=\kappa R_2/R_4,
 \label{eq:st-radial-representation}
\end{equation}
of Theorem~\ref{thm:radial-disorder}, where the directions defining
$H^\circ$ are independent of $(R_2,R_4)$. Suppose both ensembles use the same
measurable weight function of the ordered spectrum, with auxiliary
parameters fixed. The function has no additional explicit dependence on
the nominal coupling or the radii and is invariant under a common positive
rescaling of all energies. Let
$C^\circ,P^\circ,Q^\circ$ be the centered directional-ensemble
quantities at a fixed deformation parameter.  With
$\mathcal G=\sigma(R_2,R_4)$, the conditional quantities in
Theorem~\ref{thm:st-conditional-decomposition} are exactly
\begin{align}
 C_{\mathcal G}(t,u)
 &=C^\circ(s_\kappa t,s_\kappa u;u_\kappa),\nonumber\\
 P_{\mathcal G}(t,u)
 &=P^\circ(s_\kappa t,s_\kappa u;u_\kappa),\nonumber\\
 Q_{\mathcal G}(t,u)
 &=Q^\circ(s_\kappa t,s_\kappa u;u_\kappa).
 \label{eq:st-radial-conditional-law}
\end{align}
In particular,
\begin{align}
 Q_R(t,t)
 ={}&
 \mathbb E Q^\circ(s_\kappa t,s_\kappa t;u_\kappa)
 \nonumber\\
 &+2\operatorname{Var}
   \bigl(C^\circ(s_\kappa t,s_\kappa t;u_\kappa)\bigr)
 \nonumber\\
 &+\operatorname{Var}_{\mathbb C}
   \bigl(P^\circ(s_\kappa t,s_\kappa t;u_\kappa)\bigr).
 \label{eq:st-exact-radial-fourth}
\end{align}
\end{corollary}

\begin{proof}
Multiplication of $H^\circ_{u_\kappa}$ by $s_\kappa>0$
multiplies every eigenvalue by $s_\kappa$ and preserves each weight
under the assumed window rule.  Hence
$Z_\kappa(t)=Z^\circ_{u_\kappa}(s_\kappa t)$ for each
realization.  Conditional on the radii, the only randomness is the
independent directional randomness.  This proves
\eqref{eq:st-radial-conditional-law}; the final identity follows from
\eqref{eq:st-conditional-fourth-diagonal}.
\end{proof}

Equation~\eqref{eq:st-exact-radial-fourth} is a finite-$N$ identity.
It involves both a random clock and a random effective deformation.
It assumes no Gaussian law for the directional SYK traces.
With a filter fixed in physical energy, the same statement holds after
replacing the directional filter $f(E)$ by $f(s_\kappa E)$.

\section{The leading fluctuation after radial conditioning}
\label{sec:directional-shorttime}

Fixing the coefficient radii removes the random quadratic spectral moment.
The next fluctuation is determined by a cubic Clifford invariant. Its
variance can be evaluated exactly, giving an analytic reference for the
directional ensemble before any unfolding or choice of an energy window.

\begin{theorem}[Directional cubic invariant]\label{thm:directional-cubic}
Let $N\geq14$ be even, and use one parity block. For independent uniform
coefficient directions $A^\circ$ and $B^\circ$, define
\[
 X=\tr_D[(A^\circ)^3],\qquad
 Y=\tr_D\!\left[A^\circ(B^\circ)^2\right],\qquad
 a_N=\frac{540\binom N6}{d_4(d_4+2)(d_4+4)},\qquad
 b_N=\frac{12}{d_2(d_2+2)}.
\]
Then $\tr_D[(A^\circ)^2B^\circ]=\tr_D[(B^\circ)^3]=0$ samplewise,
$\E X=\E Y=\E XY=0$, and
\begin{equation}
 \E X^2=a_N,\qquad \E Y^2=b_N,\qquad
 \Var_\circ\!\left(\tr_D[(H_u^\circ)^3]\right)
 =\frac{a_N+9u^4b_N}{(1+u^2)^3}.
 \label{eq:directional-cubic-variance}
\end{equation}
Consequently the normalized unfiltered trace satisfies
\begin{equation}
 C_z^\circ(t)
 =\frac{t^6}{36}\frac{a_N+9u^4b_N}{(1+u^2)^3}+O(t^8).
 \label{eq:directional-C6}
\end{equation}
\end{theorem}
\begin{proof}
Write $A^\circ=\sum_I u_I\Gamma_I^{(4)}$ and
$B^\circ=\sum_J v_J\Gamma_J^{(2)}$, where $u$ and $v$ are independent
uniform unit vectors. Products of total degree at most twelve have no
complementary contribution to the parity trace for $N\geq14$.
Thus the trace of three quartic monomials can be nonzero only if their
index sets satisfy $I\mathbin\triangle J=K$. The three sets are then
distinct, their pairwise intersections have size two, and their union has
six elements. Each six-element union has fifteen partitions into three
unordered pairs. The unions of pairs specify fifteen unordered triples
$\{I,J,K\}$. The three monomials commute pairwise, so all six orders in
the cubic trace have the same sign. Hence $X$ is a sum of
$15\binom N6$ distinct monomials of the form $\pm6u_Iu_Ju_K$.

The expectation of a product of two different such terms vanishes by
coordinate sign symmetry. For three different coordinates of a uniform
vector in $\mathbb R^{d_4}$,
\[
 \E(u_I^2u_J^2u_K^2)=\frac{1}{d_4(d_4+2)(d_4+4)}.
\]
This proves the formula for $a_N$. For each quartic index set, the
degree-four coefficient of $(B^\circ)^2$ is the sum over its three
pairings, with coefficients $\pm2v_Jv_L$. Distinct pairings have zero
cross expectation, giving squared mean $12/[d_2(d_2+2)]$ for that
coefficient. Averaging $u_Iu_K=\delta_{IK}/d_4$ then gives $\E Y^2=b_N$.

A degree-two coefficient in $(A^\circ)^2$ would require two quartic
sets to share three indices. Those monomials anticommute and cancel in
the square. The same argument excludes the degree-two coefficient of
$(B^\circ)^2$, proving the two vanishing traces. Oddness in $u$ gives
$\E X=\E Y=0$. In $XY$, the three different $u$ coordinates in a term
of $X$ cannot all be paired with the single extra coordinate from $Y$;
the fourth spherical moment therefore vanishes.
The cubic trace of $H_u^\circ$ is consequently
$(X+3u^2Y)/(1+u^2)^{3/2}$, proving
\eqref{eq:directional-cubic-variance}.
Finally, the centered trace has leading term
$it^3\tr_D[(H_u^\circ)^3]/6$. Its order-four term is real, so it has no
order-seven contribution to the modulus squared. Bounded fixed-radius
matrix norms justify the stated remainder.
\end{proof}

For fixed nonzero $u$, the mixed invariant controls the leading size
dependence: $a_N\sim10368N^{-6}$ and $b_N\sim48N^{-4}$. The two
numerator contributions in \eqref{eq:directional-cubic-variance} are
equal at
\begin{equation}
 u_3=\left(\frac{a_N}{9b_N}\right)^{1/4}
 \sim 24^{1/4}N^{-1/2}.
 \label{eq:directional-cubic-scale}
\end{equation}
This scale is a property of directional cubic-trace fluctuations. Its
constant differs from the width-fluctuation scale in
\eqref{eq:radial-crossover}. At the pure quadratic endpoint the cubic
trace vanishes identically and the $t^6$ coefficient is zero.

\subsection{A closed radial contribution to the residual fourth cumulant}

Let $\mathcal G=\sigma(R_4,R_2)$ and set
$\zeta(t)=z_\kappa(t)-\E[z_\kappa(t)\mid\mathcal G]$.
In this subsection $C_{\mathcal G,z}$, $P_{\mathcal G,z}$ and
$Q_{\mathcal G,z}$ denote the conditional cumulants of the normalized
unfiltered trace. The unconditional fourth cumulant of $\zeta$ is
$Q_{\zeta}$. This keeps the trace normalization separate from that of
the filtered amplitudes in Section~\ref{sec:spectral-cumulants}.

\begin{corollary}[Residual covariance mixing]\label{cor:directional-mixing}
Under the hypotheses of Theorem~\ref{thm:directional-cubic}, define
\begin{equation}
 V_3(R_4,R_2)
 =\frac{a_NR_4^6+9\kappa^4b_NR_4^2R_2^4}{(1+\kappa^2)^3}.
 \label{eq:conditional-V3}
\end{equation}
Then $\E[\tr_D(H_\kappa^3)\mid\mathcal G]=0$ and
$\Var(\tr_D(H_\kappa^3)\mid\mathcal G)=V_3$. In particular,
\begin{align}
 C_{\mathcal G,z}(t)&=\frac{t^6}{36}V_3+O(t^8),&
 P_{\mathcal G,z}(t)&=-\frac{t^6}{36}V_3+O(t^8),
 \label{eq:conditional-C6-P6}\\
 \E V_3&=
 \frac{540\binom N6/d_4^3+108\kappa^4/d_2^2}{(1+\kappa^2)^3},
 \label{eq:conditional-C6-average}\\
 Q_{\zeta}(t,t)-\E Q_{\mathcal G,z}(t,t)
 &=\frac{t^{12}}{432}\Var(V_3)+O(t^{14}).
 \label{eq:conditional-Q12-mixing}
\end{align}
The remainder in the first line is integrable over the radii to every
fixed finite power needed in the last line.
\end{corollary}
\begin{proof}
Substitution of $A=R_4A^\circ$ and $B=R_2B^\circ$ into the cubic trace
gives \eqref{eq:conditional-V3}. The leading centered amplitude is purely
imaginary, which accounts for the minus sign in the pseudocovariance.
The symmetry $(A^\circ,B^\circ)\mapsto(-A^\circ,-B^\circ)$ removes its
possible order-seven term. Gamma moments give
\eqref{eq:conditional-C6-average}. The equal-time conditional-cumulant
identity \eqref{eq:st-conditional-fourth-diagonal} gives
$Q_{\zeta}-\E Q_{\mathcal G,z}
=2\Var(C_{\mathcal G,z})+\Var_{\mathbb C}(P_{\mathcal G,z})$.
Inserting the first line yields $3t^{12}\Var(V_3)/36^2$.
Finite Gaussian matrix moments justify expectation of the Taylor
remainders; the same sign symmetry removes odd powers through order
thirteen.
\end{proof}

The coefficient in \eqref{eq:conditional-Q12-mixing} has a closed form.
Put $M_q(j)=\E(R_q^2)^j=\prod_{\ell=0}^{j-1}(1+2\ell/d_q)$,
$\alpha=a_N/(1+\kappa^2)^3$, and
$\beta=9\kappa^4b_N/(1+\kappa^2)^3$. Independence gives
\begin{align}
 \Var(V_3)={}&\alpha^2\{M_4(6)-M_4(3)^2\}\nonumber\\
 &+\beta^2\{M_4(2)M_2(4)-M_2(2)^2\}\nonumber\\
 &+2\alpha\beta M_2(2)\{M_4(4)-M_4(3)\}.
 \label{eq:conditional-V3-variance}
\end{align}
Thus even after subtracting the conditional mean, a calculable
fourth-order contribution remains from the varying conditional variance.
The nested experiment below measures the additional directional fourth
cumulant itself, including at times outside this Taylor expansion.

\subsection{Direct check from the cubic spectral moment}

The saved paired spectra give $\tr_D H^3$ without a time fit. We estimate
its second moment using its exact zero ensemble mean and resample
complete disorder draws 1,000 times. Figure~\ref{fig:directional-moments}
compares both predictions in
\eqref{eq:directional-cubic-variance} and
\eqref{eq:conditional-C6-average} with $4,096$ paired samples at $N=14$
and $1,024$ at $N=18$. The pure quadratic cubic trace is zero to numerical
precision and is excluded from the ratio plot. All finite-coupling
comparisons use the same samples as the original radius comparison;
they are a check of a new analytic coefficient, rather than additional
independent disorder data.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{figures/directional_moments.pdf}
\caption{Second moment of the cubic spectral trace divided by its exact
prediction. Error bars are pointwise 95\% whole-draw bootstrap intervals.
The fixed-radius prediction is \eqref{eq:directional-cubic-variance};
the Gaussian-radius prediction is \eqref{eq:conditional-C6-average}.
The latter is also the directional variance averaged over radii because
the conditional cubic mean vanishes.}
\label{fig:directional-moments}
\end{figure}

\section{Nested estimates of spectral cumulants}
\label{sec:conditional-results}

We now evaluate the conditional decomposition itself.  The coarse information
is exactly $\mathcal G=\sigma(R_2,R_4)$, and the remaining randomness is the
pair of independent coupling directions.  We retain the fixed physical-energy
filter $f(E)=\exp[-E^2/(2\sigma_f^2)]$, $\sigma_f=0.5$, and the unnormalized
trace in the even-parity block.  The sampled physical times are
\[
 0,\ 0.25,\ 0.5,\ 1,\ 2,\ 4,\ 8,\ 16,\ 32,\ 64,\ 128.
\]
The time variable is common to all samples.  Conditional on the radii, the
exact directional representation uses the time $s_\kappa t$, coupling
$u_\kappa=\kappa R_2/R_4$, and filter $f(s_\kappa E)$.  All three dependencies
are retained by directly diagonalizing the physical Hamiltonian.

\subsection{Independent outer blocks and unbiased component estimates}

At each size we draw independent pairs of radii.  At every pair, two independent
batches of angular Hamiltonians are generated.  The directions are independent
across outer blocks as well.  Within each inner draw the same directions are
used at $\kappa=0,4,\infty$ and at every time.  The sample counts are
\begin{center}
\begin{tabular}{rrrrr}
\toprule
$N$&Outer blocks $B$&Inner draws per batch $M$&Directional draws&Block spectra\\
\midrule
14&128&256&65,536&196,608\\
18&64&128&16,384&49,152\\
\bottomrule
\end{tabular}
\end{center}
These are 192 independent outer observations; conditional replicates sharing
a radial pair are retained as one cluster in unconditional inference.

Let $\widehat c_b^{(j)},\widehat p_b^{(j)},\widehat q_b^{(j)}$ be the
unbiased covariance, pseudocovariance, and fourth-cumulant estimates in batch
$j=1,2$ of outer block $b$.  They use
Theorem~\ref{thm:st-unbiased-cumulants}.  At a fixed time, write
$\langle v\rangle_B=B^{-1}\sum_bv_b$ and define
\begin{align}
 \widehat D&=\left\langle(\widehat q^{(1)}+\widehat q^{(2)})/2\right\rangle_B,
 &\widehat c_R&=\left\langle(\widehat c^{(1)}+\widehat c^{(2)})/2\right\rangle_B,\nonumber\\
 \widehat V_C
 &=\frac{B}{B-1}\left[
 \langle\widehat c^{(1)}\widehat c^{(2)}\rangle_B
 -\langle\widehat c^{(1)}\rangle_B\langle\widehat c^{(2)}\rangle_B\right],\nonumber\\
 \widehat V_P
 &=\frac{B}{B-1}\operatorname{Re}\left[
 \langle\widehat p^{(1)}\overline{\widehat p^{(2)}}\rangle_B
 -\langle\widehat p^{(1)}\rangle_B
     \overline{\langle\widehat p^{(2)}\rangle_B}\right],\nonumber\\
 \widehat Q_R&=\widehat D+2\widehat V_C+\widehat V_P.
 \label{eq:conditional-component-estimators}
\end{align}
Their expectations are respectively
$\mathbb E Q_{\mathcal G}$, $\mathbb E c_{\mathcal G}$,
$\operatorname{Var}(c_{\mathcal G})$,
$\operatorname{Var}_{\mathbb C}(P_{\mathcal G})$, and $Q_R$.
The proof is the independent-batch argument in
Proposition~\ref{prop:st-nested-estimation}.  The variance-component
estimators can be negative at finite sample size; we retain those values.

To estimate the globally centered cumulant $Q_Y$, independent products must
use distinct outer blocks.  The following construction uses all inner data
while preserving this requirement.  For the four labeled variables
$(X_1,X_2,X_3,X_4)=(Z,\overline Z,Z,\overline Z)$ and a nonempty subset
$A\subset\{1,2,3,4\}$, set
\[
 \widehat M_b(A)=\frac1{2M}\sum_{j=1}^{2M}\prod_{\ell\in A}X_{bj,\ell},
\]
where the inner observations are pooled from the two batches.  For a partition
$\pi=\{A_1,\ldots,A_r\}$, define
\[
 \widehat U_\pi=
 \frac{1}{B(B-1)\cdots(B-r+1)}
 \sum_{b_1,\ldots,b_r\ {\rm distinct}}
 \prod_{a=1}^r\widehat M_{b_a}(A_a).
\]

\begin{proposition}[Unconditional cumulants from independent outer blocks]
\label{prop:conditional-outer-cumulant}
For $B\geq4$, the estimator
\begin{equation}
 \widehat Q_Y=
 \sum_{\pi\in\mathcal P_4}(-1)^{|\pi|-1}(|\pi|-1)!\,\widehat U_\pi
 \label{eq:conditional-outer-cumulant}
\end{equation}
is unbiased for the globally centered fourth cumulant.  The corresponding
two-variable formula is unbiased for $C_Y$ and $P_Y$.
\end{proposition}
\begin{proof}
For each block of the partition,
$\mathbb E\widehat M_b(A)=\mathbb E\prod_{\ell\in A}X_\ell$ by conditional
expectation.  Independence of distinct outer blocks makes
$\mathbb E\widehat U_\pi$ the product of these population moments.
The ordinary moment--cumulant identity proves the assertion.  This is a
cluster implementation of the partition formula for cumulants
\cite{Speed1986}, with one independent outer observation assigned to each
factor in a moment product.
\end{proof}

We evaluate the sums using inclusion--exclusion over coincident outer indices,
with a common translation of all traces for numerical stability.  A finite
distribution with unequal conditional means and variances permits an exact
check: enumeration of all 4,096 configurations of four outer blocks gives
an absolute bias below $2.5\times10^{-14}$.  The same code agrees with the
ordinary joint $k$-statistic when each outer block has one observation.
The total conditional-mean correction is estimated by
$\widehat Q_Y-\widehat Q_R$.  In particular, no unconditional estimator treats
all inner observations as independent disorder samples.

All intervals use 800 resamples of complete outer blocks, retaining both
batches and all coupling/time pairings.  They are pointwise 95\% percentile
intervals.  The principal normalized directional quantity is
\begin{equation}
 q_{\rm dir}(t)=
 \frac{\mathbb E Q_{\mathcal G}(t,t)}{(\mathbb E c_{\mathcal G}(t))^2}.
 \label{eq:conditional-directional-ratio}
\end{equation}
It is a ratio of disorder expectations, not the average of a conditional
ratio.  Its sample estimate retains ratio bias.  We also retain every
unnormalized component and its confidence interval.

\subsection{Directional fourth cumulants after conditioning}

Table~\ref{tab:conditional-directional-results} gives representative estimates.
At $\kappa=4$, the directional fourth cumulant remains positive and resolved
at $t=4$ and $t=16$ for both sizes.  It therefore survives conditioning on
both coefficient norms.  At $t=64$ the pointwise intervals contain zero.
These statements concern the specified physical times and filter; the
calculation does not align time by a fitted Heisenberg or Thouless scale.

\begin{table}[tb]
\centering
\small
\begin{tabular}{rrll}
\toprule
$\kappa$&$t$&$q_{\rm dir}$, $N=14$&$q_{\rm dir}$, $N=18$\\
\midrule
$4$&$0$&$1.805\;[1.453,2.214]$&$1.556\;[1.228,1.936]$\\
$4$&$4$&$0.810\;[0.735,0.890]$&$1.088\;[0.916,1.286]$\\
$4$&$16$&$0.264\;[0.231,0.301]$&$1.176\;[0.921,1.446]$\\
$4$&$64$&$-0.008\;[-0.023,0.009]$&$0.014\;[-0.017,0.050]$\\
$\infty$&$16$&$2.980\;[2.834,3.141]$&$7.963\;[6.641,9.386]$\\
$\infty$&$64$&$3.023\;[2.898,3.149]$&$8.735\;[7.587,10.025]$\\
\bottomrule
\end{tabular}
\caption{Directional fourth cumulant divided by the square of the mean
conditional covariance.  Brackets give pointwise 95\% outer-bootstrap
intervals.  All times are in the same ensemble-normalized physical units.}
\label{tab:conditional-directional-results}
\end{table}

At $N=14,\kappa=4,t=4$, the three contributions to $Q_R$, divided by
$(\mathbb E c_{\mathcal G})^2$, are approximately
\[
 0.8098\ [0.7352,0.8900],\qquad
 0.00494\ [0.00256,0.00764],\qquad
 0.00359\ [0.00185,0.00529],
\]
for the directional term, covariance mixing, and pseudocovariance mixing,
respectively.  Both mixing terms are resolved here, and their magnitude is
small compared with the directional fourth cumulant.  At $N=18$ several
mixing-component intervals contain zero; their negative point estimates
are reported as sampling fluctuations of the unbiased estimator.
The resolved directional average quantifies a departure from conditional
Gaussian fourth-moment factorization.  It does not identify a thermodynamic
phase or equate finite-dimensional non-Gaussianity with integrability.

The quadratic endpoint retains a much larger directional excess at the
sampled later times.  At $t=64$, its estimates are approximately $3.02$
for $N=14$ and $8.73$ for $N=18$.  The pure quartic data give much smaller
values on the same physical grid.  Two sizes and one energy filter do not
specify a large-$N$ law; the accompanying tables give the estimates and pointwise intervals.

The covariance scales explain why global and conditional fourth cumulants
must be kept separate.  At $\kappa=4,t=0$, the estimates are
\begin{align*}
 N=14:&\quad \mathbb E c_{\mathcal G}=0.06715,\qquad C_Y=2.31998,\\
 N=18:&\quad \mathbb E c_{\mathcal G}=0.19528,\qquad C_Y=21.08620.
\end{align*}
The random conditional mean supplies most of the global variance in this
filtered early-time comparison.  The fourth-order mean correction has much
larger uncertainty.  For example, at $N=14,\kappa=4,t=0$,
\[
 \widehat Q_R=0.00819\ [0.00658,0.01012],\qquad
 \widehat Q_Y-\widehat Q_R=-0.666\ [-4.475,3.057].
\]
Here $Q_R$ is the cumulant of the conditionally centered trace. Its
interval lies above zero. The interval for the total conditional-mean
correction includes zero at $N=14$. At $N=18$ and the same $t$ and
$\kappa$, that correction is $-356.1$ with interval $[-713.6,-90.5]$,
in the unnormalized trace units of the larger block.

\begin{figure}[tb]
\centering
\includegraphics[width=\textwidth]{figures/conditional_decomposition_N18.pdf}
\caption{Nested decomposition at $N=18$.  Upper panels show
$\mathbb E Q_{\mathcal G}$, $2\operatorname{Var}(c_{\mathcal G})$, and
$\operatorname{Var}_{\mathbb C}(P_{\mathcal G})$, each divided by
$(\mathbb E c_{\mathcal G})^2$.  Lower panels retain the unnormalized
conditional and global covariances.  Shading denotes pointwise 95\%
outer-bootstrap intervals.  Horizontal positions enumerate the stated
physical times.  Upper axes use a symmetric logarithmic scale with a
linear neighborhood of zero, so negative unbiased estimates remain visible.}
\label{fig:conditional-decomposition}
\end{figure}

\subsection{Two-time conditional fluctuations}

The same saved traces provide the full two-time identity
\eqref{eq:st-conditional-fourth-order} at
$t,u\in\{0,1,4,16,64\}$.  We estimate
$\operatorname{Cov}(c_{\mathcal G}(t),c_{\mathcal G}(u))$ by symmetrizing
the two independent batches, and estimate the covariance and pseudocovariance
variance terms by the corresponding complex cross-products.  The diagonal
agrees with the separate equal-time calculation to absolute error below
$7.3\times10^{-12}$ across both sizes.

Figure~\ref{fig:conditional-two-time} displays the directional and residual
fourth cumulants divided by
$\mathbb E c_{\mathcal G}(t)\,\mathbb E c_{\mathcal G}(u)$.
At $N=18$ and $\kappa=4$, the normalized directional component at
$(t,u)=(4,16)$ is $0.06175$ (95\% interval $[0.03355,0.08633]$).
The complete conditionally centered quantity is $0.06265$
(95\% interval $[0.03551,0.08555]$).  The analogous directional interval
at $N=14$ contains zero.  These are pointwise comparisons on a preassigned
time grid; the markers in the figure do not represent a simultaneous
hypothesis test over the map.  The calculation adds temporal fourth-order
information while preserving the distinction between directional
non-Gaussianity, conditional covariance mixing, and the global conditional-mean
terms.

\begin{figure}[tb]
\centering
\includegraphics[width=\textwidth]{figures/conditional_two_time_N18.pdf}
\caption{Two-time conditional fourth cumulants at $N=18$.  The upper row
shows $\mathbb E Q_{\mathcal G}(t,u)$ and the lower row $Q_R(t,u)$, both
divided by $\mathbb E c_{\mathcal G}(t)\mathbb E c_{\mathcal G}(u)$.
Each row uses a common color scale across the three couplings.  Black dots
mark entries whose pointwise 95\% outer-bootstrap interval excludes zero;
no multiplicity adjustment is applied.  These maps concern conditional
residuals and do not include the additional random-mean contribution to
$Q_Y$.}
\label{fig:conditional-two-time}
\end{figure}

\section{Spectral-moment refinement beyond the coupling radii}
\label{sec:spectral-refinement}

At fixed radii the second spectral moment is deterministic. Conditioning
on successive higher moments removes further variance from the trace.
The corresponding fourth-cumulant difference also involves mixed terms.
To examine these fluctuations numerically, we predict the trace from
a finite set of moments and measure the residual on independent samples.

\subsection{A complete hierarchy of spectral residuals}

At fixed $N$ and $\kappa$, work in the fixed-radius ensemble and put
\begin{equation}
 m_j=\tr_D[(H_\kappa^\circ)^j],\qquad
 \mathcal F_p=\sigma(m_3,\ldots,m_p),\qquad
 R_p(t)=Z(t)-\E[Z(t)\mid\mathcal F_p],\quad p\geq2.
 \label{eq:refinement-filtration}
\end{equation}
Here $\mathcal F_2$ is trivial because $m_1=0$ and $m_2=1$ are
deterministic. The trace $Z$ may be filtered or unfiltered. This
construction can also start from random radii by adjoining
$\sigma(R_4,R_2)$ to every $\mathcal F_p$.

\begin{proposition}[Refinement identities]
\label{prop:refinement-identities}
For $q\geq p$, let
$\Delta_{pq}(t)=\E[Z(t)\mid\mathcal F_q]-\E[Z(t)\mid\mathcal F_p]$.
Then
\begin{align}
 C_{R_p}(t,u)&=C_{R_q}(t,u)+C_{\Delta_{pq}}(t,u),\nonumber\\
 P_{R_p}(t,u)&=P_{R_q}(t,u)+P_{\Delta_{pq}}(t,u).
 \label{eq:refinement-second}
\end{align}
In particular, $C_{R_q}(t,t)\leq C_{R_p}(t,t)$. At a single time set
$U=\Delta_{pq}$ and
\[
 c_q=\E[|R_q|^2\mid\mathcal F_q],\quad
 P_q=\E[R_q^2\mid\mathcal F_q],\quad
 T_q=\E[R_q|R_q|^2\mid\mathcal F_q].
\]
With the bilinear covariance from
Appendix~\ref{subsec:st-random-means}, the exact fourth-order difference is
\begin{align}
 Q_{R_p}-Q_{R_q}
 ={}&Q_U+4\Cov(|U|^2,c_q)
 +2\operatorname{Re}\operatorname{Cov}_b(\overline U^{\,2},P_q)
 +4\operatorname{Re}\E[\overline U T_q].
 \label{eq:refinement-fourth}
\end{align}
If the trace weights are measurable functions of the unordered spectrum
(with eigenvalues listed in increasing order), then $R_p=0$ for $p\geq D$.
\end{proposition}
\begin{proof}
The tower property gives $R_p=\Delta_{pq}+R_q$ and
$\E[R_q\mid\mathcal F_q]=0$, while $\Delta_{pq}$ is
$\mathcal F_q$-measurable. The mixed second moments therefore vanish,
which proves \eqref{eq:refinement-second}. Expanding $|U+R_q|^4$
conditionally and subtracting $2C^2+|P|^2$ gives
\eqref{eq:refinement-fourth}, equivalently
\eqref{eq:st-random-mean-fourth} with $A=U$.
Finally, the power sums through degree $D$ determine the characteristic
polynomial by Newton's identities. They therefore determine the
unordered spectrum and any measurable function of it, including $Z$.
\end{proof}

There is no general fourth-cumulant ordering under refinement. For
example, let $Z=S+G$, where $G$ is a standard real Gaussian independent
of the centered variable $S$. Refining the trivial information to
$\sigma(S)$ leaves the residual $G$, whose fourth cumulant vanishes.
If $S$ takes the values $\pm1$ with equal probability, the original
cumulant is $-2$. If $S$ takes each of $\pm\sqrt5$ with probability
$1/10$ and is zero otherwise, it is $2$. In both cases
$\Var S=1$, so normalizing by squared variance preserves the opposite
signs. For a spectrum-measurable trace at fixed dimension, the
residual eventually vanishes by Proposition~\ref{prop:refinement-identities}.

\subsection{Short-time order after moment conditioning}

For the normalized unfiltered trace
$z(t)=\tr_D e^{-itH_\kappa^\circ}$, write
$R_{p,z}=z-\E[z\mid\mathcal F_p]$ and
\[
 U_{p+1}=m_{p+1}-\E[m_{p+1}\mid\mathcal F_p],\qquad
 v_p=\Var(m_{p+1}\mid\mathcal F_p).
\]
Let $Q_{\mathcal F_p,z}$ denote the conditional fourth cumulant of
$R_{p,z}$.

\begin{proposition}[Leading conditional moment]
\label{prop:refinement-shorttime}
For fixed finite $N$, $\kappa$, and $p\geq2$,
\begin{align}
 R_{p,z}(t)&=\frac{(-it)^{p+1}}{(p+1)!}U_{p+1}
                  +O_{L^r}(t^{p+2}),\qquad 1\leq r\leq\infty,
 \label{eq:refinement-amplitude}\\
 C_{R_{p,z}}(t,t)&=
 \frac{t^{2p+2}}{((p+1)!)^2}\E v_p+O(t^{2p+4}),
 \label{eq:refinement-leading-variance}\\
 Q_{R_{p,z}}(t,t)&=
 \frac{t^{4p+4}}{((p+1)!)^4}
 \left\{\E U_{p+1}^4-3(\E U_{p+1}^2)^2\right\}
 +O(t^{4p+6}),
 \label{eq:refinement-leading-fourth}\\
 Q_{R_{p,z}}(t,t)-\E Q_{\mathcal F_p,z}(t,t)
 &=\frac{3t^{4p+4}}{((p+1)!)^4}\Var(v_p)+O(t^{4p+6}).
 \label{eq:refinement-leading-mixture}
\end{align}
The leading coefficients may vanish, in which case a higher order is
required.
\end{proposition}
\begin{proof}
For every realization,
$\|H_\kappa^\circ\|\leq
(\sqrt{d_4}+\kappa\sqrt{d_2})/\sqrt{1+\kappa^2}
\leq L:=\sqrt{d_4+d_2}$.
After Taylor expansion through degree $p+1$, the absolute remainder of
$z$ is at most
$e^{|t|L}(|t|L)^{p+2}/(p+2)!$.
Subtracting its conditional expectation multiplies this bound by at most
two. All terms of degree at most $p$ are $\mathcal F_p$-measurable,
which proves \eqref{eq:refinement-amplitude}. The next real spectral
moment carries an extra factor $-i$, so its cross term in the squared
modulus vanishes. More generally,
$R_{p,z}(-t)=\overline{R_{p,z}(t)}$, making the covariance and diagonal
fourth cumulant even analytic functions of $t$. Their leading terms give
\eqref{eq:refinement-leading-variance} and
\eqref{eq:refinement-leading-fourth}.
Conditionally, the leading covariance is
$t^{2p+2}v_p/((p+1)!)^2$ and the leading pseudocovariance is
$(-1)^{p+1}$ times this expression. Substitution in
\eqref{eq:st-conditional-fourth-diagonal} yields the factor three in
\eqref{eq:refinement-leading-mixture}. The uniform Taylor bound justifies
all averages and remainders.
\end{proof}

Thus radial conditioning raises the possible leading covariance from
order $t^4$ to at least order $t^6$, and exact conditioning on the cubic moment raises
it to at least order $t^8$. Further conditioning has a specified analytic
effect at each order. These statements concern the unfiltered trace;
a fixed physical filter is a function of all spectral moments and does
not have the same order of vanishing at $t=0$.

\subsection{An exact quadratic endpoint and a joint limit}

The vanishing cubic invariant at the quadratic endpoint permits an
additional closed calculation. It provides a model-specific coefficient
for the next level of the hierarchy.

\begin{theorem}[Quadratic fourth-moment fluctuation]
\label{thm:refinement-quadratic-m4}
Let $N>8$ be even and let $B^\circ$ have a uniformly distributed unit
coefficient vector in its $d=d_2=\binom N2$ quadratic Clifford
coordinates. In either parity block,
\begin{align}
 \E m_4(B^\circ)&=3-\frac{2(2N-1)}{d+2},\nonumber\\
 v_{4,N}:=\Var(m_4(B^\circ))
 &=\frac{128(N-3)(N-2)(N+1)(N+2)}
 {(N^2-N+4)^2(N^2-N+8)(N^2-N+12)}.
 \label{eq:refinement-exact-m4}
\end{align}
Consequently,
\begin{equation}
 C_{z,\infty}^\circ(t)=\frac{v_{4,N}}{576}t^8+O(t^{10}).
 \label{eq:refinement-quadratic-C8}
\end{equation}
\end{theorem}
\begin{proof}
In canonical coordinates write
$B^\circ=\sum_{a=1}^{N/2}\lambda_a Q_a$, with commuting involutions
$Q_a$ and $\sum_a\lambda_a^2=1$.
Products of total Clifford degree at most eight have no complementary
parity contribution for $N>8$. Expansion then gives
\begin{equation}
 m_4(B^\circ)=3-2s_4,\qquad s_4=\sum_a\lambda_a^4.
 \label{eq:refinement-m4-singular-values}
\end{equation}
To average $s_4$, let $G$ be the real antisymmetric matrix whose entries
$g_{ij}$ above the diagonal are independent standard Gaussians, and put
$S=\sum_{i<j}g_{ij}^2$ and $W=\tfrac12\Tr G^4$.
Radial independence gives $W=S^2s_4$, with $S$ independent of $s_4$.
Gaussian contraction yields
\begin{equation}
 \E W=d(2N-1),\qquad \Var W=24d(3d+1).
 \label{eq:refinement-gaussian-W}
\end{equation}
For completeness, view the $d$ independent entries as edges of the
complete graph. With $h=d(N-2)$ unordered adjacent edge pairs,
$\ell=2(N-2)$ pairs incident to each edge, and oriented four-cycle signs
$\epsilon_\gamma$, one has
\[
 W=\sum_e g_e^4+
 2\sum_{\{e,f\}\,\mathrm{adjacent}}g_e^2g_f^2+
 4\sum_{\gamma\,\mathrm{four\mbox{-}cycle}}
       \epsilon_\gamma\prod_{e\in\gamma}g_e.
\]
The first two summands have means $3d$ and $2h$; the third has mean
zero and is orthogonal to both. The variance is
\[
 96d+128h+8d\ell(\ell-1)+48\binom N4=24d(3d+1).
\]
This proves \eqref{eq:refinement-gaussian-W} using only independent
Gaussian moments. Since
$\E S^2=d(d+2)$ and
$\E S^4=d(d+2)(d+4)(d+6)$, division of $\E W$ and
$\E W^2=d^2(2N-1)^2+24d(3d+1)$ by these radial moments gives
$\E s_4$ and $\E s_4^2$. Simplification in
\eqref{eq:refinement-m4-singular-values} gives
\eqref{eq:refinement-exact-m4}. Finally $m_3(B^\circ)=0$, so the
centered normalized trace starts with
$t^4(m_4-\E m_4)/24$. The next term has the opposite real/imaginary
parity, proving \eqref{eq:refinement-quadratic-C8}.
\end{proof}

An exact enumeration of all $105$ Wick pairings for $(\Tr G^4)^2$,
with the $16$ antisymmetric covariance orientations per pairing,
independently reproduces \eqref{eq:refinement-gaussian-W}. The saved
fixed-radius spectra also check the angular variance directly:
\begin{center}
\small
\begin{tabular}{rrrr}
\toprule
$N$ & Samples & Measured $\Var(m_4)$ [95\% interval]
    & Exact $v_{4,N}$\\
\midrule
10 & 2048 & $0.010679\ [0.009976,0.011384]$ & $0.0107125$\\
14 & 4096 & $0.003178\ [0.003001,0.003370]$ & $0.00317990$\\
18 & 1024 & $0.001194\ [0.001083,0.001309]$ & $0.00121654$\\
\bottomrule
\end{tabular}
\end{center}
These estimates reuse the original independent disorder samples and
1,000 whole-sample bootstrap draws. They add a check of an analytic
coefficient, rather than independent evidence about a crossover.

\begin{corollary}[Joint small-time and quadratic limit]
\label{cor:refinement-joint-limit}
For fixed even $N\geq14$ and $\theta$ in a compact real interval,
\begin{equation}
 \lim_{\kappa\to\infty}\kappa^8
 C_z^\circ(\theta/\kappa)
 =\frac{b_N}{4}\theta^6+
   \frac{v_{4,N}}{576}\theta^8,
 \label{eq:refinement-joint-limit}
\end{equation}
uniformly in $\theta$, where $b_N$ is defined in
Theorem~\ref{thm:directional-cubic}.
\end{corollary}
\begin{proof}
With $Y=\tr_D[A^\circ(B^\circ)^2]$, the cubic formula gives
$m_3(H_\kappa^\circ)=3Y/\kappa+O_{L^\infty}(\kappa^{-3})$.
Also $m_4(H_\kappa^\circ)=m_4(B^\circ)+O_{L^\infty}(\kappa^{-1})$.
The bounded matrix Taylor expansion therefore implies
\[
 \kappa^4\{z_\kappa(\theta/\kappa)
                  -\E z_\kappa(\theta/\kappa)\}
 \longrightarrow
 \frac{i\theta^3}{2}Y+
 \frac{\theta^4}{24}\{m_4(B^\circ)-\E m_4(B^\circ)\}
\]
in $L^2$, uniformly on compact $\theta$ intervals.
The two terms are respectively imaginary and real, so their
modulus-squared cross term is zero samplewise. Taking second moments
proves \eqref{eq:refinement-joint-limit}.
\end{proof}

The endpoint has an order-$t^8$ covariance, whereas each finite large
$\kappa$ retains an order-$t^6$ term suppressed by $\kappa^{-2}$.
Equation~\eqref{eq:refinement-joint-limit} specifies how these terms
coexist on $t=\theta/\kappa$; it is a finite-$N$ asymptotic statement,
not a criterion for a thermodynamic transition.

\subsection{Independent projection onto smooth moments}
\label{subsec:refinement-projection}

Exact conditioning on continuously distributed moments requires their
conditional spectral law. A finite regression addresses a different,
well-defined question: which fluctuations can be predicted by a chosen
set of smooth moment features? The relation between the two questions
has a useful exact bound.

\begin{proposition}[Prediction error relative to exact conditioning]
\label{prop:refinement-heldout}
Let $M$ be a vector of spectral moments, let $\mathcal T$ be training
data independent of a fresh disorder sample, and let
$\widehat h_{\mathcal T}(M)$ be the trained predictor. Then
\begin{align}
 \Var_{\mathbb C}(Z-\widehat h_{\mathcal T}(M)\mid\mathcal T)
 ={}&\E\Var_{\mathbb C}(Z\mid M)\nonumber\\
 &+\Var_{\mathbb C}
   (\E[Z\mid M]-\widehat h_{\mathcal T}(M)\mid\mathcal T).
 \label{eq:refinement-prediction-error}
\end{align}
Thus the population variance of the fitted residual is an upper bound
on the exact conditional residual variance, for each fixed training
set. There is no corresponding fourth-cumulant ordering.
\end{proposition}
\begin{proof}
Write the residual as
$Z-\E[Z\mid M]+\E[Z\mid M]-\widehat h_{\mathcal T}(M)$.
The two terms are orthogonal conditionally on $\mathcal T$ because the
first has zero conditional mean given $M,\mathcal T$. Independence
makes its variance $\E\Var_{\mathbb C}(Z\mid M)$.
\end{proof}

We evaluate $Z_f(t)=\Tr_D[f(H_\kappa^\circ)e^{-itH_\kappa^\circ}]$
with the original physical Gaussian filter $\sigma_f=0.5$, at
$t=0,4,16,64$ and $\kappa=0,4,16,64,\infty$. The independent
fixed-radius samples number $4096$ at $N=14$ and $1024$ at $N=18$.
A declared random split assigns $1365$ and $341$ samples, respectively,
to training; the remaining $2731$ and $683$ form the held-out sets.
The same split is used for all couplings, times, and models, retaining
the pairing of the original disorder directions across $\kappa$.

The three predetermined feature spaces contain: (i) $m_3,m_4$;
(ii) $m_3,m_4,m_5,m_6$; and (iii) these four moments and all their
pairwise products. We fit ordinary least squares after training-only
standardization, respecting $H\mapsto-H$: even features and an
intercept predict the real trace, and odd features predict the imaginary
trace. Odd moments are centered at their exact zero ensemble mean.
An identically vanishing moment is inactive. No fit or choice of feature
space uses the held-out response. The analysis program records the split indices, training-set
standardization, coefficients, ranks and held-out residuals when run
on the sample spectra.

For each fixed fitted predictor, the held-out residuals are independent
draws of $Z-\widehat h_{\mathcal T}(M)$. We use the unbiased second-
and fourth-cumulant estimators of
Theorem~\ref{thm:st-unbiased-cumulants}, retaining the complex
pseudocovariance. The 1,000 bootstrap resamples each resample an entire
held-out direction pair across every coupling, time, and model. The
reported 95\% intervals are pointwise percentile intervals conditional
on the fixed training fit. Ratios of estimated cumulants are not
unbiased. Five further declared splits provide a separate descriptive
sensitivity check; they are not pooled as independent observations.

To separate variance removal from a change of scale, report all three
quantities
\begin{equation}
 \eta=\frac{C_{\mathrm{res}}}{C_Z},\qquad
 \xi=\frac{Q_{\mathrm{res}}}{C_Z^2},\qquad
 q_{\mathrm{res}}=\frac{Q_{\mathrm{res}}}{C_{\mathrm{res}}^2},
 \qquad \xi=\eta^2q_{\mathrm{res}}.
 \label{eq:refinement-three-normalizations}
\end{equation}
Here $C_Z$ is estimated on the same held-out samples before projection.
These are cumulants of the fitted residual. They do not estimate
$\E Q_{\mathcal F_6}$ or the cumulant of the exact
$\mathcal F_6$-centered trace.

\subsection{What the held-out spectra resolve}

Table~\ref{tab:refinement-projection} and
Figure~\ref{fig:refinement-projection} show a substantial contribution
of the chosen smooth moments to the nonoscillatory filtered trace.
At $t=0$, quadratic features in $m_3,\ldots,m_6$ remove approximately
$84\%$ and $89\%$ of its variance at $\kappa=4$ for $N=14,18$.
At the quadratic endpoint the removed fractions are $88\%$ and
$98\%$. This is a large effect on the trace of the smooth filter
$f(H)$ even though the coupling radii were already fixed.

\begin{table}[htbp]
\centering
\small
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{rrrccc}
\toprule
$N$ & $\kappa$ & $t$ & $\eta$ [95\% interval]
 & $\xi$ [95\% interval] & $q_{\mathrm{res}}$ [95\% interval]\\
\midrule
14 & 4 & 0 & $0.163\ [0.148,0.179]$ & $0.018\ [0.006,0.035]$
 & $0.686\ [0.250,1.239]$\\
14 & 4 & 4 & $0.919\ [0.902,0.936]$ & $0.725\ [0.474,1.011]$
 & $0.858\ [0.557,1.196]$\\
14 & $\infty$ & 0 & $0.121\ [0.108,0.137]$ & $0.127\ [0.045,0.256]$
 & $8.665\ [3.682,16.198]$\\
14 & $\infty$ & 64 & $1.000\ [0.998,1.002]$ & $3.493\ [2.925,4.120]$
 & $3.495\ [2.929,4.123]$\\
18 & 4 & 0 & $0.110\ [0.092,0.129]$ & $0.0001\ [-0.0036,0.0040]$
 & $0.011\ [-0.296,0.335]$\\
18 & 4 & 4 & $0.954\ [0.921,0.994]$ & $1.309\ [0.508,2.141]$
 & $1.437\ [0.554,2.327]$\\
18 & $\infty$ & 0 & $0.021\ [0.017,0.026]$ & $0.0031\ [0.0010,0.0067]$
 & $6.868\ [3.135,10.777]$\\
18 & $\infty$ & 64 & $1.037\ [1.005,1.076]$ & $6.930\ [5.451,8.297]$
 & $6.443\ [5.112,7.751]$\\
\bottomrule
\end{tabular}
\caption{Held-out cumulants after the quadratic projection in
$m_3,\ldots,m_6$, with the three normalizations in
\eqref{eq:refinement-three-normalizations}. Every confidence interval
conditions on the independently trained predictor. The statistical
target is the cumulant of this fitted residual.}
\label{tab:refinement-projection}
\end{table}

The distinction between the last two normalizations matters. At
$N=18$, $\kappa=\infty$, and $t=0$, the residual fourth cumulant on
the original variance scale is only $\xi=0.00310$, but
$q_{\mathrm{res}}=6.87$ because the residual variance is much smaller.
Before projection the same held-out sample has $Q_Z/C_Z^2=1.63$.
An increased variance-normalized fourth cumulant therefore need not
mean that an absolute fourth-order fluctuation became larger.

The same feature spaces explain little of the later-time variance.
At $\kappa=4$, the quadratic fit leaves positive fourth cumulants at
$t=4$ and $t=16$. For the latter time, $\xi$ equals
$0.225\ [0.089,0.380]$ at $N=14$ and
$1.234\ [0.576,1.939]$ at $N=18$.
The sign is time dependent: at $N=18$, $\kappa=4$, and $t=64$,
$\xi=-0.143\ [-0.263,-0.020]$, while the corresponding $N=14$
interval includes zero.
At the quadratic endpoint, positive fourth excess remains through
$t=64$ after the same projection. Across the five additional splits,
the endpoint $t=64$ estimates of $\xi$ range from $2.83$ to $3.51$
at $N=14$ and from $7.40$ to $8.00$ at $N=18$; at $t=16$ the
$N=18$ range is wider, from $4.03$ to $9.24$.
This sensitivity and the different training sample counts preclude
assigning an asymptotic size exponent to these fourth-order data.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{figures/refinement_moment_projection_N18.pdf}
\caption{Independent smooth-moment projection at $N=18$.
The top row shows the retained variance $\eta$; the bottom row shows
the residual fourth cumulant $\xi$ on the original variance scale.
The three curves use the predetermined linear and quadratic feature
spaces described in Section~\ref{subsec:refinement-projection}.
Dashed curves show unity above and the unprojected $Q_Z/C_Z^2$ below.
Error bars are pointwise 95\% held-out bootstrap intervals conditional
on the fitted predictor. Sampled times have equally spaced plotting
positions; connecting lines only guide the eye. The lower vertical
axes use a symmetric logarithmic scale. The supplement tabulates both sizes.}
\label{fig:refinement-projection}
\end{figure}

Some held-out variance fractions exceed one, including the $N=18$
endpoint at $t=64$. We retain these values: a finite fitted predictor
can increase variance on independent data, and the discrepancy is not
an exact orthogonal-projection gain. The supported conclusion is that
these declared low-degree smooth-moment predictors account for much of
the $t=0$ fluctuation but do not account for the observed later-time
fourth excess. This does not exclude prediction by more general
functions of the same moments. Equation~\eqref{eq:refinement-prediction-error}
provides an upper bound on the exact conditional residual variance;
neither that bound nor the regression supplies a lower bound on the
exact conditional fourth cumulant. Such a cumulant requires sampling
or reconstructing the conditional law, as distinct from fitting its
mean in a finite feature space.

\section{Radial susceptibility and refined crossover curves}
\label{sec:crossover-refinement}

The radial convolution permits differentiation even when no differentiability
of the angular observable is assumed. This supplies an exact susceptibility
formula and a relation between crossover steepness and radial fluctuations.
We use the same representation to evaluate radial averages directly, thereby
removing the angular interpolation from that calculation.
The differentiation principle is the standard likelihood-ratio or
score-function method~\cite{Glynn1990}; the explicit chi-ratio kernels,
their Fisher coefficient, and their use in this spectral decomposition
are the specialization developed here.

\subsection{Exact susceptibility and a variance bound}

Let $\omega$ denote the two coupling directions, and write
$r_\omega(x)=O(H^\circ_{e^x}(\omega))$ for a bounded measurable, real-valued,
scale-invariant observable. Its Gaussian-ensemble mean is
\[
 G(x)=\mathbb E_{\omega,\eta}r_\omega(x+\eta),\qquad
 \eta=\log R_2-\log R_4.
\]
Set $a=d_2/2$, $b=d_4/2$, and $c=d_2/d_4$. The density of $\eta$ and a
convenient transformed variable are
\begin{equation}
 p_\eta(z)=\frac{2c^a e^{2az}}{B(a,b)(1+ce^{2z})^{a+b}},
 \qquad
 w(z)=\frac{ce^{2z}}{1+ce^{2z}}.
 \label{eq:refined-eta-density}
\end{equation}
Under this density $w(\eta)$ has the $\operatorname{Beta}(a,b)$ distribution.
Define the density score and its second derivative kernel by
\begin{align}
 S_\eta(z)&=2\{a-(a+b)w(z)\},\nonumber\\
 T_\eta(z)&=S_\eta(z)^2-4(a+b)w(z)\{1-w(z)\}.
 \label{eq:refined-score-kernels}
\end{align}

\begin{theorem}[Radial susceptibility and fluctuation bound]
\label{thm:radial-susceptibility}
For every bounded measurable angular response, $G$ is smooth and
\begin{align}
 G'(x)&=-\mathbb E\bigl[r_\omega(x+\eta)S_\eta(\eta)\bigr],
 \nonumber\\
 G''(x)&=\mathbb E\bigl[r_\omega(x+\eta)T_\eta(\eta)\bigr].
 \label{eq:refined-score-derivatives}
\end{align}
Both score kernels have zero expectation. Consequently any bounded
$c_\omega(x)$ independent of $\eta$, conditional on $\omega$, may be
subtracted from $r_\omega(x+\eta)$ in either identity.
The score Fisher information is
\begin{equation}
 \mathcal I_\eta=\mathbb E S_\eta(\eta)^2
 =\frac{4ab}{a+b+1}
 =\frac{2d_2d_4}{d_2+d_4+2}.
 \label{eq:refined-fisher}
\end{equation}
In particular,
\begin{equation}
 |G'(x)|^2
 \leq \mathcal I_\eta\,
 \mathbb E_\omega\operatorname{Var}_\eta[r_\omega(x+\eta)].
 \label{eq:refined-susceptibility-variance}
\end{equation}
The coefficient is sharp over all bounded measurable response functions $r_\omega$. Moreover, $G$ extends holomorphically to the strip
$|\operatorname{Im}x|<\pi/2$.
\end{theorem}
\begin{proof}
The $F(d_2,d_4)$ density of $e^{2\eta}$ gives
\eqref{eq:refined-eta-density}. Its logarithmic derivative is $S_\eta$,
and $p_\eta''/p_\eta=T_\eta$. All derivatives of $p_\eta$ are integrable:
each is $p_\eta$ times a polynomial in the bounded variable $w$.
Write $G(x)=\int F(y)p_\eta(y-x)\,dy$, where
$F(y)=\mathbb E_\omega r_\omega(y)$. Differentiation of this convolution
gives \eqref{eq:refined-score-derivatives}, with the stated signs.
The integrals of $p_\eta'$ and $p_\eta''$ vanish, proving the centering
assertion. The mean and variance of the beta variable give
$\mathbb E S_\eta=0$ and
\eqref{eq:refined-fisher}.

Choose $c_\omega(x)=\mathbb E_\eta r_\omega(x+\eta)$ and apply
Cauchy--Schwarz over $(\omega,\eta)$. This proves
\eqref{eq:refined-susceptibility-variance}. At a fixed $x_0$, a response
of the form $r_\omega(y)=c_0+c_1S_\eta(y-x_0)$, independent of $\omega$,
attains equality. Since the score is bounded, nonzero $c_1$ can be chosen
small enough to put this response in any prescribed nontrivial bounded
interval.

For the last assertion, use the principal branch of
$(1+ce^{2z})^{-(a+b)}$ in $|\operatorname{Im}z|<\pi/2$.
Its denominator never vanishes there, and for $r\geq0$,
\[
 |1+re^{-2iv}|\geq\cos(v)(1+r),
 \qquad |v|<\pi/2.
\]
Thus on every closed smaller strip,
$|p_\eta(y-z)|$ is bounded by a constant times
$p_\eta(y-\operatorname{Re}z)$. The convolution with bounded $F$
converges locally uniformly and is holomorphic.
\end{proof}

The right-hand side of \eqref{eq:refined-susceptibility-variance} is
the variance generated by changing the radii at fixed coupling directions.
Thus a steep Gaussian response requires a minimum amount of radial
within-direction variance. Since $\mathcal I_\eta\sim N^2$, the lower
bound scales as $N^{-2}|G'|^2$. If $r_\omega\in[L,U]$, the same theorem
gives
\[
 |G'(x)|\leq\frac{U-L}{2}\sqrt{\mathcal I_\eta}.
\]
For example, if a Gaussian spacing response has endpoint span
$\Delta r>0$ and logarithmic interquartile width $W_{\mathrm G}$,
the mean-value theorem yields a point $\xi$ between its two crossings
such that
\begin{equation}
 \mathbb E_\omega\operatorname{Var}_\eta[r_\omega(\xi+\eta)]
 \geq\frac{(\Delta r)^2}{4\mathcal I_\eta W_{\mathrm G}^2}.
 \label{eq:refined-width-variance}
\end{equation}
These identities concern the Gaussian mean and its radial susceptibility;
they do not require smoothness of an individual spacing-ratio curve.
The holomorphic strip does not provide a bound uniform in $N$: the proof
contains the factor $\cos(v)^{-(d_2+d_4)/2}$ on the line
$\operatorname{Im}x=v$. Finite-size radial analyticity therefore does not
exclude a singular limit as $N$ tends to infinity.

\subsection{Response normalization and size comparison}

The spacing observable is the adjacent-gap ratio averaged over the
central $50\%$ of levels by rank, with every level triple entirely
inside the window. We use even-parity dimensions $D=16,64,256,1024$
for $N=10,14,18,22$, respectively; all four quartic blocks have the
same unitary symmetry class. The independent angular sample counts
are $2048,2048,512,128$. Each sample retains the same two directions
across all couplings. With measured finite-size endpoints define
\[
 p_N(\kappa)=
 \frac{\bar r_N^\circ(0)-\bar r_N^\circ(\kappa)}
      {\bar r_N^\circ(0)-\bar r_N^\circ(\infty)},\qquad
 W_N=\log\frac{\kappa_{0.75,N}}{\kappa_{0.25,N}}.
\]
We clip the estimated response to $[0,1]$, apply equal-weight isotonic
regression to the interior grid with fixed endpoints, and locate the
three response crossings by linear interpolation in $\log\kappa$.
This defines an operational curve; the unprojected means are also
retained. Endpoints and the normalizing denominator are re-estimated
in every bootstrap draw. The quadratic endpoint is measured rather
than replaced by a Poisson reference. Appendix~\ref{sec:directional-results}
records the original grid, raw-threshold sensitivity, and derivative
bounds for comparison with the refinement below.

\subsection{A direct radial estimator}

We reconstruct all $4,736$ direction pairs from the independent
four-size scan in Appendix~\ref{sec:directional-results}. For each direction
we generate four independent uniforms $U_j$ and use the eight
exact shifts
\[
 \eta_j=\tfrac12\log F^{-1}_{d_2,d_4}(U_j),\qquad
 \eta_{j+4}=\tfrac12\log F^{-1}_{d_2,d_4}(1-U_j),
 \qquad j=1,\ldots,4.
\]
Every shifted Hamiltonian is diagonalized. These radii are independent of
the radii in the original Gaussian sample. The radial average is therefore
estimated without interpolating an angular curve. Pairing each uniform with
its complement preserves the exact marginal law; only the four pairs are
independent conditional on the direction.

Let $h_{bj}^{+}$ and $h_{bj}^{-}$ be the two shifted spacing ratios
in pair $j$ of angular sample $b$, let $J=4$, and put
$g_{bj}=(h_{bj}^{+}+h_{bj}^{-})/2$.
The per-direction radial average and variance estimators are
\begin{align}
 \widehat m_b&=\frac1J\sum_jg_{bj},\nonumber\\
 \widehat v_b
 &=\frac1{2J}\sum_j\{(h_{bj}^{+})^2+(h_{bj}^{-})^2\}
 -\frac{(\sum_jg_{bj})^2-\sum_jg_{bj}^2}{J(J-1)}.
 \label{eq:refined-radial-estimators}
\end{align}
Conditional on the direction, their expectations are the exact radial
mean and variance. The variance formula uses distinct independent pairs
for the product of means; it accommodates the antithetic dependence
inside each pair. Score derivatives are estimated from
\eqref{eq:refined-score-derivatives}, subtracting the unshifted ratio
as the radius-independent control. We also compare
$\widehat m_b$ with the original Gaussian ratio at the same direction;
this uses independent radial samples on the two sides.

We evaluate $\kappa=8,12,16$ at $N=10,14$,
$\kappa=16,24,32$ at $N=18$, and $\kappa=32$ at $N=22$.
The $1,000$ whole-direction bootstrap resamples retain the original
coupling pairings and all fresh antithetic pairs. Intervals are pointwise.
The susceptibility-efficiency statistic
\[
 \frac{\widehat G'(x)^2}
 {\mathcal I_\eta\,\widehat{\mathbb E_\omega v_\omega(x)}}
\]
is reported with its propagated interval; its finite-sample ratio and
squared numerator are not unbiased estimators.

\subsection{Refining the directional crossing grid}

For every size we add three equally spaced points in $\log\kappa$ inside
each of the three coarse intervals containing the previously measured
quarter, half, and three-quarter crossings. This adds nine couplings per
size while retaining all original angular draws and endpoint spectra.
The refined intervals are $(4,8),(8,12),(12,16)$ at $N=10$;
$(4,8),(8,12),(16,24)$ at $N=14$;
$(8,12),(16,24),(32,48)$ at $N=18$; and
$(16,24),(24,32),(64,96)$ at $N=22$.
The computation retains the fine-grid spectra and generates each radial shift from its sample index and seed.

The selected refinement intervals are held fixed in inference. The same
endpoint normalization, isotonic projection, and log-linear crossing
definition are applied to the combined grid. Reusing the angular draws
allows a paired comparison between the coarse and refined estimates.
We separately report shape-preserving cubic interpolation on the refined
grid. These interpolation comparisons do not enter the sampling interval
as an additional probabilistic error. The bootstrap does not repeat the
data-driven grid selection and should not be interpreted as a
post-selection coverage guarantee for the complete adaptive procedure.

\subsection{Results and finite-size interpretation}

Table~\ref{tab:refined-directional-crossings} and
Figure~\ref{fig:refined-directional-curves} give the refined
directional estimates. Relative to the coarse grid, the logarithmic widths
decrease by $0.04556$ at $N=10$ and $0.04004$ at $N=14$; the paired
95\% intervals are $[-0.06412,-0.02699]$ and
$[-0.05286,-0.02834]$. The changes at $N=18,22$ are much smaller,
$-0.00471$ and $+0.00407$. On the refined grid, replacing log-linear
interpolation by PCHIP changes the widths by
$-0.00064,-0.00320,-0.00058,-0.00084$, respectively.
These differences measure sensitivity to the interpolation rule on the chosen grid. The continuum-grid error is unknown.

\begin{table}[tbp]
\centering
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{rrccc}
\toprule
$N$ & Directions & $\kappa_{0.5}$ [95\% interval] &
$W_N$ [95\% interval] & $\sigma_\eta/W_N$\\
\midrule
10 & 2048 & 8.461 [8.045, 8.901] & 0.9052 [0.8629, 0.9541] & 0.1296\\
14 & 2048 & 11.849 [11.553, 12.147] & 1.1255 [1.0947, 1.1558] & 0.0691\\
18 & 512 & 20.450 [19.582, 21.349] & 1.3332 [1.2755, 1.3894] & 0.0441\\
22 & 128 & 29.286 [27.712, 31.053] & 1.3386 [1.2129, 1.4536] & 0.0354\\
\bottomrule
\end{tabular}
\caption{Refined fixed-radius crossover estimates. The intervals are
percentile intervals from 1,000 whole-direction resamples, with the
selected coupling grid and crossing rule held fixed. The last column
compares the exact radial log-coupling standard deviation with the
measured directional width.}
\label{tab:refined-directional-crossings}
\end{table}

The refined successive width differences are
$0.2202$ [$0.1643,0.2718$], $0.2077$ [$0.1449,0.2721$], and
$0.0055$ [$-0.1282,0.1312$].
Thus the widening from $N=10$ to $18$ survives refinement, while the
change from $18$ to $22$ is unresolved. The half-response coupling moves
to the right at every size. Neither these four sizes nor the last
unresolved width difference select a thermodynamic scaling law.
The declining $\sigma_\eta/W_N$ ratio supports the more limited
conclusion that the measured broad crossover persists after both radial
degrees of freedom are removed.

\begin{figure}[tbp]
\centering
\includegraphics[width=\textwidth]{figures/crossover_refined_curves.pdf}
\caption{Directional crossover after local grid refinement. Left:
the isotonic response on the combined grid, with the earlier coarse-grid
interpolation dashed. Middle and right: refined half-response couplings
and logarithmic widths, with pointwise 95\% bootstrap intervals;
crosses mark the earlier estimates. All comparisons reuse the same
angular realizations.}
\label{fig:refined-directional-curves}
\end{figure}

The direct radial calculation resolves a different numerical issue.
At all ten evaluated size--coupling pairs, the fresh radial correction
$G(\log\kappa)-F(\log\kappa)$ is positive and its pointwise 95\%
interval excludes zero. These are pointwise statements, without a
simultaneous multiple-comparison coverage claim.
At eight of those pairs, the paired interval for the earlier
piecewise-linear convolution minus the direct radial mean excludes zero.
The most transparent example is $N=14$, $\kappa=8$:
the earlier interpolated correction was $-3.0647\times10^{-4}$,
whereas the direct estimate is
$4.5965\times10^{-4}$ with interval
$[3.1023,6.0769]\times10^{-4}$.
The interpolation changes even the sign. At $N=22$, $\kappa=32$,
the direct correction is $3.2658\times10^{-4}$
[$1.0425,5.2888$]$\times10^{-4}$, compared with the earlier
interpolated value $5.7420\times10^{-4}$.

Every paired interval comparing the original Gaussian mean with the
fresh directly shifted mean includes zero. This is a consistency check
using independent radial samples; the two estimators share their
angular realizations. It supports the implementation of the exact
radial transform and identifies coupling interpolation as the relevant
earlier numerical error. It is not an additional statistical argument
for the identity itself, which already holds exactly.

\begin{figure}[tbp]
\centering
\includegraphics[width=.88\textwidth]{figures/crossover_refined_convolution.pdf}
\caption{Radial changes in the mean spacing ratio at fixed bare coupling.
Blue circles use fresh independent antithetic radius batches and direct
diagonalization, with whole-direction pointwise 95\% intervals.
Red crosses use the earlier piecewise-linear convolution.
Green squares are the original paired Gaussian-minus-directional
estimates; their uncertainty is included in the paired-contrast data
supplied with the paper. Points at the same coupling are displaced
horizontally for readability.}
\label{fig:refined-radial-convolution}
\end{figure}

Finally, the exact score estimator connects the mean response to its
within-direction radial variance without numerical differentiation.
Table~\ref{tab:refined-susceptibility} reports representative couplings
near the crossover. The quantity
$\mathcal E=G'^2/(\mathcal I_\eta V_{\rm rad})$, where
$V_{\rm rad}=\mathbb E_\omega\operatorname{Var}_\eta r_\omega$,
is bounded by one in the population.
Its estimates range from $0.266$ to $0.614$ at the four reported points.
Thus the rigorous susceptibility bound accounts for a substantial
fraction of the measured radial variance, while leaving room for
fluctuations not fixed by the slope of the mean.
The four entries correspond to different normalized response levels.

\begin{table}[tbp]
\centering
\small
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{rrccc}
\toprule
$N$ & $\kappa$ & $-G'$ [95\% interval] &
$10^4 V_{\rm rad}$ [95\% interval] & $\mathcal E$ [95\% interval]\\
\midrule
10 & 8 & 0.0920 [0.0838, 0.1005] & 4.331 [4.009, 4.677] & 0.266 [0.229, 0.303]\\
14 & 12 & 0.1009 [0.0956, 0.1065] & 1.166 [1.089, 1.243] & 0.525 [0.493, 0.558]\\
18 & 24 & 0.0757 [0.0673, 0.0835] & 0.357 [0.314, 0.403] & 0.551 [0.489, 0.611]\\
22 & 32 & 0.0834 [0.0661, 0.1026] & 0.253 [0.195, 0.317] & 0.614 [0.482, 0.759]\\
\bottomrule
\end{tabular}
\caption{Interpolation-free susceptibility and within-direction radial
variance. Derivatives are with respect to $\log\kappa$.
The variance estimator uses independent antithetic pairs, and the
bootstrap resamples complete angular samples. The efficiency is a
finite-sample ratio of estimators, with both numerator and denominator
recomputed inside each resample.}
\label{tab:refined-susceptibility}
\end{table}

All new spectra have unit second moment to within $4.0\times10^{-15}$.
The stored radii reconstruct exactly, the checked base spacing ratios
agree exactly with the earlier scan, and all bootstrap crossings are
finite. Independent scalar quadrature verifies the score signs and
Fisher coefficient, with relative Fisher errors below
$3\times10^{-12}$ and derivative-identity errors below
$3\times10^{-14}$ for a smooth bounded test response.
The supplement tabulates the pointwise estimates and paired contrasts.

\section{Quadratic charges and their initial time scale}
\label{sec:charge-initial}

We study dynamics in the same fixed-radius ensemble used for the
directional spectral observables. An oriented real normal form of the
quadratic coupling defines $m=N/2$ commuting charges
$Q_a=2n_a-1=2i\widetilde\chi_{2a-1}\widetilde\chi_{2a}$,
with $Q_a^2=I$ and $B^\circ=\sum_a\lambda_aQ_a$.
The signed coefficients satisfy $\sum_a\lambda_a^2=1$; retaining their
signs preserves the chosen parity block. Conditional on this quadratic
normal frame, the independent quartic coefficient vector remains
uniform on its unit sphere.

For each charge define
$C_a(t)=\tr_D(e^{itH_\kappa^\circ}Q_ae^{-itH_\kappa^\circ}Q_a)$.
Counting quartic monomials that meet the selected mode pair in exactly
one index gives
\begin{equation}
 \E_u\|[H_\kappa^\circ,Q_a]\|_{\mathrm{HS}}^2
 =\frac{32(N-4)}{N(N-1)(1+\kappa^2)}
 =\tau_{N,\kappa}^{-2}.
 \label{eq:charge-initial-summary}
\end{equation}
Since $1-\cos x\leq x^2/2$, the spectral expansion of $C_a$ implies
\[
 C_a(t)\geq1-\frac{t^2}{2}\|[H_\kappa^\circ,Q_a]\|_{\mathrm{HS}}^2,
 \qquad
 \E_u C_a(t)\geq1-\frac{t^2}{2\tau_{N,\kappa}^2}.
\]
Consequently the first loss of a fraction $\varepsilon$ of the
angular-averaged memory is bounded below by
$\sqrt{2\varepsilon}\,\tau_{N,\kappa}$.
These statements hold for even $N\geq10$ in either parity block.
Appendix~\ref{app:charge-initial} proves the exact samplewise
commutator identity and the associated state and operator Lanczos
coefficients. The following sections determine the conserved
component, the inelastic frequency moments, and an explicit
near-resonant mechanism that separates this curvature scale from
relaxation.

\section{Quadratic charge memory and its conserved components}
\label{sec:charge-results}

The component of a charge along the Hamiltonian contributes a
time-independent term to its autocorrelation. Further conserved
components may be present. Complete dephasing gives their total weight
and determines the normalization of the remaining inelastic memory.

\subsection{Exact separation of conserved components}
\label{subsec:charge-conserved}

Let $m=N/2$, work in one parity block of dimension $D$, and use the
normalized trace $\operatorname{tr}_D$.  In the quadratic normal-mode
basis, write the fixed-radius Hamiltonian as
\begin{equation}
 H=H^\circ_\kappa=
 \frac{A^\circ+\kappa B^\circ}{\sqrt{1+\kappa^2}},
 \qquad B^\circ=\sum_{a=1}^{m}\lambda_a Q_a,
 \qquad Q_a=2n_a-1,\qquad \sum_a\lambda_a^2=1.
 \label{eq:charge-fixed-radius}
\end{equation}
The signs of the $\lambda_a$ are retained when an oriented normal form is
used.  For $N>8$, the Clifford trace relations give
$\operatorname{tr}_D H=0$, $\|H\|_{\mathrm{HS}}=1$,
$(Q_a|Q_b)=\delta_{ab}$, and $(A^\circ|Q_a)=0$.
For one realization set
\begin{equation}
 \overline C(t)=\frac1m\sum_{a=1}^{m}
 \operatorname{tr}_D(Q_a(t)Q_a),\qquad
 g^2=\frac1m\sum_a\|[H,Q_a]\|_{\mathrm{HS}}^2.
 \label{eq:charge-average-memory}
\end{equation}
Let $P_e$ be the spectral projections of $H$ and define
\begin{equation}
 \mathcal D_H(X)=\sum_e P_eXP_e,\qquad
 p_\infty=\frac1m\sum_a\|\mathcal D_H(Q_a)\|_{\mathrm{HS}}^2 .
 \label{eq:charge-dephasing-weight}
\end{equation}
The sum over $e$ runs over distinct energies, so dephasing retains every matrix element within a degenerate eigenspace.

\begin{proposition}[Conserved components and charge memory]
\label{prop:charge-conserved}
For every realization in \eqref{eq:charge-fixed-radius},
\begin{equation}
 p_\infty\geq p_E:=\frac1m\sum_a|(H|Q_a)|^2
 =\frac{\kappa^2}{m(1+\kappa^2)}.
 \label{eq:charge-energy-weight}
\end{equation}
The time average of $\overline C$ is $p_\infty$.  More precisely, there is a
symmetric probability measure $\mu_Q$ such that
\begin{equation}
 \overline C(t)=\int_{\mathbb R}\cos(\omega t)\,\mu_Q(d\omega),
 \qquad \mu_Q(\{0\})=p_\infty,\qquad
 \int\omega^2\,\mu_Q(d\omega)=g^2.
 \label{eq:charge-cosine-measure}
\end{equation}
For $p\in\{p_E,p_\infty\}$ with $p<1$, the normalized residual
\begin{equation}
 C_p(t)=\frac{\overline C(t)-p}{1-p}
 \label{eq:charge-sample-residual}
\end{equation}
is the cosine transform of the probability measure
$(\mu_Q-p\delta_0)/(1-p)$ and obeys
\begin{equation}
 1-C_p(t)\leq\frac{g^2t^2}{2(1-p)}.
 \label{eq:charge-residual-bound}
\end{equation}
In particular, $\overline C(t)\geq2p_\infty-1$ at every time.

If the spectrum in the block is simple, let
$P_{b\alpha}=|\langle b|E_\alpha\rangle|^2$ in the quadratic occupation
basis.  Then
\begin{align}
 1-p_\infty
 &=\frac{4}{mD}\sum_{\alpha,a}
       \operatorname{Var}_{E_\alpha}(n_a)
 \nonumber\\
 &=\frac{2}{mD}\sum_{\alpha,b,c}
       P_{b\alpha}P_{c\alpha}\,d_H(b,c),
 \label{eq:charge-occupation-dispersion}
\end{align}
where $d_H(b,c)$ is the Hamming distance between the two occupation strings.
\end{proposition}

\begin{proof}
The overlap with the Hamiltonian is
$(H|Q_a)=\kappa\lambda_a/\sqrt{1+\kappa^2}$, so summing its square proves the
last identity in \eqref{eq:charge-energy-weight}.  The map $\mathcal D_H$ is
the orthogonal projection onto the commutant of $H$ in Hilbert--Schmidt
space.  Its range contains $H$, which has unit norm, giving
$\|\mathcal D_H(Q_a)\|_{\mathrm{HS}}^2\geq|(H|Q_a)|^2$.
The identity component vanishes because $\operatorname{tr}_D Q_a=0$.
This is the conserved-operator projection underlying the usual memory
bounds \cite{Mazur1969,Suzuki1971}.

In an orthonormal energy basis define
\[
 \mu_Q=\frac1{mD}\sum_{a,j,k}
       |(Q_a)_{jk}|^2\delta_{E_j-E_k}.
\]
Hermiticity makes the measure symmetric, and $Q_a^2=I$ gives total mass one.
The zero-frequency mass is exactly \eqref{eq:charge-dephasing-weight};
the second moment is $g^2$.  Every nonzero-frequency cosine has zero
Ces\`aro mean.  Removing the nonnegative mass $p\delta_0$ and using
$1-\cos x\leq x^2/2$ proves \eqref{eq:charge-residual-bound}.
The inequality $\overline C(t)\geq2p_\infty-1$ follows from
$\cos x\geq-1$.

For simple spectrum,
$p_\infty=(mD)^{-1}\sum_{\alpha,a}
|\langle E_\alpha|Q_a|E_\alpha\rangle|^2$.
Since $Q_a=2n_a-1$ and $n_a^2=n_a$,
$1-\langle Q_a\rangle_\alpha^2=4\operatorname{Var}_\alpha(n_a)$.
Alternatively, expand the square of
$\sum_bP_{b\alpha}Q_a(b)$ and use
$\sum_aQ_a(b)Q_a(c)=m-2d_H(b,c)$.  These give the two forms of
\eqref{eq:charge-occupation-dispersion}.
\end{proof}

Equation~\eqref{eq:charge-occupation-dispersion} gives the elastic
weight as the mean squared polarization of the modes in the energy
eigenstates. The difference $p_\infty-p_E$ is the projection weight
on conserved operators orthogonal to $H$. At simple spectrum, all
such conserved operators are functions of $H$; a degenerate eigenspace
can also support nonscalar conserved operators.

Let $C(t)=\mathbb E\,\overline C(t)$ and
$\pi_\infty=\mathbb E p_\infty$.  The collective energy-orthogonal and
inelastic memories used in the figures are
\begin{equation}
 \mathcal C_E(t)=\frac{C(t)-p_E}{1-p_E},\qquad
 \mathcal C_{\mathrm{inel}}(t)
 =\frac{C(t)-\pi_\infty}{1-\pi_\infty}.
 \label{eq:charge-ensemble-residuals}
\end{equation}
These are ratios formed after averaging over disorder.  In particular,
$\mathcal C_{\mathrm{inel}}$ is not the disorder mean of the separately
normalized sample curves.  The exact angular mean of the commutator gives
\begin{equation}
 \tau_{N,\kappa}
 =\left[\frac{N(N-1)(1+\kappa^2)}{32(N-4)}\right]^{1/2},
 \qquad \mathbb E g^2=\tau_{N,\kappa}^{-2}.
 \label{eq:charge-deterministic-time}
\end{equation}
Whenever $\pi_\infty<1$, the inherited inelastic bound is
\begin{equation}
 1-\mathcal C_{\mathrm{inel}}(t)
 \leq\frac{t^2}{2\tau_{N,\kappa}^2(1-\pi_\infty)},\qquad
 \tau_{\mathrm{inel}}
 =\tau_{N,\kappa}\sqrt{1-\pi_\infty}.
 \label{eq:charge-inelastic-curvature}
\end{equation}
Subtracting and normalizing the conserved component therefore changes the
initial curvature scale as well as the late-time average.

\subsection{Numerical protocol and verification}
\label{subsec:charge-numerical-protocol}

We use $256$, $256$, $128$, and $32$ independent fixed-radius realizations
at $N=10,14,18,22$, respectively, and evaluate $\kappa=0,4,16,64$ on the same
direction pairs.  All calculations use one parity block and all $m$ parity-preserving
normal-mode charges.  A real Schur decomposition of the quadratic
single-particle matrix is corrected to determinant $+1$; this avoids
exchanging the parity blocks.  Conditional orthogonal invariance permits
the independent quartic direction to be sampled directly in this normal
frame.  The program records the quartic directions and the ordered signed
quadratic frequencies. The latter can differ across Schur implementations
at the same seed. The quartic direction is sampled in that frame, so
a change of ordering or sign can change the individual Hamiltonian
while preserving its ensemble law.

For each Hamiltonian we compute the full spectral decomposition and the
matrix elements of every $Q_a$.  The memory is evaluated from its finite
cosine measure, and $p_\infty$ from the zero-frequency blocks.  No time
interval is fitted to estimate this elastic contribution.  The dimensionless
grid $x=t/\tau_{N,\kappa}$ runs from zero to $128$, with logarithmic
resolution at short and long times and a linear grid between $0.1$ and $5$.
Because $\tau_{N,\kappa}$ is deterministic, all realizations at a given
$(N,\kappa)$ correspond to the same physical time.  The distinct sample
curvature times are retained in the data but do not set the averaging grid.

The charges satisfy $Q_a^2=I$, zero trace, mutual commutation, and
$[B^\circ,Q_a]=0$.  Their direct even-Clifford representation was also
checked against the occupation-basis implementation.  Across the complete
data, the spectral second moments agree with the commutator norms to
relative error below $1.3\times10^{-13}$, and the largest apparent violation
of the samplewise quadratic lower bound is below $3\times10^{-15}$.
The finite-difference curvature check agrees to relative error below
$1.7\times10^{-5}$.  No unresolved eigenvalue degeneracies were found in
the sampled blocks.  At $\kappa=\infty$ the result is imposed analytically:
$C(t)=p_\infty=1$ for every physical time, and the normalized inelastic
memory is undefined because it has zero weight.

Uncertainty is estimated using $2000$ paired bootstrap resamples of the
disorder labels.  All charges are averaged within each realization before
resampling.  For every bootstrap replicate we recompute the ratios in
\eqref{eq:charge-ensemble-residuals}.  We report the first resolved crossing
of the ensemble curve at $C=1-\epsilon$, for $\epsilon=0.1,0.5$.
Crossings are linearly interpolated between adjacent saved times, and the
bracketing times are retained to expose the grid resolution.  Replicates
without a crossing are right censored beyond $x=128$; their censoring is
retained in the bootstrap intervals.

\subsection{Elastic weights and resolved losses of memory}
\label{subsec:charge-observations}

Figure~\ref{fig:charge-memory} and Table~\ref{tab:charge-plateaus-loss}
show a substantial separation between the local curvature and the time
needed for a prescribed loss of memory.  At the quartic endpoint, the
first resolved loss of $0.1$ occurs near $x=0.46$ at all four sizes,
close to its lower bound $\sqrt{0.2}$.  The larger-loss time and the
intermediate-coupling curves have a stronger size dependence.  At
$N=22,\kappa=64$, a loss of $0.1$ occurs at $x=6.48$, with a paired-bootstrap
$95\%$ interval $[5.90,7.19]$, approximately $14.5$ times the curvature
lower bound.  A loss of $0.5$ is not resolved on the sampled interval;
the conserved-weight bound below gives a stronger explanation for its
absence in the realized ensemble.
These statements concern the ensemble curve, rather than the mean of
individual realization crossing times.

\begin{figure}[t]
 \centering
 \includegraphics[width=.96\textwidth]{figures/charge_memory.pdf}
 \caption{Ensemble-averaged quadratic charge memory in the fixed-radius
 ensemble.  Bands are pointwise $95\%$ bootstrap intervals.  Dashed colored
 lines show the independently computed elastic weights; they need not equal
 the memory at the last plotted time.  The dotted curve is the analytic
 ensemble lower bound $1-x^2/2$.}
 \label{fig:charge-memory}
\end{figure}

\begin{table}[t]
\centering\small
\begin{tabular}{rrrrrr}
\toprule
$N$ & $\kappa$ & $p_E$ & $\widehat\pi_\infty$ [95\% CI] & $x_{0.1}$ & $x_{0.5}$ \\
\midrule
10 & 0 & 0.000 & 0.0527 [0.0516, 0.0539] & 0.46 & 1.14 \\
10 & 4 & 0.188 & 0.5724 [0.5666, 0.5783] & 0.56 & 4.56 \\
10 & 16 & 0.199 & 0.8874 [0.8806, 0.8938] & 2.38 & $\infty^{\ast}$ \\
10 & 64 & 0.200 & 0.9737 [0.9694, 0.9778] & $\infty^{\ast}$ & $\infty^{\ast}$ \\
\addlinespace[2pt]
14 & 0 & 0.000 & 0.0179 [0.0177, 0.0180] & 0.46 & 1.16 \\
14 & 4 & 0.134 & 0.3200 [0.3177, 0.3222] & 0.55 & 2.99 \\
14 & 16 & 0.142 & 0.7462 [0.7402, 0.7518] & 1.71 & $>128$ \\
14 & 64 & 0.143 & 0.9342 [0.9297, 0.9387] & $>128$ & $\infty^{\ast}$ \\
\addlinespace[2pt]
18 & 0 & 0.000 & 0.005131 [0.005100, 0.005164] & 0.46 & 1.17 \\
18 & 4 & 0.105 & 0.1739 [0.1731, 0.1748] & 0.55 & 2.84 \\
18 & 16 & 0.111 & 0.5734 [0.5668, 0.5795] & 1.62 & $>128$ \\
18 & 64 & 0.111 & 0.8840 [0.8771, 0.8902] & 7.87 & $\infty^{\ast}$ \\
\addlinespace[2pt]
22 & 0 & 0.000 & 0.001501 [0.001492, 0.001509] & 0.46 & 1.18 \\
22 & 4 & 0.086 & 0.1077 [0.1073, 0.1082] & 0.55 & 2.74 \\
22 & 16 & 0.091 & 0.3689 [0.3597, 0.3773] & 1.54 & 12.14 \\
22 & 64 & 0.091 & 0.8131 [0.7987, 0.8256] & 6.48 & $\infty^{\ast}$ \\
\bottomrule
\end{tabular}
\caption{Exact energy-projection weight $p_E$, estimated full elastic weight, and first resolved losses of the ensemble-averaged charge memory. Here $x_\epsilon=t_\epsilon/\tau_{N,\kappa}$. The plateau is obtained from spectral dephasing, rather than from the final plotted time. The symbol $\infty^{\ast}$ certifies that $2\widehat\pi_\infty-1>1-\epsilon$, excluding the crossing at every time for the realized finite ensemble; this is not a population certainty. The symbol $>128$ records only grid censoring. Crossing brackets, operational censoring flags, and paired-bootstrap intervals are supplied in the numerical data.}
\label{tab:charge-plateaus-loss}
\end{table}

The elastic contribution increases strongly with the quadratic deformation
and decreases with $N$ over the sizes studied.  At $\kappa=64$ the estimates
of $\pi_\infty$ are $0.9737$, $0.9342$, $0.8840$, and $0.8131$.
For $N=22$ its $95\%$ interval is $[0.7987,0.8256]$, while the exact
linear-energy contribution is only $p_E=0.09089$.  Removing that contribution
leaves an elastic weight $0.7944$ in $\mathcal C_E$.  At the same size
and $\kappa=4$, the energy-orthogonal elastic weight is $0.02424$.
Figure~\ref{fig:charge-elastic} displays these two levels of conserved
overlap.  Their size dependence is reported directly, without extrapolating
a localization threshold from four sizes.

The all-time bound in Proposition~\ref{prop:charge-conserved} is also
informative after averaging over a fixed set of realizations:
$\widehat C(t)\geq2\widehat\pi_\infty-1$ for every $t$.  At
$N=22,\kappa=64$ this lower bound is $0.6261$, so a raw loss of $0.5$ is
impossible for that finite-ensemble curve at any time, not merely absent
from the sampled interval.  All four $\kappa=64$ finite-ensemble means
have $\widehat\pi_\infty>0.75$ and hence the same obstruction to a
$0.5$ loss.  At $N=10,\kappa=64$, the lower bound (approximately $0.9474$) also
excludes a $0.1$ loss.  These are exact consequences of the computed
finite-ensemble elastic weights, up to numerical roundoff.  The corresponding
population statements retain the disorder-estimation uncertainty; the
crossing data preserve their operational grid-censoring flags.

\begin{figure}[t]
 \centering
 \includegraphics[width=.96\textwidth]{figures/charge_elastic_plateau.pdf}
 \caption{Left: the full elastic weight with $95\%$ bootstrap intervals
 (solid lines) and the exact projection onto the Hamiltonian (dashed
 lines).  Right: the residual elastic weight
 $(\pi_\infty-p_E)/(1-p_E)$ after removing the Hamiltonian component.
 All weights come from spectral projections.}
 \label{fig:charge-elastic}
\end{figure}

Subtracting the dephased component removes the zero-frequency atom.  The curves in
Figure~\ref{fig:charge-residual} retain a measurable finite-time dependence
despite the high original elastic weight. At $N=22$, $\kappa=64$, the
first half-loss on the interpolated inelastic curve occurs at
$x=5.99$ with pointwise bootstrap interval $[5.63,6.34]$.
Using the plug-in scale $\tau_{N,\kappa}\sqrt{1-\widehat\pi_\infty}$
gives a half-loss time of $13.85$ with bootstrap interval
$[13.02,14.74]$. The corresponding population lower bound is one
in units of $\tau_{\rm inel}$. The zero Ces\`aro mean of the residual
follows directly from the dephasing projection.

\begin{figure}[t]
 \centering
 \includegraphics[width=.98\textwidth]{figures/charge_residual_memory.pdf}
 \caption{Two conserved-component subtractions applied to the same
 ensemble data.  Top: the collective memory orthogonal to the Hamiltonian,
 with its residual elastic weight shown by dashed lines.  Bottom: the
 collective inelastic memory after removing the full energy-diagonal
 projection.  Both rows use the deterministic time
 $x=t/\tau_{N,\kappa}$; the bottom row has the distinct initial scale
 in \eqref{eq:charge-inelastic-curvature}.  Bands are paired-bootstrap
 $95\%$ intervals for the ratios of ensemble means.}
 \label{fig:charge-residual}
\end{figure}

The observed scale separation has two identifiable contributions:
the weight retained by conserved energy-diagonal components and the
frequency distribution of the remaining charge matrix elements.
The exact cosine representation measures both within the same spectral
decomposition.  A long-lived total memory can consequently be examined
together with its elastic weight and its residual dynamics, with no
identification of a finite-time shoulder as an additional thermodynamic
phase.

\section{Frequency moments and a monotone memory diagnostic}
\label{sec:charge-frequency}

The nonnegative symmetric frequency measure in Section~\ref{sec:charge-results}
connects the initial commutator bound to the full autocorrelation.
Its fourth moment gives a further exact constraint, while a positive
time average provides a relaxation diagnostic with a unique crossing.
Throughout this section, averages include all $m=N/2$ normal-mode
charges. The expectation over the quartic direction is taken at fixed
normalized quadratic Hamiltonian $B^\circ=\sum_a\lambda_aQ_a$,
$\sum_a\lambda_a^2=1$.

\begin{theorem}[Fourth Liouvillian moment]
\label{thm:charge-fourth-moment}
For even $N\geq10$, put
\[
 d=\binom N4,\qquad M=2\binom{N-2}{3},\qquad
 K=4\binom{N-4}{3}+4(N-4).
\]
The second and fourth frequency moments are
\begin{align}
 \gamma_2(N,\kappa)
 &:=\E_u\frac1m\sum_a\|[H_\kappa^\circ,Q_a]\|_{\mathrm{HS}}^2
 =\frac{32(N-4)}{N(N-1)(1+\kappa^2)},\nonumber\\
 \gamma_4(N,\kappa)
 &:=\E_u\frac1m\sum_a
   \|[H_\kappa^\circ,[H_\kappa^\circ,Q_a]]\|_{\mathrm{HS}}^2
 =\frac{\alpha_N+\kappa^2\beta_N}{(1+\kappa^2)^2},
 \label{eq:charge-exact-fourth}\\
 \alpha_N&=\frac{16(3M^2/2+MK)}{d(d+2)},\qquad
 \beta_N=\frac{512(N-4)(2N-9)}{N^2(N-1)(N-3)}.
 \label{eq:charge-fourth-coefficients}
\end{align}
After averaging over the quartic direction and the charges, these moments are independent of the individual quadratic singular values.
They hold in either parity block and in the full normalized trace.
\end{theorem}
\begin{proof}
The second-moment identity was proved in
Theorem~\ref{thm:quadratic_initial_scales}. Write
$L_I=[\Gamma_I,\,\cdot\,]$, $L_A=\sum_Iu_IL_I$, and
$L_B=[B^\circ,\,\cdot\,]$. Since $L_BQ_a=0$,
\[
 [H_\kappa^\circ,[H_\kappa^\circ,Q_a]]
 =\frac{L_A^2Q_a+\kappa L_BL_AQ_a}{1+\kappa^2}.
\]
The mixed scalar product has zero angular expectation by $u\mapsto-u$.
The fourth spherical moment of $u$ is the sum of three Kronecker
pairings divided by $d(d+2)$.

There are $M$ quartic monomials anticommuting with a given $Q_a$,
and $L_I^2Q_a=4Q_a$ for these monomials.
The pairing with operator order $I,I,J,J$ therefore contributes
$16M^2$ to $\E_u(Q_a|L_A^4Q_a)$ before division by $d(d+2)$.
For the order $I,J,J,I$, the product $\Gamma_IQ_a$ is again a
quartic monomial. It anticommutes with exactly $K$ quartic monomials:
their index sets intersect its four indices in either one or three
places. This contraction contributes $16MK$.
For the remaining order $I,J,I,J$, both $I$ and $J$ must
anticommute with $Q_a$ and commute with each other. For every fixed
$I$, exactly $M/2$ of the eligible $J$ commute with it. Indeed, fix
the three indices of $J$ outside the selected mode pair; of the two
possible indices inside that pair, exactly one makes $|I\cap J|$
even. This gives $16M^2/2$, proving $\alpha_N$.

For $I$ let $S(I)$ be its singly occupied mode pairs and
$\nu(I)=|S(I)|$. Quadratic adjoint action preserves Clifford degree.
Orthogonality and $\E u_Iu_J=\delta_{IJ}/d$ give
\[
 \E_u\|L_BL_AQ_a\|_{\mathrm{HS}}^2
 =\frac{16}{d}\sum_{I:a\in S(I)}\sum_{b\in S(I)}\lambda_b^2.
\]
Average over $a$ and use permutation symmetry of the mode pairs
together with $\sum_b\lambda_b^2=1$. The result is
$16\sum_I\nu(I)^2/(m^2d)$.
The counts for $\nu=4,2,0$ are, respectively,
$16\binom m4$, $4\binom m2(m-2)$, and $\binom m2$.
Thus
\[
 \sum_I\nu(I)^2
 =256\binom m4+16\binom m2(m-2)
 =\frac83m(m-1)(m-2)(4m-9),
\]
which simplifies to $\beta_N$.
All orthogonality steps concern quartic monomials and are valid for
$N>8$ in either parity block. In the fourth-order spherical
contractions each paired Clifford label occurs twice; their products
therefore have the same scalar trace in both blocks.
\end{proof}

We checked these coefficients using all 672 charge directions,
without new disorder sampling. Direct double commutators determine
the coefficients of $1$, $\kappa$, and $\kappa^2$ in each realization.
Independent energy-basis calculations at $N=10,14$ check the fourth
frequency moment for one direction per size.
Table~\ref{tab:frequency-validation} reports the sample averages of
the two nonzero angular coefficients. Bootstrap units are complete
disorder samples, with 2,000 resamples. This calculation tests a
different operator moment from the initial curvature.

\begin{table}[tbp]
\centering\small
\caption{Validation of the fourth Liouvillian moment. Each entry is the sample coefficient divided by its exact angular expectation; brackets give 95\% bootstrap intervals over complete disorder samples.}
\label{tab:frequency-validation}
\begin{tabular}{rrrr}\toprule
$N$ & Samples & $\widehat\alpha_N/\alpha_N$ & $\widehat\beta_N/\beta_N$ \\ \midrule
10 & 256 & 0.9977 [0.9883,1.0076] & 1.0075 [0.9904,1.0264] \\
14 & 256 & 1.0000 [0.9968,1.0033] & 0.9933 [0.9850,1.0015] \\
18 & 128 & 0.9990 [0.9967,1.0010] & 0.9953 [0.9900,1.0009] \\
22 & 32 & 1.0010 [0.9988,1.0033] & 1.0040 [0.9952,1.0121] \\
\bottomrule\end{tabular}
\end{table}

\subsection{Positive time averaging and moment bounds}

Let $\overline\mu_Q$ be the charge- and disorder-averaged symmetric
frequency probability measure, let
$\pi_\infty=\overline\mu_Q(\{0\})<1$, and define its normalized
inelastic part by
\[
 \nu=\frac{\overline\mu_Q-\pi_\infty\delta_0}{1-\pi_\infty}.
\]
The disorder expectation is taken before this normalization.
For $T>0$, the exponentially averaged inelastic memory is
\begin{equation}
 \mathcal L(T)=\frac1T\int_0^\infty e^{-t/T}\mathcal C_{\mathrm{inel}}(t)\,dt
 =\int\frac{\nu(d\omega)}{1+T^2\omega^2}.
 \label{eq:charge-laplace-memory}
\end{equation}
It decreases continuously and strictly from one to zero. In
particular, its half-response time is always finite and unique.
This average is useful when the unaveraged autocorrelation has
oscillations or several crossings.

\begin{proposition}[Two-moment memory bounds]
\label{prop:charge-laplace-bounds}
Suppose $0<\mu_2=\int\omega^2\nu(d\omega)<\infty$ and
$\mu_4=\int\omega^4\nu(d\omega)<\infty$. Then
\begin{equation}
 \frac1{1+T^2\mu_2}\leq\mathcal L(T)
 \leq1-\frac{T^2\mu_2^2}{\mu_2+T^2\mu_4}.
 \label{eq:charge-laplace-bounds}
\end{equation}
For the present ensemble,
$\mu_2=\gamma_2/(1-\pi_\infty)$ and
$\mu_4=\gamma_4/(1-\pi_\infty)$.
The half-response time obeys
$T_{1/2}\geq\mu_2^{-1/2}=\tau_{\mathrm{inel}}$.
If $\mu_4<2\mu_2^2$, it also satisfies
\begin{equation}
 T_{1/2}\leq\sqrt{\frac{\mu_2}{2\mu_2^2-\mu_4}}.
 \label{eq:charge-laplace-upper-time}
\end{equation}
If $\mu_4\geq2\mu_2^2$, these two moments alone allow arbitrarily
large $T_{1/2}$ among symmetric frequency measures without a zero atom.
\end{proposition}
\begin{proof}
Set $X=\omega^2$. Jensen's inequality for
$(1+T^2X)^{-1}$ gives the lower bound. Cauchy--Schwarz gives
\[
 \E\frac{X}{1+T^2X}
 \geq\frac{(\E X)^2}{\E[X(1+T^2X)]},
\]
which gives the upper bound after using
$\mathcal L=1-T^2\E[X/(1+T^2X)]$.
Monotonicity and both endpoint limits follow by dominated convergence
and $\nu(\{0\})=0$. Solving the upper bound for
$\mathcal L(T)\leq1/2$ proves \eqref{eq:charge-laplace-upper-time}.

For the final assertion, choose $0<a<\mu_2$ and let $X$ have two
values $a$ and
$b=(\mu_4-a\mu_2)/(\mu_2-a)$, with probability
$p=(b-\mu_2)/(b-a)$ at $a$.
This law has exactly $\E X=\mu_2$ and $\E X^2=\mu_4$.
Place each mass symmetrically at $\pm\sqrt X$.
As $a\downarrow0$, $p\to1-\mu_2^2/\mu_4\geq1/2$;
the remaining mass at $b\to\mu_4/\mu_2$ makes the limiting
$\mathcal L(T)$ strictly greater than $1/2$ for every finite $T$,
including the equality case. Its half-response time therefore diverges,
although the two moments stay fixed and no member of the sequence
has a zero-frequency atom.
\end{proof}

For the measured charge ensemble at $\kappa=64$, the inelastic moment
ratios $\widehat\mu_4/\widehat\mu_2^2$ are $128.3$, $301.0$, $517.7$,
and $825.7$ for $N=10,14,18,22$. The last has a $95\%$ whole-sample
bootstrap interval $[770.2,893.0]$. These are ratios of empirical
ensemble moments with the elastic component removed before
normalization. They lie well inside the range where two moments alone
give no uniform upper half-response time.

The exact fourth moment adds a finite-time constraint to the curvature
bound, and also identifies its limitation. Low-frequency inelastic
weight can delay relaxation while leaving prescribed low-order
frequency moments unchanged. Section~\ref{sec:resonance-memory}
examines a concrete mechanism for this separation through near-resonant
mixing of quadratic occupation states.

\section{Resolved resonances and the time scale of residual memory}
\label{sec:resonance-memory}

The fixed-sample expansion in Proposition~\ref{prop:charge-perturbative}
is singular at a quadratic resonance. We now resolve this singularity
exactly for an isolated pair, derive its disorder-averaged consequence,
and measure the accuracy of the resulting approximation against the full
Hamiltonian. The distinction between these three steps is essential:
the pair calculation is exact, its averaging theorem has explicit
probabilistic hypotheses, and the all-pair approximation to SYK is tested
without assuming that these hypotheses control the full many-body model.

\subsection{Exact pair weights and a local isolation criterion}

Put $\epsilon=\kappa^{-1}$ and temporarily use
$\widetilde H=B^\circ+\epsilon A^\circ$. Its eigenvectors coincide with
those of $H_\kappa^\circ$, while its frequencies must be divided by
$\sqrt{1+\epsilon^2}$ to recover the physical time convention.
For an unordered pair $n,l$ of quadratic occupation states, define
\begin{align}
 \Delta_{nl}&=b_n-b_l,&
 d_{nl}&=A^\circ_{nn}-A^\circ_{ll},&
 a_{nl}&=A^\circ_{nl},\\
 \delta_{nl}&=\Delta_{nl}+\epsilon d_{nl},&
 \Omega_{nl}^2&=\delta_{nl}^2+4\epsilon^2|a_{nl}|^2,&
 L_{nl}&=\frac{4\epsilon^2|a_{nl}|^2}{\Omega_{nl}^2}.
 \label{eq:resonance-pair-data}
\end{align}
Write $h_{nl}=d_H(n,l)$ and
$w_{nl}=2h_{nl}/(mD)$. If this two-dimensional block is isolated and all
other occupation states are frozen, then
\begin{align}
 1-\overline C_{\widetilde H}(t)&=w_{nl}L_{nl}[1-\cos(\Omega_{nl}t)],\nonumber\\
 1-p_\infty&=w_{nl}L_{nl},\qquad
 -\overline C_{\widetilde H}''(0)=4w_{nl}\epsilon^2|a_{nl}|^2.
 \label{eq:resonance-pair-exact}
\end{align}
If $\Omega_{nl}=0$, this block has no inelastic weight and we set $L_{nl}=0$. To verify
\eqref{eq:resonance-pair-exact}, remove the scalar part of the pair
Hamiltonian and rotate the transverse Pauli component into the $x$
direction. Its axis makes an angle with the $z$ axis whose squared sine
is $L_{nl}$. A charge with $q_a(n)=q_a(l)$ is constant on this block.
For each of the $h_{nl}$ charges with opposite signs, the block trace
contributes $2L_{nl}[1-\cos(\Omega_{nl}t)]$ to its loss. Division by $mD$
gives the stated weight. This also fixes the factor of two associated
with unordered pairs.

The expressions add exactly for disjoint isolated blocks. Summing over
\emph{all} nonzero quartic edges instead defines the unfitted prediction
\begin{align}
 S_{\rm pair}(\epsilon)&=\sum_{n<l}w_{nl}L_{nl},\nonumber\\
 C_{\rm pair}(t)&=1-\sum_{n<l}w_{nl}L_{nl}
 \left[1-\cos\!\left(\frac{\Omega_{nl}t}{\sqrt{1+\epsilon^2}}\right)\right].
 \label{eq:resonance-all-pair}
\end{align}
This sum is neither an exact decomposition nor a bound for the full
model. At a fixed nonresonant sample, however, its leading
$\epsilon^2$ coefficient agrees exactly with
\eqref{eq:charge-nonresonant}. Its initial curvature agrees with the
full-model curvature at every $\epsilon$, since
\begin{equation}
 -C_{\rm pair}''(0)
 =\frac{4\epsilon^2}{1+\epsilon^2}
   \sum_{n<l}w_{nl}|a_{nl}|^2
 =\frac1m\sum_a\|[H_\kappa^\circ,Q_a]\|_{\rm HS}^2.
 \label{eq:resonance-curvature-match}
\end{equation}
Here the Hilbert--Schmidt norm uses the normalized block trace.
Resumming the detuning changes the elastic weight and higher time
coefficients while preserving this exact second moment.

A concrete sufficient condition for local pair accuracy is available
from a block resolvent. Write
$H=\left(\begin{smallmatrix}H_P&V\\V^\dagger&H_R\end{smallmatrix}\right)$,
where $P$ projects onto the pair and $H_P$ has eigenvalue gap $\Omega>0$.
Let $\psi$ be a normalized eigenvector of $H$ with eigenvalue $E$ and
\[
 \operatorname{dist}(E,\operatorname{spec}H_R)\geq\eta>0,
 \qquad \nu=\|V\|_{\rm op},\qquad \sigma=\nu^2/\eta<\Omega/2.
\]
Then there is a unique eigenvalue of $H_P$ within $\sigma$ of $E$.
For its normalized eigenvector $\phi$, every charge that is block
diagonal with respect to $P\oplus R$ and has operator norm at most one
satisfies
\begin{equation}
 \left|\langle\psi,Q\psi\rangle-\langle\phi,Q\phi\rangle\right|
 \leq \frac{2\nu^2}{\eta^2}
      +\frac{2\sigma}{\Omega-\sigma}.
 \label{eq:resonance-local-control}
\end{equation}
Indeed, the eliminated component is
$(E-H_R)^{-1}V^\dagger P\psi$, of norm at most
$(\nu/\eta)\|P\psi\|$. The normalized pair component obeys a
$2\times2$ eigenvalue equation with self-energy
$V(E-H_R)^{-1}V^\dagger$, whose norm is at most $\sigma$.
Its component along the other eigenvector of $H_P$ is bounded by
$\sigma/(\Omega-\sigma)$. The trace-distance bound for pure states
and the outside probability give \eqref{eq:resonance-local-control}.
The difference between the squared charge expectations is at most twice
this bound. A sparse graph of near-resonant pairs alone does not imply
the spectral separation $\eta$ or a small self-energy; the numerical
graph diagnostic below therefore does not certify a many-body error bound.

\subsection{An averaging theorem and two distinct time scales}

We next consider an ensemble of exactly isolated two-level problems.
The detuning $\Delta$, matrix element $a$, diagonal shift $d$, and
nonnegative charge weight $w\leq1$ may be dependent. This dependence is
kept explicitly in the conditional density of $\Delta$.

\begin{theorem}[Resonance averaging for an isolated pair]
\label{thm:resonance-average}
Suppose $\Delta$, conditional on $(a,d,w)$, has a density
$\rho(\Delta\mid a,d,w)$ bounded by a deterministic finite constant
and continuous at zero almost surely. Assume $d$ is finite almost surely,
and set
\begin{equation}
 A_0=\E\!\left[w|a|\rho(0\mid a,d,w)\right]>0,\qquad
 B_0=\E[w|a|^2]\in(0,\infty).
 \label{eq:resonance-constants}
\end{equation}
For
\[
 L_\epsilon=
 \frac{4\epsilon^2|a|^2}{(\Delta+\epsilon d)^2+4\epsilon^2|a|^2},
 \qquad
 \Omega_\epsilon^2=(\Delta+\epsilon d)^2+4\epsilon^2|a|^2,
\]
let $D_\epsilon=\E[wL_\epsilon]$ be the mean elastic deficit and
$G_\epsilon^2=\E[wL_\epsilon\Omega_\epsilon^2]$ the mean initial curvature.
As $\epsilon\to0$,
\begin{equation}
 D_\epsilon\sim2\pi A_0|\epsilon|,\qquad
 G_\epsilon^2=4B_0\epsilon^2,\qquad
 \tau_{{\rm inel},\epsilon}^2
 :=\frac{D_\epsilon}{G_\epsilon^2}
 \sim\frac{\pi A_0}{2B_0|\epsilon|}.
 \label{eq:resonance-linear-law}
\end{equation}
Moreover, uniformly for $s\geq0$,
\begin{align}
 \Phi_\epsilon(s)
 &:=\frac{\E[wL_\epsilon
       \{1-\cos(\Omega_\epsilon s/|\epsilon|)\}]}{D_\epsilon}
 \longrightarrow
 \Phi(s)=\frac{\E[w|a|\rho(0\mid a,d,w)F(s|a|)]}{A_0},
 \label{eq:resonance-time-limit}\\
 F(z)&=\frac1\pi\int_{\mathbb R}
 \frac{1-\cos(2z\sqrt{1+y^2})}{1+y^2}\,dy.
 \label{eq:resonance-kernel}
\end{align}
For each $\theta\in(0,1)$, the first time at which the normalized
inelastic loss reaches $\theta$ obeys
\begin{equation}
 t_\theta=\Theta(|\epsilon|^{-1}),\qquad
 t_\theta/\tau_{{\rm inel},\epsilon}=\Theta(|\epsilon|^{-1/2}).
 \label{eq:resonance-two-scales}
\end{equation}
These statements concern the isolated-pair ensemble and finite sums
of disjoint blocks satisfying the same hypotheses.
\end{theorem}

\begin{proof}
The terms with $a=0$ contribute zero. Otherwise make the substitution
$\Delta=2|\epsilon||a|y-\epsilon d$ in the conditional expectation:
\begin{equation}
 \frac{D_\epsilon}{|\epsilon|}
 =2\E\!\left[w|a|\int_{\mathbb R}
 \frac{\rho(2|\epsilon||a|y-\epsilon d\mid a,d,w)}{1+y^2}\,dy\right].
 \label{eq:resonance-substitution}
\end{equation}
The density bound and Cauchy--Schwarz imply an integrable dominating
function, since $\E[w|a|]<\infty$. Continuity at zero then gives
$2\pi A_0$. The identity for $G_\epsilon^2$ follows by direct
cancellation of the denominator. The same substitution in the loss
introduces the bounded factor
$1-\cos(2s|a|\sqrt{1+y^2})$. Replacing the transformed density by its
value at zero costs at most twice its weighted $L^1$ difference,
independently of $s$. This proves uniform convergence in
\eqref{eq:resonance-time-limit}, including the normalization by
$D_\epsilon$.

The kernel is continuous, $F(0)=0$, and $0\leq F\leq2$.
The substitution $u=\sqrt{1+y^2}$ expresses its cosine term as the
Fourier transform of an integrable density on $[1,\infty)$, so
$F(z)\to1$ as $z\to\infty$. Weighted dominated convergence gives
$\Phi(0)=0$ and $\Phi(s)\to1$. There are thus constants
$0<c_\theta<C_\theta<\infty$ for which $\Phi(s)<\theta$ throughout
$[0,c_\theta]$ and $\Phi(C_\theta)>\theta$, with strict margins.
Uniform convergence and continuity of the finite-$\epsilon$ loss
place its first crossing between $c_\theta/|\epsilon|$ and
$C_\theta/|\epsilon|$. No monotonicity assumption is used.
Equation~\eqref{eq:resonance-linear-law} completes the proof.
\end{proof}

For each fixed nonzero detuning the deficit is quadratic in
$\epsilon$. Averaging gives a linear term because resonant pairs can
have order-one mixing. In fact,
\[
 \lim_{\epsilon\to0}
 \frac{\E\!\left[w\,\mathbf 1_{\{|\Delta+\epsilon d|\leq2|\epsilon a|\}}\right]}
      {|\epsilon|}=4A_0 .
\]
The substitution in \eqref{eq:resonance-substitution}, restricted to
$-1\leq y\leq1$ and applied to the indicator, proves this limit.
On this event $L_\epsilon\geq1/2$ almost surely. The mass in the
display is weighted by the same charge factor $w$ as the deficit.

There is also a nonuniformity in time. Rescaling $u=2zy$ in
\eqref{eq:resonance-kernel} gives
\[
 \frac{F(z)}z=\frac2\pi\int_{\mathbb R}
 \frac{1-\cos\sqrt{u^2+4z^2}}{u^2+4z^2}\,du\longrightarrow2,
\]
using the integrable majorant $\min(1/2,2/u^2)$. Its integral times $2/\pi$ bounds $F(z)/z$ uniformly for $z>0$.
Since $\rho$ is bounded and $\E[w|a|^2]<\infty$, dominated convergence
over the pair parameters gives
\[
 \lim_{s\downarrow0}\frac{\Phi(s)}s=
 \frac{2\E[w|a|^2\rho(0\mid a,d,w)]}{A_0}.
\]
Thus the limiting loss has a linear cusp, although the initial loss at
each fixed nonzero $\epsilon$ is quadratic by \eqref{eq:resonance-linear-law}.
The curvature-based lower time scale is therefore parametrically
smaller than a fixed fractional relaxation time in this controlled
reduced model.

The kernel also has the finite-interval representation
$F(s)=\int_0^{2s}J_0(u)\,du$, where $J_0$ is the Bessel function.
Indeed, Tonelli's theorem applied to \eqref{eq:resonance-kernel}
gives its Laplace transform $2/[p\sqrt{p^2+4}]$ for $p>0$,
which is also the transform of the Bessel integral. This furnishes
a finite-interval check of the limiting half-loss time.

As an explicit check, take $w=a=1$, $d=0$, and a standard normal
$\Delta$ in the Hamiltonian $(\Delta/2)\sigma_z+\epsilon\sigma_x$.
Gaussian integration gives
\begin{equation}
 D_\epsilon=\sqrt{2\pi}|\epsilon|\,
 \operatorname{erfcx}(\sqrt2|\epsilon|),\qquad
 \tau_{{\rm inel},\epsilon}
 \sim\frac{(2\pi)^{1/4}}{2\sqrt{|\epsilon|}}.
 \label{eq:resonance-gaussian}
\end{equation}
The first solution of $F(s)=1/2$ is $s=0.255505922$.
At $\epsilon^{-1}=16,64,256,1024$, direct integration gives scaled
half-loss times $\epsilon t_{1/2}=0.283428,0.262244,0.257176,0.255923$.
The corresponding ratios $t_{1/2}/\tau_{{\rm inel},\epsilon}$ are
$1.5033,2.6832,5.2142,10.3534$. The asymptotic ratio is
$0.322765\sqrt{\epsilon^{-1}}$.
We evaluate the oscillatory tail after setting
$u=\sqrt{1+y^2}$; tightening the adaptive Fourier quadrature tolerance
from $10^{-10}$ to $10^{-12}$ changes every scaled half-loss root by
less than $6\times10^{-13}$. These are deterministic integration
checks, separate from the SYK sample statistics.

\begin{figure}[t]
 \centering
 \includegraphics[width=.98\linewidth]{figures/resonance_gaussian_control.pdf}
 \caption{An exactly defined two-level ensemble with Gaussian detuning.
 The elastic deficit approaches its linear resonance law (left), the
 first half-loss occurs at a nonzero limiting value of $\epsilon t$
 (middle), and its ratio to the curvature time grows as
 $\epsilon^{-1/2}$ (right). This figure tests
 Theorem~\ref{thm:resonance-average}; it is not a fit to SYK data.}
 \label{fig:resonance-gaussian}
\end{figure}

\subsection{Paired full-model tests and their limits}

We reconstruct $A^\circ$ and $B^\circ$ from all saved charge directions:
$256,256,128,32$ independent samples at $N=10,14,18,22$, respectively.
The same directions are used at every coupling. The all-pair sum
includes the diagonal shifts in \eqref{eq:resonance-pair-data} and has
no fitted parameters. Exact dephasing at $\kappa=4,16,64$ is reused;
$3360$ additional diagonalizations extend the paired calculation to
$\kappa=128,256,512,1024,2048$. Four additional diagonalizations at $\kappa=64$, one per size, reproduce the earlier elastic deficits to $1.9\times10^{-14}$, and
\eqref{eq:resonance-curvature-match} is verified to relative error
$4.5\times10^{-16}$. Confidence intervals below use $2000$ whole-sample
bootstrap resamples, paired across couplings; they quantify sampling
error and do not bound the approximation error.

\begin{table}[t]
 \centering
 \small
 \begin{tabular}{rrrrr}
 \toprule
 $N$ & $D_{64}$ & $S_{64}/D_{64}$ & $S_{2048}/D_{2048}$ & $f_{4,64}$\\
 \midrule
 $10$ & $0.02630$ & $1.0007\ [0.9972,1.0042]$ & $1.00005$ & $0.9540$\\
 $14$ & $0.06580$ & $1.0049\ [0.9947,1.0142]$ & $1.00023$ & $0.9827$\\
 $18$ & $0.11599$ & $0.9683\ [0.9553,0.9804]$ & $0.98922$ & $0.9876$\\
 $22$ & $0.18693$ & $0.8863\ [0.8650,0.9107]$ & $0.97094$ & $0.9913$\\
 \bottomrule
 \end{tabular}
 \caption{The all-pair prediction compared with exact full-model
 dephasing, with $D_\kappa=\E[1-p_\infty]$ and
 $S_\kappa=\E S_{\rm pair}(1/\kappa)$.
 Brackets are paired pointwise $95\%$ bootstrap intervals.
 The last column is the Hamming-distance-four fraction of $S_{64}$.
 Large-$\kappa$ agreement improves on these fixed samples; it does not
 establish an ensemble asymptotic exponent.}
 \label{tab:resonance-comparison}
\end{table}

Quartic matrix elements connect occupations at Hamming distance two
or four. At $\kappa=64$, four-mode flips account for $95.4\%$ to $99.1\%$
of the pair deficit; at $\kappa=2048$ they exceed $99.9\%$ for all four
sizes. The unresummed perturbative mean is already $4.449$ at
$N=22$, $\kappa=64$, compared with the exact deficit $0.18693$ and the
resolved pair prediction $0.16568$. At $N=10$ the same unresummed
mean is $260.1$, dominated by exceptionally small detunings. Resolving
individual resonances removes these artificial divergences, but
summing overlapping pairs can itself fail: at $\kappa=4$, its predicted
deficit is $1.137,1.876,2.777$ for $N=14,18,22$, exceeding the physical
upper bound of one.

To quantify a source of this failure, connect two occupations whenever
$|\delta_{nl}|\leq2|\epsilon a_{nl}|$. At $N=22$ the fraction of vertices
incident to at least two such edges is $0.9472,0.3536,0.03076,0.001862$
at $\kappa=4,16,64,256$, respectively. At $\kappa\geq1024$ this
fraction is zero in these sampled graphs, while the pair deficit still
underestimates the exact value by $4.11\%$ at $\kappa=1024$ and $2.91\%$
at $\kappa=2048$. This threshold graph alone does not explain the remaining discrepancy. At $\kappa=2048$
the paired $95\%$ interval for the $N=22$ ratio is $[0.9242,0.9939]$,
so the remaining discrepancy is resolved at the pointwise level.

\begin{figure}[t]
 \centering
 \includegraphics[width=.98\linewidth]{figures/resonance_pair_comparison.pdf}
 \caption{Unfitted resonance predictions from the same directions as the
 full dephasing calculation. The panels show the mean elastic deficit,
 the paired prediction-to-exact ratio, the fraction of occupations in
 multiple threshold-resonant pairs, and the fraction of the predicted
 deficit carried by four-mode flips. Shading in the ratio panel gives
 pointwise $95\%$ whole-sample bootstrap intervals. Exact zeros in the
 overlap fraction are displayed at $10^{-6}$, solely for the logarithmic
 axis; they remain zero in the released data.}
 \label{fig:resonance-pair}
\end{figure}

Elastic agreement is not sufficient for dynamical accuracy. At ten
prespecified times spanning $0\leq t/\tau_{N,\kappa}\leq128$, we compare
\eqref{eq:resonance-all-pair} with the exact charge correlator, after
subtracting each ensemble's own elastic weight and normalizing the
remaining weight. At $N=14$, $\kappa=64$, the largest observed absolute
difference is $0.02425$. At $N=22$, $\kappa=64$, it reaches $0.2022$ at
$t/\tau_{N,\kappa}\simeq16.45$, with paired pointwise $95\%$ interval
$[0.1827,0.2217]$ for the exact-minus-pair difference at that time.
The time was selected by maximizing the observed discrepancy over ten
points. The interval has no simultaneous coverage guarantee for the
maximum. The curvatures agree before inelastic normalization; the later
curves differ even after each is normalized by its own inelastic weight.

\begin{figure}[t]
 \centering
 \includegraphics[width=.9\linewidth]{figures/resonance_inelastic_comparison.pdf}
 \caption{Normalized inelastic memory at $\kappa=64$, with ensemble
 subtraction performed before normalization. The pair approximation
 reproduces much of the $N=14$ curve but decays too rapidly over part of the $N=22$ curve.
 Bands are pointwise $95\%$ paired whole-sample bootstrap intervals.
 Matching the exact short-time curvature does not fix the later curve.}
 \label{fig:resonance-dynamics}
\end{figure}

Four-mode flips dominate the predicted elastic deficit at large
deformation. At the two larger sizes the full-model deficits still
exceed the pair sums at $\kappa=2048$. Extending
Theorem~\ref{thm:resonance-average} to the full Hamiltonian would
require bounds on the effect of the complementary states and on the
distribution of near-resonant detunings.

\FloatBarrier
\section{Discussion}\label{sec:interpretation}

Fixing the coupling norms removes one source of spectral fluctuations.
The cubic trace gives the first remaining coefficient at short times,
and the fourth trace takes its place at the quadratic endpoint.
For filtered traces, the two numerical experiments answer different
questions. Independent repeats at fixed radii separate the directional
cumulant from covariance mixing. At $N=14$, $\kappa=4$, and $t=4$, the
three terms in the normalized fourth cumulant of the conditionally
centered trace are $0.8098$, $0.00494$, and $0.00359$. In the regression
experiment, prediction by low-degree moment features accounts for most
of the variance at $t=0$ but leaves a fourth cumulant at later times.
To measure the fourth cumulant at fixed higher moments would require
their conditional spectral law or a controlled approximation to it.

The four-size spacing scan resolves a shift of the crossover to larger
couplings and a widening between $N=10$ and $18$. A finer grid changes
the two smaller-size width estimates by about $0.04$. At $N=14$ and
$\kappa=8$ it takes direct averaging over radial shifts to determine
even the sign of the small Gaussian-minus-directional correction.
The Gaussian mean is analytic in a strip at every finite size, but the
available strip bound grows with $N$. An inference about a limiting
transition would need control of that size dependence.

For the quadratic charges, dephasing and short-time curvature constrain
different parts of the frequency distribution. At $N=22$, $\kappa=64$,
the Hamiltonian accounts for $0.09089$ of the charge weight, while
the measured total conserved fraction is $0.8131$. The all-time floor
of the empirical correlation is consequently about $0.6261$.
The normalized inelastic part reaches half-loss at about
$13.85$ in units of its estimated inelastic curvature time. For an isolated pair the
separation between these times follows from the detuning average.
In the full ensemble, four-mode occupation changes carry most of the
predicted pair deficit. Even when no occupation belongs to two
threshold-resonant pairs in the sample, a discrepancy in the elastic
weight remains. Equation~\eqref{eq:resonance-local-control} identifies
the additional spectral separation and self-energy estimates that
would give control of an individual pair.

The relation between the two measurements can be stated at the level of
spectral measures. Averaging over the $m$ charges gives the two-energy measure
\[
 \mathcal M_Q(dE,dE')=\frac1{mD}\sum_{a,\alpha,\beta}
 |(Q_a)_{\alpha\beta}|^2\,
 \delta_{E_\alpha}(dE)\delta_{E_\beta}(dE').
\]
Its image under $(E,E')\mapsto E-E'$ is the charge frequency measure.
The isospectral Hamiltonians $(\Omega/2)\sigma_z$ and
$(\Omega/2)\sigma_x$, for example, have correlations $1$ and
$\cos(\Omega t)$ for the same charge $\sigma_z$. Connecting the
spectral cumulants to charge memory in SYK therefore requires the
joint law of energies and transition weights.

\paragraph{Data and code.}
The supplement contains the numerical programs, seed rules and
tabulated estimates. The programs generate the realization-level
spectra and bootstrap arrays used in the analyses. The distributed
data consist of summaries. In the charge simulations, reproducing
the individual Hamiltonians across eigensolver implementations also
requires the ordered, signed quadratic normal modes used in the
original run. See \texttt{anc/reproduce.json} for the calculation and
the available inputs.

\FloatBarrier
\appendix

\section{Radial width fluctuations and short-time baselines}\label{app:radial-width}

\subsection{Width fluctuations and their own crossover}

Put
\[
 w_4(\kappa)=\frac1{1+\kappa^2},\qquad
 w_2(\kappa)=\frac{\kappa^2}{1+\kappa^2}.
\]
The width in \eqref{eq:radial-identity} is the weighted sum
\(s_\kappa^2=w_4R_4^2+w_2R_2^2\).

\begin{proposition}[Joint width cumulants]\label{prop:width-cumulants}
For \(r\geq2\) and arbitrary \(\kappa_1,\ldots,\kappa_r\),
\begin{equation}
 \operatorname{cum}(s_{\kappa_1}^2,\ldots,s_{\kappa_r}^2)
 =
 2^{r-1}(r-1)!
 \left[
 \frac{\prod_{j=1}^r w_4(\kappa_j)}{d_4^{\,r-1}}
 +
 \frac{\prod_{j=1}^r w_2(\kappa_j)}{d_2^{\,r-1}}
 \right].
 \label{eq:joint-width-cumulants}
\end{equation}
In particular,
\begin{equation}
 \Var(s_\kappa^2)
 =\frac{2}{(1+\kappa^2)^2}
 \left(\frac1{d_4}+\frac{\kappa^4}{d_2}\right).
 \label{eq:width-variance}
\end{equation}
The two variance contributions are equal at
\begin{equation}
 \kappa_{\mathrm{rad}}
 =\left(\frac{d_2}{d_4}\right)^{1/4}
 =\left[\frac{12}{(N-2)(N-3)}\right]^{1/4}
 \sim 12^{1/4}N^{-1/2}.
 \label{eq:radial-crossover}
\end{equation}
\end{proposition}
\begin{proof}
The cumulants of a gamma variable \(R_q^2\) with shape \(d_q/2\) and scale \(2/d_q\) are
\(\operatorname{cum}_r(R_q^2)=2^{r-1}(r-1)!d_q^{1-r}\).
Multilinearity and independence remove every mixed term in the joint cumulant and give \eqref{eq:joint-width-cumulants}. The remaining claims follow by taking \(r=2\) and equating its two summands.
\end{proof}

The scale \(\kappa_{\mathrm{rad}}\) marks a change in the source of sample-width fluctuations. Its derivation uses no microscopic level statistics. It therefore supplies a model-internal example of a scale with a definite \(N\)-dependence that carries no implication of a chaos transition. The variance itself is minimized at
\(\kappa^2=d_2/d_4\), which is a different location from the equality of its two contributions.

\subsection{Exact short-time spectral fluctuations}

To display the observable consequence of width disorder, use the normalized, unfiltered trace
\[
 z_\kappa(t)=\tr_D e^{-itH_\kappa},\qquad
 \delta z_\kappa(t)=z_\kappa(t)-\E z_\kappa(t),
\]
and define
\begin{align}
 C_z(t)&=\E|\delta z_\kappa(t)|^2,&
 P_z(t)&=\E[\delta z_\kappa(t)^2],\\
 Q_{4,z}(t)&=\E|\delta z_\kappa(t)|^4-2C_z(t)^2-|P_z(t)|^2.
\end{align}
These are trace-normalized quantities; multiplying the trace by \(D\) multiplies \(C_z,P_z\) by \(D^2\) and \(Q_{4,z}\) by \(D^4\).

\begin{theorem}[Short-time width contribution]\label{thm:short-time}
At fixed even \(N\geq10\), as \(t\to0\),
\begin{align}
 C_z(t)&=\frac{t^4}{4}\Var(s_\kappa^2)+O(t^6),&
 P_z(t)&=\frac{t^4}{4}\Var(s_\kappa^2)+O(t^6),
 \label{eq:short-second}\\
 Q_{4,z}(t)&=\frac{t^8}{16}\operatorname{cum}_4(s_\kappa^2)
 +O(t^{10}).\label{eq:short-fourth}
\end{align}
In particular,
\begin{equation}
 \lim_{t\to0}\frac{Q_{4,z}(t)}{C_z(t)^2}
 =
 12\,
 \frac{w_4^4/d_4^3+w_2^4/d_2^3}
 {(w_4^2/d_4+w_2^2/d_2)^2}.
 \label{eq:short-excess}
\end{equation}
For the fixed-radius ensemble, \(\Var_\circ(\tr_D(H^\circ_\kappa)^2)=0\), and
\begin{equation}
 \Var_\circ\bigl(\tr_D e^{-itH^\circ_\kappa}\bigr)=O(t^6).
 \label{eq:short-fixed-radius}
\end{equation}
\end{theorem}
\begin{proof}
Every Hamiltonian is traceless in the chosen block. Taylor expansion gives
\[
 z_\kappa(t)
 =1-\tfrac12t^2s_\kappa^2+\tfrac i6t^3\tr_DH_\kappa^3+O_{L^p}(t^4)
\]
for every finite \(p\). The \(L^p\) remainder follows from finite Gaussian moments of the finite-dimensional matrix norm; the analogous fixed-radius norm is bounded. Centering yields
\[
 \delta z_\kappa(t)
 =-\tfrac12t^2(s_\kappa^2-1)
 +\tfrac i6t^3\bigl(\tr_DH_\kappa^3-\E\tr_DH_\kappa^3\bigr)
 +O_{L^p}(t^4).
\]
The leading real and imaginary terms have no cross contribution to the modulus squared. In \(P_z\), the potential order-\(t^5\) term vanishes by the ensemble symmetry \(H\mapsto-H\). The same symmetry makes all expectations entering the real fourth cumulant even in \(t\). Finite Gaussian moments also permit differentiation of these expectations through order ten, so the odd-order term vanishes with an \(O(t^{10})\) remainder. The leading fluctuation is real, so the Wick subtraction is \(3\Var(s_\kappa^2)^2\) at order \(t^8/16\). This proves \eqref{eq:short-second}--\eqref{eq:short-fourth}. Proposition~\ref{prop:width-cumulants} gives \eqref{eq:short-excess}. In the fixed-radius ensemble, the centered quadratic term is identically zero, leaving an \(O_{L^2}(t^3)\) amplitude.
\end{proof}

Theorem~\ref{thm:short-time} describes the early-time expansion and supplies an exact calibration of the collective contribution. Its time interval is distinct from an RMT ramp. A nonzero fourth excess already occurs at \(\kappa=0\), where its limiting value is \(12/d_4\), and equals \(12/d_2\) at the quadratic endpoint. The function in \eqref{eq:short-excess} is not monotone: direct differentiation gives its minimum \(12/(d_2+d_4)\) at \(\kappa^2=d_2/d_4\). These values arise entirely from the coupling radii.

\subsection{Several interaction orders}

The same representation applies to independent Gaussian interaction families of degrees in a finite set \(\mathcal Q\), provided their monomials are mutually orthogonal for the chosen trace. If
\[
 H_{\boldsymbol a}
 =\frac{\sum_{q\in\mathcal Q}a_q A_q}
 {\sqrt{\sum_q a_q^2}},\qquad A_q=R_q A_q^\circ,
\]
then
\begin{equation}
 s_{\boldsymbol a}^2
 =\frac{\sum_q a_q^2R_q^2}{\sum_q a_q^2},
 \qquad
 \frac{H_{\boldsymbol a}}{s_{\boldsymbol a}}
 =\sum_q \widetilde a_q A_q^\circ,
 \quad
 \widetilde a_q
 =\frac{a_qR_q}{(\sum_p a_p^2R_p^2)^{1/2}}.
 \label{eq:multi-order-radial}
\end{equation}
With a reference degree \(q_0\) and nonzero coefficients,
\[
 \log\left|\frac{\widetilde a_q}{\widetilde a_{q_0}}\right|
 =\log\left|\frac{a_q}{a_{q_0}}\right|+\log R_q-\log R_{q_0}.
\]
The logarithmic coupling displacements have covariance
\begin{equation}
 \Cov(\eta_q,\eta_p)
 =\frac14\left[
 \delta_{qp}\psi_1(d_q/2)+\psi_1(d_{q_0}/2)
 \right],\qquad q,p\ne q_0.
 \label{eq:multi-radial-covariance}
\end{equation}
This follows from independence of the radii. It identifies a correlated random displacement of a multi-parameter crossover surface, rather than an independent error assigned separately to each observable.

\section{Conditional means, cumulant estimators, and spectral covariance}\label{app:spectral-estimators}

\subsection{Conditional means and globally centered traces}
\label{subsec:st-random-means}

Numerical estimates formed directly from independent spectra center
$Z$ by its disorder mean.  Define
\begin{equation}
 Y(t)=Z(t)-\mathbb EZ(t)=R(t)+A(t),\qquad
 A(t)=m_{\mathcal G}(t)-\mathbb Em_{\mathcal G}(t).
 \label{eq:st-global-conditional-centering}
\end{equation}
Conditional centering therefore changes the observable whenever the
conditional mean varies.  In particular,
\begin{align}
 C_Y(t,u)&=\mathbb E C_{\mathcal G}(t,u)+C_A(t,u),\nonumber\\
 P_Y(t,u)&=\mathbb E P_{\mathcal G}(t,u)+P_A(t,u).
 \label{eq:st-total-covariance}
\end{align}
At equal times the fourth-order correction has the following explicit
form.  We use the bilinear covariance
$\operatorname{Cov}_{b}(U,V)=\mathbb E[UV]-\mathbb EU\,\mathbb EV$.

\begin{proposition}[Correction for a random conditional mean]
\label{prop:st-random-mean-correction}
At a fixed time, suppress time arguments and put
$T_{\mathcal G}=\mathbb E[R|R|^2\mid\mathcal G]$.
Then
\begin{align}
 Q_Y={}&Q_R+Q_A
 +4\operatorname{Cov}(|A|^2,c_{\mathcal G})
 +2\operatorname{Re}\operatorname{Cov}_{b}
      (\overline A^{\,2},P_{\mathcal G})
 +4\operatorname{Re}\mathbb E[\overline A T_{\mathcal G}].
 \label{eq:st-random-mean-fourth}
\end{align}
\end{proposition}

\begin{proof}
Use $\mathbb E[R\mid\mathcal G]=0$ to expand
\[
 \mathbb E[|A+R|^4\mid\mathcal G]
 =
 |A|^4+\mathbb E[|R|^4\mid\mathcal G]
 +4|A|^2c_{\mathcal G}
 +2\operatorname{Re}(\overline A^{\,2}P_{\mathcal G})
 +4\operatorname{Re}(\overline A T_{\mathcal G}).
\]
The second moments are
$C_Y=C_R+C_A$ and $P_Y=P_R+P_A$.
Subtracting $2C_Y^2+|P_Y|^2$ and collecting terms gives
\eqref{eq:st-random-mean-fourth}.
\end{proof}

Thus a globally estimated fourth cumulant has an exact decomposition
into directional fourth cumulants, fluctuations of conditional
covariances, and conditional-mean terms.  Removing the mean of the
intensity $|Z|^2$ does not perform the conditional centering in
\eqref{eq:st-conditional-residual}.  In the numerical results below we
state explicitly which centering is used.

\subsection{Unbiased second- and fourth-order estimators}
\label{subsec:st-unbiased-estimation}

Let $(z_s,w_s)$, $s=1,\ldots,n$, be independent copies of
$(Z(t),Z(u))$, with $n\geq4$.  Write
$d_s=z_s-\overline z$, $e_s=w_s-\overline w$, and
\begin{align}
 a&=\frac1n\sum_s|d_s|^2,&
 b&=\frac1n\sum_s|e_s|^2,&
 g&=\frac1n\sum_s d_s\overline{e_s},\nonumber\\
 p&=\frac1n\sum_s d_se_s,&
 h&=\frac1n\sum_s|d_s|^2|e_s|^2.
 \label{eq:st-sample-central-moments}
\end{align}
The overbar on $\overline z,\overline w$ denotes the sample mean;
elsewhere it denotes complex conjugation.

\begin{theorem}[Finite-sample spectral cumulants]
\label{thm:st-unbiased-cumulants}
The estimators
\begin{align}
 \widehat C_Y(t,u)&=\frac{n}{n-1}g,&
 \widehat P_Y(t,u)&=\frac{n}{n-1}p,
 \label{eq:st-unbiased-second-estimators}\\
 \widehat Q_Y(t,u)
 &=
 \frac{n^2}{(n-1)(n-2)(n-3)}
 \left\{(n+1)h
 -(n-1)\bigl(ab+|g|^2+|p|^2\bigr)\right\}
 \label{eq:st-unbiased-fourth-estimator}
\end{align}
are unbiased for the quantities in
\eqref{eq:st-covariance-pseudocovariance} and
\eqref{eq:st-two-time-cumulant}, respectively.  At equal times,
\begin{equation}
 \widehat Q_Y(t,t)
 =
 \frac{n^2}{(n-1)(n-2)(n-3)}
 \left\{(n+1)\frac1n\sum_s|d_s|^4
 -(n-1)\left[2a^2+
 \left|\frac1n\sum_s d_s^2\right|^2\right]\right\}.
 \label{eq:st-unbiased-fourth-diagonal}
\end{equation}
\end{theorem}

\begin{proof}
The second-order assertion is the usual sample-covariance identity.
For completeness, the fourth-order assertion can be checked directly
for four possibly complex variables $X_1,\ldots,X_4$.  Translation
invariance permits us to suppose $\mathbb EX_i=0$.  Put
\[
 \mu_{1234}=\mathbb E[X_1X_2X_3X_4],\qquad
 S=\mu_{12}\mu_{34}+\mu_{13}\mu_{24}+\mu_{14}\mu_{23},
 \quad \mu_{ij}=\mathbb E[X_iX_j].
\]
For independent rows $X^{(s)}$, let $m_{ij}$ and $m_{1234}$ denote
the empirical central moments with divisor $n$, and put
$S_m=m_{12}m_{34}+m_{13}m_{24}+m_{14}m_{23}$.
If $H=I-n^{-1}{\bf1}{\bf1}^{\mathsf T}$, then
$m_{ij}=n^{-1}(X_i)^{\mathsf T}HX_j$.
Only index patterns with no singleton contribute when these
products are averaged.  For a fixed row of $H$,
\[
 \sum_s H_{rs}^4
 =\frac{(n-1)(n^2-3n+3)}{n^3},\qquad
 \left(\sum_sH_{rs}^2\right)^2-\sum_sH_{rs}^4
 =\frac{(n-1)(2n-3)}{n^3}.
\]
The all-equal pattern and the three pairings therefore give
\begin{align*}
 \mathbb E m_{1234}
 &=
 \frac{(n-1)(n^2-3n+3)}{n^3}\mu_{1234}
 +\frac{(n-1)(2n-3)}{n^3}S,\\
 \mathbb E S_m
 &=
 \frac{3(n-1)^2}{n^3}\mu_{1234}
 +\frac{(n-1)(n^2-2n+3)}{n^3}S.
\end{align*}
For the second identity, the contributions to
$\mathbb E(m_{ij}m_{kl})$ are
$(n-1)^2\mu_{1234}/n^3$,
$(n-1)^3\mu_{ij}\mu_{kl}/n^3$, and
$(n-1)(\mu_{ik}\mu_{jl}+\mu_{il}\mu_{jk})/n^3$;
summing over the three pairings gives the displayed expression.
It follows that
\[
 \mathbb E[(n+1)m_{1234}-(n-1)S_m]
 =
 \frac{(n-1)(n-2)(n-3)}{n^2}
 (\mu_{1234}-S).
\]
Apply this identity to
$(X_1,X_2,X_3,X_4)=(Z(t),\overline{Z(t)},Z(u),\overline{Z(u)})$.
Then $m_{1234}=h$ and $S_m=ab+|g|^2+|p|^2$.
\end{proof}

The same estimator is the fourth joint $k$-statistic
\cite{Speed1986}.  An equivalent formula, useful for arbitrary
orders and for independent verification, is
\begin{equation}
 \widehat{\operatorname{cum}}(X_1,\ldots,X_r)
 =
 \sum_{\pi\in\mathcal P_r}
 (-1)^{|\pi|-1}(|\pi|-1)!
 \frac{1}{(n)^{\underline{|\pi|}}}
 \sum_{\substack{s_1,\ldots,s_{|\pi|}\\\text{all distinct}}}
 \prod_{j=1}^{|\pi|}\prod_{i\in B_j}X_i^{(s_j)},
 \label{eq:st-partition-estimator}
\end{equation}
where $\pi=\{B_1,\ldots,B_{|\pi|}\}$ and
$(n)^{\underline b}=n(n-1)\cdots(n-b+1)$.  Independence of the distinct sample
rows makes the expectation of each summand the corresponding
product of population moments.  The moment--cumulant formula
therefore proves unbiasedness whenever $n\geq r$ and the required
moments exist.

The ratio $\widehat Q_Y/\widehat C_Y(t,t)^2$ is not itself
unbiased.  We report the unnormalized estimator together with its
second-order scale, and use paired disorder resampling for uncertainty
in normalized summaries and differences between ensembles.
The plug-in covariance with divisor $n$ has expectation
$(1-1/n)C_Y$, so its finite-sample correction matters when comparing
small connected signals.

\begin{proposition}[Estimating the conditional mixture terms]
\label{prop:st-nested-estimation}
Suppose $B\geq2$ outer data blocks have independent identically distributed
radial draws. Each block contains two conditionally independent batches,
each with at least four independent directional realizations from the
prescribed conditional law. The directional batches are also independent
across outer blocks.
If $U_b^{(j)}$ and
$V_b^{(j)}$ are conditionally unbiased estimators of
$U_{\mathcal G_b}$ and $V_{\mathcal G_b}$ from batch $j=1,2$,
then
\begin{equation}
 \widehat{\operatorname{Cov}}_{\mathbb C}(U,V)
 =
 \frac1B\sum_{b=1}^{B}U_b^{(1)}\overline{V_b^{(2)}}
 -
 \frac1{B(B-1)}\sum_{b\neq c}
 U_b^{(1)}\overline{V_c^{(2)}}
 \label{eq:st-nested-covariance}
\end{equation}
is unbiased for
$\mathbb E[U_{\mathcal G}\overline{V_{\mathcal G}}]
-\mathbb EU_{\mathcal G}\,\overline{\mathbb EV_{\mathcal G}}$.
Consequently all terms in
\eqref{eq:st-conditional-fourth-order} have unbiased estimators under
this nested sampling design, without knowledge of
$m_{\mathcal G}$.
\end{proposition}

\begin{proof}
Conditional independence of the two batches makes the expectation
of the first average
$\mathbb E[U_{\mathcal G}\overline{V_{\mathcal G}}]$.
Independence of distinct outer draws makes the expectation of the
second average
$\mathbb EU_{\mathcal G}\,\overline{\mathbb EV_{\mathcal G}}$.
Use~\eqref{eq:st-unbiased-second-estimators} within each batch to
estimate conditional covariances and pseudocovariances, and
\eqref{eq:st-unbiased-fourth-estimator} to estimate $Q_{\mathcal G}$.
For real covariance or variance terms, take the real part of
\eqref{eq:st-nested-covariance}.  Averaging the within-batch fourth
cumulants estimates $\mathbb E Q_{\mathcal G}$.
\end{proof}

The two batches and independent outer draws are part of the
proposition's assumptions.  A single-layer disorder sample can
estimate $Q_Y$, but does not by itself supply conditionally
independent replicates at each pair of radii.

\subsection{A common covariance measure for spectral statistics}
\label{subsec:st-spectral-measure}

The distinction between short- and long-range spectral probes should
also respect their mathematical dependence.  Number variance and
the connected SFF are two linear measurements of the same
second-order spectral covariance.

\begin{proposition}[Finite-window covariance identity]
\label{prop:st-finite-window}
Let $\nu=\sum_\alpha\delta_{x_\alpha}$ be a random finite spectral
measure with $\mathbb E\nu(\mathbb R)^2<\infty$.  Define the finite
signed measure on $\mathbb R^2$
\[
 \mathcal C=\mathbb E(\nu\otimes\nu)
              -(\mathbb E\nu)\otimes(\mathbb E\nu).
\]
For bounded Borel functions $a,b$,
\begin{equation}
 \operatorname{Cov}_{\mathbb C}
 \left(\int a\,d\nu,\int b\,d\nu\right)
 =
 \iint a(x)\overline{b(y)}\,\mathcal C(dx,dy).
 \label{eq:st-measure-covariance}
\end{equation}
In particular, the two-time spectral covariance is obtained by
$a(x)=f(x)e^{-itx}$ and $b(x)=f(x)e^{-iux}$ for a deterministic
filter $f$.

Let $I$ be a bounded deterministic interval, $0<L<|I|$, and
$J_L=\{v:[v-L/2,v+L/2]\subset I\}$.  If interval centers are
averaged uniformly on $J_L$, independently of the spectrum, then
\begin{align}
 V_I(L)
 &:=
 \frac1{|J_L|}\int_{J_L}
 \operatorname{Var}\nu([v-L/2,v+L/2])\,dv
 \nonumber\\
 &=\iint A_{I,L}(x,y)\,\mathcal C(dx,dy),\nonumber\\
 A_{I,L}(x,y)
 &:=
 \frac{
 |J_L\cap[x-L/2,x+L/2]\cap[y-L/2,y+L/2]|
 }{|J_L|}.
 \label{eq:st-number-variance-finite-window}
\end{align}
Here $|\cdot|$ denotes Lebesgue length. For a uniform random center
$V$ independent of the spectrum, $V_I(L)$ averages the conditional
count variance given $V$. The variance over both sources of randomness
adds $\Var_V h(V)$, where $h(v)=\mathbb E\nu([v-L/2,v+L/2])$.
\end{proposition}

\begin{proof}
Expand the covariance in the left side of
\eqref{eq:st-measure-covariance} and apply Fubini's theorem.
The required integrability follows from boundedness of the test
functions and $\mathbb E\nu(\mathbb R)^2<\infty$.
For the second assertion take
$a=b=\mathbf1_{[v-L/2,v+L/2]}$ and integrate over $v$.
For fixed $x,y$, the two indicator functions are simultaneously
one exactly on the intersection defining $A_{I,L}$.
\end{proof}

For a sample-dependent filter, the first identity applies instead
to the random weighted measure
$\nu_f=\sum_\alpha f_\alpha\delta_{x_\alpha}$ and its own
covariance measure.  It does not permit a random filter to be
moved outside the ensemble expectation.

For a stationary unit-intensity point process whose reduced covariance
measure $\gamma$ has finite total variation, write
\[
 K^c(\tau)=\int_{\mathbb R}e^{-2\pi i\tau r}\,\gamma(dr).
\]
Stationarity gives
$\operatorname{Var}\nu([0,L])=\int(L-|r|)_+\,\gamma(dr)$.
The Fourier transform of the triangular kernel is
$[\sin(\pi L\tau)/(\pi\tau)]^2$, and hence
\begin{equation}
 \Sigma^2(L)
 =
 \int_{\mathbb R}K^c(\tau)
 \left[\frac{\sin(\pi L\tau)}{\pi\tau}\right]^2d\tau .
 \label{eq:st-stationary-number-sff}
\end{equation}
The integral is absolutely convergent because $K^c$ is bounded
under the stated assumption.  Formula~\eqref{eq:st-stationary-number-sff}
is the standard stationary relation \cite{Mehta2004};
\eqref{eq:st-number-variance-finite-window} states the corresponding
finite-window identity without assuming stationarity.
For Poisson statistics $\gamma=\delta_0$ and $\Sigma^2(L)=L$.
If the center is a typical Poisson point under stationary Palm sampling and is included in the count,
its count has the Palm distribution $1+\operatorname{Poisson}(L)$ \cite[Theorem~9.4]{LastPenrose2017},
so the variance is still $L$ but $\mathbb E[(N-L)^2]=L+1$.  The interval centers in our
number-variance definition are independent of the levels.

If an unfolded window has nonconstant expected density, replacing
the true expected count by $L$ introduces the nonnegative term
\[
 \frac1{|J_L|}\int_{J_L}
 \left(\mathbb E\nu([v-L/2,v+L/2])-L\right)^2dv.
\]
This squared difference in expected counts persists even for a known mean density.  Together, the covariance identities explain why
different scalar summaries of number variance and the SFF can cross
their chosen thresholds at different couplings, even when a single
underlying spectral covariance changes.

\section{Exact initial state and operator scales}\label{app:charge-initial}

\label{subsec:quadratic_short_time}

We now keep the coefficient radii fixed and specify the quadratic operators
whose autocorrelations will be measured. Work with
$N=2m\geq10$ Majorana modes and diagonalize the quadratic Hamiltonian by a real
orthogonal change of modes.  In the resulting basis define
\begin{equation}
 Q_a=2i\widetilde\chi_{2a-1}\widetilde\chi_{2a},\qquad
 Q_a^2=I,\qquad a=1,\ldots,m.
 \label{eq:quadratic_mode_charges}
\end{equation}
These even operators commute with the quadratic Hamiltonian and preserve
each parity sector.  We use the normalized trace $\operatorname{tr}_D$ in
the chosen parity block and its associated Hilbert--Schmidt norm.  For $N>8$
the quartic norm identities are identical to those obtained from the
normalized trace on the full Hilbert space.

Let $B^\circ$ be a fixed quadratic Hamiltonian of unit Hilbert--Schmidt norm.
In the orthonormal quartic Clifford basis write
\begin{equation}
 A^\circ=\sum_{|I|=4}u_I\Gamma_I,
 \qquad \Gamma_I=4\prod_{i\in I}\widetilde\chi_i,
 \qquad \sum_Iu_I^2=1,
 \qquad
 H_r^\circ=\frac{A^\circ+rB^\circ}{\sqrt{1+r^2}}.
 \label{eq:angular_hamiltonian_for_states}
\end{equation}
The product defining $\Gamma_I$ is in increasing order.  The vector $u$ is
uniform on the real unit sphere in dimension $d_4=\binom N4$ and is independent
of $B^\circ$.  This is precisely the conditional quartic angular distribution
after radial normalization.  In the Gaussian ensemble reduced above,
$r=\kappa R_2/R_4$ and $H_r^\circ=H(\kappa)/s_\kappa$.

\begin{theorem}[Exact initial scales and charge-memory bound]
\label{thm:quadratic_initial_scales}
Let $|a\rangle$ be any occupation state of $B^\circ$, and let
$b_{1,\mathrm{st}}^2=\operatorname{Var}_a(H_r^\circ)$ be the first state
Lanczos coefficient squared.  Angular expectation at fixed $B^\circ$ gives
\begin{align}
 \mathbb E_u\langle a|A^\circ|a\rangle^2
 &=c_N,\qquad
 c_N=\frac{3}{(N-1)(N-3)},
 \label{eq:fock_diagonal_fraction}\\
 \mathbb E_u b_{1,\mathrm{st}}^2
 &=\frac{1-c_N}{1+r^2}.
 \label{eq:state_b1_angular}
\end{align}
For a quartic index set $I$, let $\nu(I)$ be the number of quadratic mode
pairs with exactly one index in $I$.  Then, for every realization,
\begin{align}
 \|[H_r^\circ,Q_a]\|_{\mathrm{HS}}^2
 &=\frac{4}{1+r^2}
   \sum_{|I\cap\{2a-1,2a\}|=1}u_I^2,
 \label{eq:charge_commutator_exact}\\
 \sum_{a=1}^{m}\|[H_r^\circ,Q_a]\|_{\mathrm{HS}}^2
 &=\frac{4}{1+r^2}\sum_I\nu(I)u_I^2.
 \label{eq:charge_commutator_sum}
\end{align}
In particular,
\begin{equation}
 \mathbb E_u\|[H_r^\circ,Q_a]\|_{\mathrm{HS}}^2
 =\frac{32(N-4)}{N(N-1)(1+r^2)}.
 \label{eq:charge_commutator_mean}
\end{equation}
The infinite-temperature memory
\begin{equation}
 C_a(t)=\operatorname{tr}_D\!\left(
 e^{itH_r^\circ}Q_ae^{-itH_r^\circ}Q_a\right)
 \label{eq:charge_memory}
\end{equation}
obeys, for every real $t$,
\begin{align}
 C_a(t)&\geq
 1-\frac{t^2}{2}\|[H_r^\circ,Q_a]\|_{\mathrm{HS}}^2,
 \label{eq:charge_memory_sample_bound}\\
 \mathbb E_u C_a(t)&\geq
 1-\frac{16(N-4)t^2}{N(N-1)(1+r^2)}.
 \label{eq:charge_memory_angular_bound}
\end{align}
The same identities hold in either parity block, and also with the normalized
trace on the full Hilbert space.
\end{theorem}

\begin{proof}
The Clifford monomials $\Gamma_I$ are Hermitian, satisfy $\Gamma_I^2=I$, and
are orthonormal in the normalized trace under the stated assumption $N>8$.
The parity-block justification is given below.  Spherical symmetry gives
$\mathbb E_u u_Iu_J=\delta_{IJ}/d_4$.  An occupation state has a nonzero
diagonal matrix element of $\Gamma_I$ exactly when $I$ consists of two complete
quadratic mode pairs.  There are $\binom{N/2}{2}$ such sets, and their diagonal
matrix elements have modulus one.  Therefore
\[
 \mathbb E_u\langle a|A^\circ|a\rangle^2
 =\frac{\binom{N/2}{2}}{\binom N4}=c_N,
 \qquad
 \mathbb E_u\langle a|(A^\circ)^2|a\rangle=1.
\]
Since $|a\rangle$ is an eigenstate of $B^\circ$, its variance satisfies the
samplewise identity
\[
 \operatorname{Var}_a(H_r^\circ)
 =\frac{\operatorname{Var}_a(A^\circ)}{1+r^2},
\]
which proves \eqref{eq:state_b1_angular}.

A quartic monomial anticommutes with $Q_a$ precisely when its index set meets
$\{2a-1,2a\}$ in one element.  For those monomials the commutator is
$2\Gamma_IQ_a$.  Right multiplication by $Q_a$ preserves Hilbert--Schmidt
orthogonality, so squaring its norm proves
\eqref{eq:charge_commutator_exact}; summing over $a$ proves
\eqref{eq:charge_commutator_sum}.  There are
$2\binom{N-2}{3}$ quartic sets with exactly one index in a prescribed pair.
Consequently,
\[
 \mathbb E_u\|[H_r^\circ,Q_a]\|_{\mathrm{HS}}^2
 =\frac{8\binom{N-2}{3}}{(1+r^2)\binom N4}
 =\frac{32(N-4)}{N(N-1)(1+r^2)}.
\]
For $N>8$ the normalized trace of a product of two quartic monomials agrees
with its normalized trace in either parity block: a difference would require
a Clifford monomial of degree $N$, while the product has degree at most eight.
This establishes the asserted parity-block norm identities.

Finally, in an energy basis,
\[
 C_a(t)=\frac1D\sum_{j,k}|(Q_a)_{jk}|^2
               \cos((E_j-E_k)t).
\]
The weights sum to one because $Q_a^2=I$.  Using
$1-\cos x\leq x^2/2$ gives
\[
 1-C_a(t)\leq\frac{t^2}{2D}
       \sum_{j,k}(E_j-E_k)^2|(Q_a)_{jk}|^2
 =\frac{t^2}{2}\|[H_r^\circ,Q_a]\|_{\mathrm{HS}}^2.
\]
Angular expectation proves \eqref{eq:charge_memory_angular_bound}.  The same
spectral argument applies with the full trace or either parity-block trace.
\end{proof}

\begin{corollary}[Seed-dependent local Krylov scales]
\label{cor:seed_dependent_scales}
For the Liouvillian $\mathcal L O=[H_r^\circ,O]$ with initial operator $Q_a$,
the first diagonal Lanczos coefficient is zero and
$b_{1,\mathrm{op}}^2=\|[H_r^\circ,Q_a]\|_{\mathrm{HS}}^2$.  For every finite
$r$, the ratio of mean squares is
\begin{equation}
 \frac{\mathbb E_u b_{1,\mathrm{op}}^2}
 {\mathbb E_u b_{1,\mathrm{st}}^2}
 =\frac{32(N-4)}{N(N-1)(1-c_N)}
 =\frac{32(N-3)}{N^2}.
 \label{eq:state_operator_initial_ratio}
\end{equation}
The local curvature scales
$\tau_{\mathrm{st}}=(\mathbb E_u b_{1,\mathrm{st}}^2)^{-1/2}$ and
$\tau_{\mathrm{op}}=(\mathbb E_u b_{1,\mathrm{op}}^2)^{-1/2}$ therefore obey
\begin{equation}
 \frac{\tau_{\mathrm{op}}}{\tau_{\mathrm{st}}}
 =\frac{N}{\sqrt{32(N-3)}}\sim\sqrt{\frac{N}{32}}.
 \label{eq:curvature_time_ratio}
\end{equation}
\end{corollary}

\begin{proof}
Cyclicity of the trace gives
$(Q_a|\mathcal LQ_a)=\operatorname{tr}_D(Q_a[H_r^\circ,Q_a])=0$,
while $\|Q_a\|_{\mathrm{HS}}=1$.  The first Lanczos residual is therefore
$\mathcal LQ_a$, proving the coefficient identity.  Substitution of
\eqref{eq:state_b1_angular} and \eqref{eq:charge_commutator_mean}, followed
by $1-c_N=N(N-4)/((N-1)(N-3))$, proves the two ratios.
\end{proof}

Both state and operator Krylov complexities have the local expansion
$C_K(t)=b_1^2t^2+O(t^4)$; the real symmetric Lanczos matrix makes this
complexity an even function of time.  The scales in the corollary refer to
this curvature, and do not specify a peak time or a relaxation time.
Their large-$N$ separation is independent of $r$ and is already present
at the pure quartic endpoint.  It is caused by the initial state and operator
prescriptions.
The occupation-state result also shows that at $r=0$ its energy expectation
has variance $c_N=O(N^{-2})$, although its mean energy variance is
$1-c_N$.  Assigning an energy window from the expectation alone does not make
this a microcanonical state.  At the other endpoint its first state Lanczos
coefficient vanishes by construction.  Neither observation establishes a
spectral transition.

For $0<\epsilon<1$, define the first time at which the angular-averaged memory
has fallen by at least $\epsilon$ by
\[
 t_\epsilon=\inf\{t\geq0:\mathbb E_u C_a(t)\leq1-\epsilon\},
 \qquad\inf\varnothing=+\infty.
\]
Then
\begin{equation}
 t_\epsilon\geq
 \sqrt{\frac{\epsilon N(N-1)(1+r^2)}{16(N-4)}}.
 \label{eq:charge_first_loss_bound}
\end{equation}
This is a lower bound on a specified loss of memory.  It supplies neither an
upper bound nor a statement that the memory eventually decays to its thermal
value.  It is consequently compatible with both late-time thermalization
and persistent conserved components.

\section{Spectral weights and conditional state references}
\label{sec:conditional_states}

Radial conditioning fixes one source of variation in spectral observables.
State diagnostics contain another source: the weights with which an initial
state samples the spectrum.  These two effects can be separated without
assuming random-matrix statistics.  We first give exact identities conditional
on the Hamiltonian and its energy window.  The same conditional construction
provides a reference for both survival probabilities and participation in the
quadratic occupation basis.  We then identify what Lanczos data retain from
these weights while Section~\ref{sec:charge-initial} derives explicit short-time identities
for quadratic occupation states and charges.

\subsection{A common energy window for spectral and Fock observables}
\label{subsec:haar_window}

Let $H$ be a Hermitian operator on a finite-dimensional complex Hilbert space,
and let $P$ be a spectral projection of rank $M\geq1$.  All state expectations condition on $H$, $P$, and the reference basis
$\{|a\rangle\}$. In the SYK application we also condition on the
quadratic Hamiltonian, whose normal modes define the occupation basis.  Write
\begin{equation}
 Z_P(t)=\operatorname{Tr}(P e^{-itH}),\qquad
 A_\psi(t)=\langle\psi|e^{-itH}|\psi\rangle,\qquad
 S_\psi(t)=|A_\psi(t)|^2,
 \label{eq:conditional_survival_definitions}
\end{equation}
where $\psi$ is Haar distributed on the unit sphere of $\operatorname{ran}P$.
The scalar $S_\psi$ is a survival probability.  The trace $Z_P$ in the identities
below is not centered over disorder; connected spectral quantities enter only
when a disorder expectation is subsequently taken.

\begin{theorem}[Conditional Haar identities]
\label{thm:conditional_haar}
Let $z=Z_P(t)$ and $z_2=Z_P(2t)$.  Then
\begin{align}
 \mathbb E_\psi A_\psi(t)&=\frac{Z_P(t)}{M},
 \label{eq:haar_amplitude_mean}\\
 \operatorname{Cov}_\psi\bigl(A_\psi(t),A_\psi(s)\bigr)
 &=\frac{M Z_P(t-s)-Z_P(t)\overline{Z_P(s)}}{M^2(M+1)},
 \label{eq:haar_amplitude_covariance}\\
 \mathbb E_\psi S_\psi(t)&=\frac{|z|^2+M}{M(M+1)},
 \label{eq:haar_survival_mean}\\
 \mathbb E_\psi S_\psi(t)^2
 &=\frac{|z|^4+2\operatorname{Re}(z_2\overline z^{\,2})
 +(4M+8)|z|^2+|z_2|^2+2M^2+6M}
 {M(M+1)(M+2)(M+3)}.
 \label{eq:haar_survival_second_moment}
\end{align}
Here $\operatorname{Cov}_\psi(A,B)$ means
$\mathbb E_\psi[(A-\mathbb E_\psi A)\overline{(B-\mathbb E_\psi B)}]$.
In particular, the conditional variance of $S_\psi(t)$ is the right-hand side
of \eqref{eq:haar_survival_second_moment} minus the square of
\eqref{eq:haar_survival_mean}.

In the reference basis, put
\begin{equation}
 p_a=\frac{\langle a|P|a\rangle}{M},\qquad
 D_{\mathrm{eff}}(P)=\left(\sum_a p_a^2\right)^{-1}.
 \label{eq:projector_envelope}
\end{equation}
For every real $q>0$,
\begin{equation}
 \mathbb E_\psi\sum_a|\langle a|\psi\rangle|^{2q}
 =\frac{\Gamma(q+1)\Gamma(M)}{\Gamma(M+q)}
   \sum_a\langle a|P|a\rangle^q.
 \label{eq:haar_participation_moment}
\end{equation}
Consequently,
\begin{equation}
 \mathbb E_\psi\operatorname{IPR}_2(\psi)
 =\frac{2M}{M+1}\frac{1}{D_{\mathrm{eff}}(P)}.
 \label{eq:haar_ipr_envelope}
\end{equation}
\end{theorem}

\begin{proof}
Choose an orthonormal basis of $\operatorname{ran}P$.  If $g$ has $M$
independent standard complex Gaussian coordinates, then $\psi=g/\|g\|$ is
Haar distributed and is independent of $\|g\|$.  Gaussian contraction \cite{CollinsSniady2006} and
$\mathbb E\|g\|^{2k}=(M)^{\overline k}$, where
$(M)^{\overline k}=M(M+1)\cdots(M+k-1)$, give
\begin{equation}
 \mathbb E_\psi(|\psi\rangle\langle\psi|)^{\otimes k}
 =\frac{1}{(M)^{\overline k}}\sum_{\pi\in S_k}U_\pi.
 \label{eq:haar_tensor_identity}
\end{equation}
Here $U_\pi$ permutes the tensor factors of $(\operatorname{ran}P)^{\otimes k}$.
For $k=1,2$, contraction with the restrictions of $e^{-itH}$ and $e^{isH}$
gives
\[
 \mathbb E_\psi[A_\psi(t)\overline{A_\psi(s)}]
 =\frac{Z_P(t)\overline{Z_P(s)}+Z_P(t-s)}{M(M+1)}.
\]
Subtracting the product of means proves
\eqref{eq:haar_amplitude_covariance}; setting $s=t$ proves
\eqref{eq:haar_survival_mean}.

For the fourth moment use \eqref{eq:haar_tensor_identity} with the four
operators $U,U,U^\dagger,U^\dagger$, where $U=e^{-itH}|_{\operatorname{ran}P}$.
Each cycle of a permutation contributes the trace of the product along that
cycle.  The identity permutation contributes $|z|^4$.  The six single
transpositions contribute
$2\operatorname{Re}(z_2\overline z^{\,2})+4M|z|^2$; the three products of two
transpositions contribute $|z_2|^2+2M^2$; the eight three-cycles contribute
$8|z|^2$; and the six four-cycles contribute $6M$.  Their sum proves
\eqref{eq:haar_survival_second_moment}.

If $P_{aa}=\langle a|P|a\rangle>0$, then
$v_a=P|a\rangle/\sqrt{P_{aa}}$ is a unit vector in $\operatorname{ran}P$ and
$|\langle a|\psi\rangle|^2=P_{aa}|\langle v_a|\psi\rangle|^2$.
For $M>1$ the last factor has the $\operatorname{Beta}(1,M-1)$ distribution.
Its $q$th moment is
$\Gamma(q+1)\Gamma(M)/\Gamma(M+q)$, which follows by integrating the beta
density.  For $M=1$ the factor equals one and the same formula holds.
Terms with $P_{aa}=0$ vanish.  Summation over $a$ proves
\eqref{eq:haar_participation_moment}, and $q=2$ gives
\eqref{eq:haar_ipr_envelope}.
\end{proof}

With $K_P(t)=|Z_P(t)|^2/M$, the survival identity reads
\begin{equation}
 \mathbb E_\psi S_\psi(t)=\frac{K_P(t)+1}{M+1}.
 \label{eq:haar_sff_relation}
\end{equation}
Thus random initial-state sampling adds a known contribution even for a
fixed spectrum.  This contribution should be separated before attributing
survival fluctuations to disorder.  For an ensemble with fixed window rank
$M$, the law of total variance gives the exact decomposition
\begin{align}
 \operatorname{Var}_{H,\psi} A_\psi(t)
 &=\mathbb E_H\frac{M^2-|Z_P(t)|^2}{M^2(M+1)}
   +\frac{\operatorname{Var}_H Z_P(t)}{M^2},
 \label{eq:survival_amplitude_total_variance}\\
 \operatorname{Var}_{H,\psi} S_\psi(t)
 &=\mathbb E_H\operatorname{Var}_\psi(S_\psi(t)\mid H,P)
   +\frac{\operatorname{Var}_H(|Z_P(t)|^2)}{M^2(M+1)^2}.
 \label{eq:survival_intensity_total_variance}
\end{align}
The first term in each line is caused by state weights at fixed disorder.
The second is a spectral fluctuation of the disorder ensemble and may itself
be resolved by conditioning on its radial variables.  For a random-rank window, the between-disorder terms are instead
$\Var_{\mathbb C}(Z_P(t)/M)$ and
$\Var((|Z_P(t)|^2+M)/(M(M+1)))$, respectively, with $M\geq1$
almost surely.

Equation \eqref{eq:haar_ipr_envelope} uses the diagonal of the same projection
$P$ as the survival calculation.  It therefore accounts for the actual
occupation-basis envelope of the energy shell.  Counting eigenvalues of $H$
in a window does not by itself count the occupation configurations on which
an eigenstate can have support.  The reference in
\eqref{eq:haar_ipr_envelope} remains well defined in both situations.  It is a
conditional null model; no assertion that SYK eigenstates are Haar distributed
inside their energy shells is needed for the identity.  Since
$0\leq P_{aa}\leq1$ and $\sum_aP_{aa}=M$, one has
$M\leq D_{\mathrm{eff}}(P)\leq\dim\mathcal H$.  For $P=I$,
\eqref{eq:haar_ipr_envelope} reduces to $2/(\dim\mathcal H+1)$.
Equation \eqref{eq:haar_participation_moment} concerns the participation
moment itself; a mean R\'enyi entropy requires averaging after taking its
logarithm.

\subsection{What a state Lanczos chain determines}
\label{subsec:lanczos_measure}

For a unit state $\psi$, its spectral measure is
\begin{equation}
 d\mu_\psi(E)=\langle\psi|dP_H(E)|\psi\rangle
 =\sum_j w_j\delta_{E_j}(dE),\qquad
 w_j=\|P_{E_j}\psi\|^2.
 \label{eq:state_spectral_measure}
\end{equation}
Only positive weights are included, and the $E_j$ are distinct.  The standard
spectral-measure correspondence \cite{Gautschi2004} gives a precise statement of the information
available to a state Krylov calculation.

\begin{proposition}[Spectral measure and Lanczos equivalence]
\label{prop:lanczos_measure_equivalence}
If $\mu_\psi$ has $r$ atoms, then the cyclic space
$\mathcal K_\psi=\operatorname{span}\{H^j\psi:j\geq0\}$ has dimension $r$.
The complete Lanczos matrix, with positive off-diagonal entries, determines
$\mu_\psi$ uniquely, and conversely $\mu_\psi$ determines that matrix.
Two state--Hamiltonian pairs have the same complete Lanczos data if and only
if their cyclic restrictions are unitarily equivalent by a unitary mapping
one initial state to the other.

If both measures have at least $m+1$ atoms, their leading $(m+1)\times(m+1)$
Lanczos matrices coincide if and only if their moments of orders
$0,1,\ldots,2m+1$ coincide.
\end{proposition}

\begin{proof}
The map $p\mapsto p(H)\psi$ is an isometry from polynomials with the
$L^2(\mu_\psi)$ inner product onto the cyclic space.  Polynomial interpolation
at the $r$ support points proves that this space has dimension $r$.
Orthogonalizing $1,E,E^2,\ldots$ with positive leading coefficients gives
orthonormal polynomials $p_n$ and the Lanczos vectors $p_n(H)\psi$.
Multiplication by $E$ has a three-term recurrence, so its matrix is the
Lanczos matrix $J$ with positive off-diagonal entries up to its terminal
zero.  Conversely,
\[
 \langle e_0,(zI-J)^{-1}e_0\rangle
 =\int\frac{d\mu_\psi(E)}{z-E}
\]
recovers all atoms and weights by its poles and residues.  The polynomial
isometries also prove the claimed unitary equivalence.

For the finite-depth statement, the Gram matrix of $1,E,\ldots,E^m$ uses
moments through order $2m$, and the matrix of multiplication by $E$ in these
coordinates uses moments through order $2m+1$.  Their orthonormalization
therefore determines the leading Lanczos matrix from those moments.
Conversely, a closed walk starting at index zero in a tridiagonal matrix
cannot visit index $m+1$ and return in fewer than $2m+2$ steps.  Hence
$\langle\psi,H^k\psi\rangle=(J_m^k)_{00}$ for $0\leq k\leq2m+1$, where
$J_m$ is the leading $(m+1)\times(m+1)$ block.  This proves the converse.
\end{proof}

For a windowed equal-weight state, or the corresponding thermofield double
with the Hamiltonian acting on one factor, $w_j=1/M$ within a nondegenerate
window.  For a projected occupation state $P|a\rangle/\|P|a\rangle\|$ and
a distinct energy $E$ in the window, the corresponding weight is
\begin{equation}
 w_E^{(a,P)}=\frac{\langle a|P_E|a\rangle}{\langle a|P|a\rangle},
 \qquad P_E\leq P,\qquad \langle a|P|a\rangle>0 .
 \label{eq:projected_fock_weights}
\end{equation}
Here $P_E$ is the full spectral projection at $E$. At a simple
eigenvalue the numerator is $|\langle E|a\rangle|^2$.

Comparing these two prescriptions at
the same spectrum separates a change in spectral correlations from a change
in the local spectral weights.  A Lanczos roughness statistic cannot in
general distinguish pairs with the same spectral measure, and it does not
recover the operator-size information associated with a chosen tensor-product
structure.

\section{Finite-depth stability under changes of spectral weights}
\label{app:lanczos_stability}

The correspondence in Proposition~\ref{prop:lanczos_measure_equivalence}
also gives a quantitative sufficient condition for stable finite-depth
Lanczos data.  A common affine rescaling places the two spectral supports in
$[-1,1]$.  The bound concerns this fixed energy coordinate, rather than
separately chosen rescalings of the two measures.

\begin{proposition}[A Hankel bound for finite-depth Lanczos data]
\label{prop:hankel_lanczos_stability}
Let $\mu,\nu$ be probability measures supported in $[-1,1]$, and fix $m\geq0$.
Write
\[
 g_j(\mu)=\int x^j\,d\mu(x),\quad
 G_m(\mu)=(g_{i+j}(\mu))_{i,j=0}^{m},\quad
 T_m(\mu)=(g_{i+j+1}(\mu))_{i,j=0}^{m}.
\]
Suppose $\lambda_{\min}(G_m(\mu))\geq\gamma>0$, and set
\[
 \delta=\max_{0\leq j\leq2m+1}|g_j(\mu)-g_j(\nu)|.
\]
If $(m+1)\delta\leq\gamma/2$, both leading Lanczos matrices $J_m(\mu)$ and
$J_m(\nu)$ are defined and
\begin{equation}
 \|J_m(\mu)-J_m(\nu)\|_2
 \leq\frac{6(m+1)}{\gamma}\,\delta.
 \label{eq:hankel_lanczos_stability}
\end{equation}
In particular, this bound holds separately for the difference of each
diagonal coefficient and each included off-diagonal coefficient.
If the two Hankel matrices both have smallest eigenvalue at least $\gamma$,
the factor $6$ may be replaced by $3$, without the smallness assumption.
\end{proposition}

\begin{proof}
Put $d=m+1$, let $\mu_s=(1-s)\mu+s\nu$, and abbreviate
$G(s)=G_m(\mu_s)$ and $T(s)=T_m(\mu_s)$.  Since each of the $d^2$ matrix
entries changes by at most $\delta$,
\[
 \|G'(s)\|_F\leq d\delta,
 \qquad \|T'(s)\|_2\leq\|T'(s)\|_F\leq d\delta.
\]
Weyl's inequality and the hypothesis give
$G(s)\succeq(\gamma/2)I$ on $[0,1]$.  Let
$G(s)=R(s)^{\mathsf T}R(s)$ be its upper-triangular Cholesky factorization
with positive diagonal, and put $C(s)=R(s)^{-1}$.
The columns of $C(s)$ are the coefficient vectors of the orthonormal
polynomials with positive leading coefficients.  Consequently,
\[
 J(s)=C(s)^{\mathsf T}T(s)C(s)=J_m(\mu_s).
\]
Multiplication by $x$ on $L^2(\mu_s)$ is a self-adjoint contraction, so its
compression $J(s)$ satisfies $\|J(s)\|_2\leq1$.

Define $L=R'R^{-1}$.  Differentiating the Cholesky identity gives
\[
 X:=C^{\mathsf T}G'C=L^{\mathsf T}+L.
\]
Because $L$ is upper triangular, its strict upper entries are those of $X$
and its diagonal entries are one half of the diagonal entries of $X$.
Thus $\|L\|_2\leq\|L\|_F\leq\|X\|_F$.  Since
$\|C\|_2^2=\lambda_{\min}(G)^{-1}\leq2/\gamma$,
\[
 \|L\|_2\leq\frac{2d\delta}{\gamma}.
\]
Using $C'=-CL$ now yields
\[
 J'=-L^{\mathsf T}J-JL+C^{\mathsf T}T'C,
 \qquad
 \|J'\|_2\leq\frac{6d\delta}{\gamma}.
\]
Integration over $s\in[0,1]$ proves
\eqref{eq:hankel_lanczos_stability}.  If both endpoint Hankel matrices are
bounded below by $\gamma I$, their convex combinations have the same lower
bound, and the preceding estimates improve by a factor of two.
\end{proof}

For measures on a fixed set of points in $[-1,1]$ with probability weights
$w_j$ and $\widetilde w_j$, one may take
$\delta\leq\sum_j|w_j-\widetilde w_j|$.  More generally, the mean-value theorem
gives $\delta\leq(2m+1)W_1(\mu,\nu)$, where $W_1$ is the Wasserstein distance
for cost $|x-y|$.  The estimate is a sufficient condition and can be
conservative because monomial Hankel matrices become poorly conditioned at
large depth.  No assertion of uniform stability as $m$ approaches the cyclic
dimension follows from it.  A statistic involving $\log b_n$ additionally
requires the relevant $b_n$ to be bounded away from zero, so exclusion of the
terminal part of a Krylov chain has a separate mathematical justification.

\section{Baseline paired radius calculations}\label{sec:numerics}

\subsection{Sampling design and estimators}

We diagonalize the even-parity block at the three sizes in
Table~\ref{tab:sampling}. For each independent pair of Gaussian coupling
vectors, the same directions are used at
\(\kappa=0,1,4,16,64,\infty\), and for both the Gaussian Hamiltonian
\(H_\kappa\) and its fixed-radius counterpart \(H^\circ_\kappa\).
There are 7,168 independent paired disorder draws and 86,016 block spectra
in total. Samples at different values of \(\kappa\), and the two ensembles
within a draw, are correlated by design. Uncertainty calculations preserve
these pairings.

\begin{table}[htbp]
\centering
\begin{tabular}{rrrrr}
\toprule
\(N\)&Block dimension \(D\)&Paired samples&\(d_2\)&\(d_4\)\\
\midrule
10&16&2,048&45&210\\
14&64&4,096&91&1,001\\
18&256&1,024&153&3,060\\
\bottomrule
\end{tabular}
\caption{Main exact-diagonalization ensembles. Each paired sample contains
six deformation values in each of the two coupling ensembles.}
\label{tab:sampling}
\end{table}

The spacing ratio uses the central half of each block by rank. The principal
spectral trace instead uses the fixed physical-energy filter
\[
 f(E)=\exp[-E^2/(2\sigma_f^2)],\qquad \sigma_f=0.5,
\]
in the ensemble-normalized energy units of Section~\ref{sec:model}.
We retain 161 time points: zero and a geometric grid from \(0.02\) to
\(1.6\sqrt{2\pi}D\). This endpoint defines a common plotting range in the ensemble-normalized energy units. Neither unfolding nor
sample-width division enters these filtered traces. Separately, unfiltered
normalized traces are saved at \(t=0.02,0.04,0.08,0.16,0.32\) to test
Theorem~\ref{thm:short-time}.

All spectral cumulants in this appendix use global disorder centering, so their
population target is \(Q_Y\), not the conditionally centered \(Q_R\).
The covariance, pseudocovariance, and fourth cumulant use
Theorem~\ref{thm:st-unbiased-cumulants}. The normalized summary is
\(q_4(t)=Q_Y(t,t)/C_Y(t,t)^2\). Its sample ratio, and the sample ratio defining
\(K_f^c\), retain ratio bias. Confidence intervals are pointwise 95\%
percentile intervals from 400 bootstrap resamples of complete disorder
draws, using the same resampling weights across each paired scan.
The intervals quantify sampling uncertainty at a specified time and do not
give simultaneous coverage of an entire curve. Fourth-order quantities
are consequently interpreted together with their covariance scale and
uncertainty, rather than by the sign of a noisy normalized point alone.

\subsection{The radial contribution at short times}

Figure~\ref{fig:short-time} tests the change in the leading power of time.
In the Gaussian ensemble, \(C_z(t)/t^4\) approaches the nonzero value
\(\Var(s_\kappa^2)/4\). For fixed radii the same ratio approaches zero.
Table~\ref{tab:small-time} gives a representative numerical comparison at
\(N=14,t=0.02\). Each exact Gaussian limit lies within its pointwise
interval. The much smaller fixed-radius values show directly the removal
of the leading radial term. At the quadratic endpoint the cubic trace
also vanishes for these sizes, allowing a higher-order onset than the
general \(O(t^6)\) bound. We do not fit a power law from these five points.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{figures/small_time_radial_scaling.pdf}
\caption{Unfiltered short-time covariance for the paired \(N=14\)
ensembles. The plotted quantity is \(C_z(t)/t^4\), with
\(z=D^{-1}\Tr_D e^{-itH}\). Horizontal reference values are the exact
Gaussian limits in \eqref{eq:short-second}; shaded bands are pointwise
95\% paired-bootstrap intervals. The fixed-radius curves tend to zero.
This test concerns the early-time Taylor expansion.}
\label{fig:short-time}
\end{figure}

\begin{table}[htbp]
\centering
\small
\begin{tabular}{rlll}
\toprule
\(\kappa\)&Gaussian estimate [95\% interval]&Exact limit&Fixed-radius estimate\\
\midrule
0&\(4.9826\,[4.7641,5.1640]\times10^{-4}\)&\(4.9950\times10^{-4}\)&\(1.7635\times10^{-8}\)\\
4&\(4.6810\,[4.4832,4.9068]\times10^{-3}\)&\(4.8688\times10^{-3}\)&\(7.1116\times10^{-9}\)\\
\(\infty\)&\(5.2829\,[5.0589,5.5399]\times10^{-3}\)&\(5.4945\times10^{-3}\)&\(8.8262\times10^{-13}\)\\
\bottomrule
\end{tabular}
\caption{Values of \(C_z(t)/t^4\) at \(N=14,t=0.02\), compared with the
exact Gaussian \(t\to0\) coefficient. The power of ten in the second column
applies to both the point estimate and the interval.}
\label{tab:small-time}
\end{table}

Independent Monte Carlo samples of 200,000 radius pairs at each size also
verify the exact variance formulas. For example, at \(N=14\),
\(\Var(\log R_2-\log R_4)=0.00605533\) from
\eqref{eq:eta-variance}, compared with 0.00608381 in this independent
sample. Figure~\ref{fig:radial-laws} in Appendix~\ref{app:numerical-checks}
shows these radial comparisons. This test uses only the coupling
distribution and requires no matrix diagonalization.

\subsection{Filtered spectral variance and fourth cumulants}

The fixed physical-energy window retains smooth spectral fluctuations at
\(t=0\), where \(Z_f(0)=\Tr_D f(H)\) is random. Their contribution is
substantial. At \(N=14,\kappa=4\), we obtain
\begin{align}
 \widehat K_{f,\mathrm G}^{c}(0)
 &=0.122817\quad [0.116969,0.128013],\nonumber\\
 \widehat K_{f,\circ}^{c}(0)
 &=0.003504\quad [0.003315,0.003718].
 \label{eq:numeric-filtered-contrast}
\end{align}
Thus changing the radius ensemble can strongly change a connected
quantity even when no local level correlations have been estimated.
The unfiltered identity at \(t=0\) would instead give zero variance.

Figure~\ref{fig:filtered-sff} compares the complete filtered curves and
their normalized fourth cumulants at \(N=14\). Fixing the two radii does
not uniformly reduce \(q_4\): in early-time portions of the
\(\kappa=4\) and quadratic-endpoint curves, its fixed-radius value is
larger. The second-order scale is strongly reduced, and the remaining
trace distribution is different. Consequently the numerical comparison
at equal nominal \(\kappa\) cannot be identified with subtraction of a
single nonnegative term in \eqref{eq:st-conditional-fourth-diagonal}.
The effective coupling enters the conditional cumulants. The additional
terms due to the random conditional mean enter the global cumulant
through \eqref{eq:st-random-mean-fourth}. Section~\ref{sec:conditional-results} evaluates these
conditional terms with a separate independent nested sample. The calculations
in this appendix supply the baseline comparison and the spectra used to check
Theorem~\ref{thm:directional-cubic}.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{figures/radial_sff_comparison.pdf}
\caption{Gaussian and fixed-radius ensembles at \(N=14\), with the fixed
physical filter \(\sigma_f=0.5\). The upper row gives connected form factors
normalized by \(\E\Tr_D f(H)^2\); the lower row gives
\(q_4=Q_Y/C_Y^2\), including the pseudocovariance subtraction in \(Q_Y\).
Shaded bands are pointwise 95\% paired-bootstrap intervals. The samples
are globally centered. Fixing radii changes both the second-order scale
and the normalized fourth cumulant.}
\label{fig:filtered-sff}
\end{figure}

\subsection{Local spectral comparison and endpoint calibration}

The central spacing ratios provide a complementary comparison
(Fig.~\ref{fig:spacing-ratios}). At \(N=14\), their Gaussian means at
\(\kappa=0,1,4,16,64,\infty\) are respectively
\[
 0.59940,\quad 0.59964,\quad 0.59333,\quad
 0.47041,\quad 0.40648,\quad 0.39278.
\]
Across the measured intermediate points and all three sizes, the largest
absolute difference between the two ensemble means is below
\(7\times10^{-4}\). This is a statement about this finite-size scan;
the convolution law does not impose such a small bound on an arbitrary
response curve.

At either pure endpoint, the two spectra differ only by a positive scalar,
so their spacing ratios coincide samplewise. The observed agreement
therefore checks scale invariance. The quadratic endpoint itself has
appreciable finite-size dependence:
\begin{align}
 N=10:\quad \langle r\rangle_\infty
 &=0.45272\quad[0.44614,0.45814],\nonumber\\
 N=18:\quad \langle r\rangle_\infty
 &=0.38437\quad[0.38068,0.38824].
 \label{eq:quadratic-finite-size-r}
\end{align}
In particular, a Poisson reference cannot replace the actual \(N=10\)
quadratic ensemble. The combination of strong early-time covariance
changes and small spacing-ratio changes illustrates the distinct
dependence of these observables on the coupling ensemble. It supplies
no thermodynamic phase boundary.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{figures/level_ratios.pdf}
\caption{Central-half spacing ratios for the paired ensembles at
\(N=10,14,18\), with pointwise 95\% bootstrap intervals. The Gaussian and
fixed-radius endpoint values agree samplewise. The horizontal line is the Poisson reference. Horizontal positions
enumerate the sampled couplings; the finite-size quadratic endpoint is
computed directly from the quadratic ensemble.}
\label{fig:spacing-ratios}
\end{figure}

\subsection{A conditional Gaussian control}

To test the statistical mechanism separately from the SYK dynamics,
let \(G\) be a proper complex Gaussian with \(\E|G|^2=1\), independent
of the two radii, and set
\begin{equation}
 \xi=\sqrt{C_R}\,G,\qquad
 C_R=w_4R_4^2+w_2R_2^2.
 \label{eq:synthetic-variance-mixture}
\end{equation}
Every conditional fourth cumulant is zero, while
\begin{equation}
 \frac{Q_\xi}{(\E|\xi|^2)^2}
 =2\Var(C_R)
 =4\left(\frac{w_4^2}{d_4}+\frac{w_2^2}{d_2}\right)>0.
 \label{eq:synthetic-mixture-excess}
\end{equation}
The whitened variable \(\xi/\sqrt{C_R}=G\) has zero fourth cumulant.
This is a direct instance of
Theorem~\ref{thm:st-conditional-decomposition}.

We simulate 2,000,000 such samples using \(d_2=45,d_4=210\).
At \(\kappa=4\), the exact normalized excess is 0.0788049 and the
estimate is 0.0782879, with block standard error 0.0015199. The
whitened estimate is \(-0.0007701\), with block standard error
0.0012620. The errors use 100 independent blocks of 20,000 samples.
Figure~\ref{fig:gaussian-control} records the full comparison. This
control validates the variance-mixture mechanism and the estimator;
it does not assume that the conditional SYK trace is Gaussian.

\begin{figure}[htbp]
\centering
\includegraphics[width=0.88\textwidth]{figures/heteroscedastic_control.pdf}
\caption{Independent synthetic control with conditionally proper complex
Gaussian amplitudes. The unconditional fourth excess follows
\eqref{eq:synthetic-mixture-excess}; dividing each amplitude by its known
conditional standard deviation gives the proper Gaussian reference.
The samples here are generated from \eqref{eq:synthetic-variance-mixture}
and are separate from the SYK samples. Error bars are 95\% normal
intervals based on the block standard errors.}
\label{fig:gaussian-control}
\end{figure}

The supplied programs generate the paired spectra, filtered traces
and resampling weights. Appendix~\ref{app:numerical-checks} gives the
algebraic checks and synthetic controls.

\section{Independent numerical checks}\label{app:numerical-checks}

The computational material separates deterministic identities, ensemble
estimation, and synthetic controls. The deterministic implementation checks
include the Majorana anticommutator, Hermiticity, parity, and the
antiunitary action at \(N=8,10,12,14\). The \(N=8\) calculation checks
symmetry only; the radial theorems and the main numerical ensembles use
\(N>8\).

For the explicit matrix tests, the Frobenius-norm discrepancy in
\(H_\kappa=s_\kappa H^\circ_{u_\kappa}\) is at most
\(1.81\times10^{-15}\). The occupation-state variance identity for
\(b_1^2\) agrees to absolute error \(7.22\times10^{-16}\). Every saved
main spectrum has the predicted normalized squared width within
\(4.00\times10^{-15}\). The quadratic full-space spectrum is also checked
against the subset sums of its single-particle energies at \(N=14\),
with maximum absolute discrepancy \(8.44\times10^{-15}\).

The projector-Haar participation formula is tested with 50,000 state draws
for an explicit rank-16 projection in dimension 64. Its predicted mean
IPR is 0.09044548; the empirical mean is 0.09043030 with standard error
0.00009563. Proper and improper complex Gaussians and a uniform phase on
the unit circle test the fourth cumulant estimator with known population
values. Simulations of the count laws $\operatorname{Poisson}(L)$ and
$1+\operatorname{Poisson}(L)$ check the mean squared deviations $L$
and $L+1$ in Section~\ref{subsec:st-spectral-measure}.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{figures/radial_laws.pdf}
\caption{Independent checks of the coupling-radius laws. Monte Carlo
points use 200,000 independent radius pairs at each size; curves or
reference values follow the exact width variance and trigamma formulas.
These draws are independent of the main diagonalization sample.}
\label{fig:radial-laws}
\end{figure}

These checks test algebra, normalization, and sampling formulas.
They do not constitute numerical tests of the complete charge-memory
curve or of all terms in the nested fourth-cumulant decomposition.
Machine-readable configuration and validation files record the random
streams, sample sizes, tolerances, and software versions. The original ensemble calculations used Python 3.12.14, NumPy 2.3.5, SciPy 1.17.0, and single-threaded BLAS. The supplement gives the environment and commands for regeneration.

\section{Coarse-grid crossover and finite-size drift}
\label{sec:directional-results}

This appendix compares the original coarse grid with the refined estimates of Section~\ref{sec:crossover-refinement} and quantifies the sensitivity to interpolation.

\subsection{Paired computation and operational crossings}
We compute independent disorder samples at $N=10,14,18,22$, with even-parity
block dimensions $16,64,256,1024$ and sample counts $2048,2048,512,128$,
respectively. These sizes have the same unitary symmetry class for the quartic
single-parity block. The deformation grid is
$\kappa\in\{0,2,4,8,12,16,24,32,48,64,96,128,\infty\}$.
Every sample uses the same two angular coupling directions and the same Gaussian
radii for both ensembles and the entire grid. We compute the adjacent-gap ratio
from the central $50\%$ of levels by rank, retaining only triples entirely
inside that window. The program records the spectra, radii and resampling counts. This scan uses disorder samples independent of the baseline experiment in Appendix~\ref{sec:numerics}.

Let $\bar r_N^\circ(\kappa)$ denote the directional-ensemble mean spacing ratio and define
\begin{equation}
 p_N(\kappa)=\frac{\bar r_N^\circ(0)-\bar r_N^\circ(\kappa)}
 {\bar r_N^\circ(0)-\bar r_N^\circ(\infty)}.
 \label{eq:directional-response}
\end{equation}
Both endpoints are measured at each finite $N$; in particular, the quadratic
endpoint is not replaced by the Poisson number. Positive rescaling leaves the
spacing ratio invariant, so the two ensembles have identical paired endpoint
ratios. The endpoint means and normalizing denominator are re-estimated in each
bootstrap replicate. We use 1000 resamples of complete paired samples. The
reported $95\%$ intervals are pointwise percentile intervals.
Because the endpoints vary with $N$, a relative threshold does not correspond
to the same absolute mean ratio at every size. We therefore also release the
crossing of the common raw threshold $\langle r\rangle=0.5$ as a normalization
sensitivity check; it is not used to replace the prespecified response
crossings.

An operational monotone curve is constructed by clipping the response to
$[0,1]$ and applying equal-weight isotonic regression to the interior grid,
with endpoints fixed at zero and one. Crossings at response levels
$q=0.25,0.5,0.75$ are obtained by linear interpolation in $\log\kappa$ between
finite positive grid points, with no extrapolation. This is a stated numerical
definition; it is not a proof of monotonicity. The largest adjustment to a
reported mean response was 0.0273. The minimum fraction of bootstrap replicates
with a bracketed crossing was 1.0000. Raw unprojected means are also released.
The operational logarithmic width is
\begin{equation}
 W_N=\log\frac{\kappa_{0.75,N}}{\kappa_{0.25,N}}.
 \label{eq:directional-width}
\end{equation}
The directional logarithmic widths are $0.951$, $1.166$, $1.338$, $1.335$ for $N=10,14,18,22$, respectively. They increase from the first to the third size. The final change is $-0.0033$ with interval $[-0.1365,0.1250]$, so subsequent sharpening is not resolved.
All crossing intervals are conditional on the stated interpolation rule; a
separate released table compares PCHIP and coarsened-grid crossings. For example, at $N=10$, the operational width is $0.95081$ with sampling interval $[0.908,0.998]$, whereas PCHIP gives $0.88355$ and the coarsened grid gives $1.23901$. This sensitivity is separate from the quoted sampling interval.

\begin{table}[htbp]
\centering\small
\begin{tabular}{rcccc}\hline
$N$ & $\kappa_{0.25}$ & $\kappa_{0.5}$ & $\kappa_{0.75}$ & $W_N$\\\hline
10 & \shortstack{5.49\\{}[5.14, 5.87]} & \shortstack{8.52\\{}[8.05, 9.01]} & \shortstack{14.20\\{}[13.50, 14.93]} & \shortstack{0.951\\{}[0.908, 0.998]} \\
14 & \shortstack{7.05\\{}[6.82, 7.29]} & \shortstack{11.86\\{}[11.58, 12.15]} & \shortstack{22.63\\{}[22.02, 23.23]} & \shortstack{1.166\\{}[1.136, 1.196]} \\
18 & \shortstack{11.90\\{}[11.54, 12.30]} & \shortstack{20.68\\{}[19.90, 21.53]} & \shortstack{45.37\\{}[42.75, 48.05]} & \shortstack{1.338\\{}[1.285, 1.391]} \\
22 & \shortstack{17.64\\{}[17.10, 18.19]} & \shortstack{29.54\\{}[28.11, 31.11]} & \shortstack{67.01\\{}[58.37, 76.74]} & \shortstack{1.335\\{}[1.206, 1.453]} \\
\hline\end{tabular}
\caption{Fixed-radius directional crossings and logarithmic widths. Brackets
give pointwise $95\%$ paired-bootstrap intervals, including uncertainty in the
measured finite-size endpoints. These are definitions of finite-size response
crossings, not transition points.}
\label{tab:directional-crossings}
\end{table}

\begin{figure}[htbp]
\centering\includegraphics[width=\textwidth]{figures/scaling_directional_curves.pdf}
\caption{Original paired spacing curves. Solid curves use fixed radii and dashed
curves use Gaussian radii. Left: raw mean ratios, with pointwise intervals for
the directional ensemble. Right: response normalized by measured finite-size
endpoints and projected monotonically using the stated procedure.}
\label{fig:directional-curves}
\end{figure}
\begin{figure}[htbp]
\centering\includegraphics[width=\textwidth]{figures/scaling_crossing_drift.pdf}
\caption{Finite-size drift of the three operational crossings, their
logarithmic width, and the ratio of radial log-coupling spread to the directional
width. Both ensembles use the same physical rank window and paired disorder.}
\label{fig:directional-drift}
\end{figure}

For a compact description of the drift, we regress the four measured
$\log\kappa_{0.5,N}$ against $\log N$ and repeat the regression on the smallest
and largest three sizes. This regression is a finite-range summary; neither a
power-law ansatz for the asymptotic crossover nor a critical exponent follows
from four sizes. The released table additionally gives adjacent-size local
slopes. Variation with size selection and response threshold is part of the
uncertainty in any proposed extrapolation.
The directional slope changes from $1.611$ using all four sizes to $2.028$ using the largest three. The common raw-ratio threshold $0.5$ gives crossings $11.31, 11.49, 18.92, 27.64$ at $N=10,14,18,22$, respectively. For the first two sizes, these compare with response-median crossings $8.52$ and $11.86$. Endpoint normalization therefore matters to the smallest-size drift. Detailed drift and interpolation-resolution tables appear in Appendix~\ref{app:directional-resolution}.

\subsection{Radial spread relative to the directional width}
Theorem~\ref{thm:radial-convolution} applies directly to this spacing statistic:
the Gaussian curve is the directional curve convolved in $x=\log\kappa$.
The endpoint means agree, so the same relation holds for the exactly normalized
response. The radial variable obeys $e^{2\eta}\sim F(d_2,d_4)$, with mean
$m_\eta$ and variance $v_\eta$ given by
Eqs.~\eqref{eq:eta-mean}--\eqref{eq:eta-variance}. Set
$\sigma_\eta=\sqrt{v_\eta}=O(N^{-1})$; meanwhile $m_\eta=O(N^{-2})$.

\paragraph{Width and crossing control.}
Write $P_N(x)=p_N(e^x)=F_N((x-\xi_N)/W_N)$ and suppose that
$\|F_N'\|_\infty\leq L_1$ and $\|F_N''\|_\infty\leq L_2$,
with constants $L_1,L_2$ uniform in $N$ for any large-$N$ conclusion.
The curvature bound~\eqref{eq:radial-curvature-bound} and a mean-value estimate
for the shift by $m_\eta$ imply
\begin{equation}
 \left\|\mathbb E_\eta P_N(\,\cdot+\eta)-P_N\right\|_\infty
 \leq \frac{L_1|m_\eta|}{W_N}+\frac{L_2v_\eta}{2W_N^2}.
 \label{eq:directional-width-bound}
\end{equation}
Consequently $\sigma_\eta/W_N$ controls centered radial smoothing under the
stated derivative assumptions. A width of order one makes this effect small
at large $N$; a width of order $N^{-1}$ can retain order-one smoothing. The
finite numerical grid does not verify uniform derivative bounds, and the four
available sizes do not determine the asymptotic width law.
In the present data the relative radial spread decreases from $0.123$ at
$N=10$ to $0.0355$ at $N=22$, while the directional width remains of order one.

If $P_N'(x)\geq m>0$ on an interval containing both $q$-crossings and the
uniform convolution error there is at most $\epsilon$, the mean-value theorem
also gives
\begin{equation}
 |\log\kappa_{q,G}-\log\kappa_{q,\circ}|\leq\epsilon/m.
 \label{eq:directional-crossing-bound}
\end{equation}
These sufficient conditions connect a controlled smoothing error to crossing
drift without assigning a transition or critical exponent to either curve.

We integrate the exact radial-ratio law independently of the angular data using
32768 midpoint quantiles of $F(d_2,d_4)$, and compare against 8192 quantiles.
The maximum resulting change in a predicted ratio is $7.74\times10^{-8}$. Interpolation of
the directional curve in log coupling is an additional approximation. We
compare linear interpolation, shape-preserving cubic interpolation (PCHIP),
and a coarsened grid, restricting quantitative comparison to
$4\leq\kappa\leq96$ to reduce sensitivity to the auxiliary endpoint extensions.
The radial shift has unbounded support, so this restriction does not remove
tail dependence on those extensions; for example, at $N=10$, $\kappa=96$,
$\Pr(96e^\eta>128)=0.00378$.
The interpolation-method spread is a sensitivity diagnostic, not a proven
discretization bound. In particular, interpolating a single realization across
this grid need not resolve its fine spectral motion; the shifts therefore serve only as an interpolation diagnostic.

\begin{figure}[htbp]
\centering\includegraphics[width=.96\textwidth]{figures/scaling_radial_convolution.pdf}
\caption{Direct paired changes in the spacing statistic compared with the
independently integrated radial convolution and interpolation sensitivities.
Error bars are pointwise $95\%$ bootstrap intervals.}
\label{fig:directional-radial-convolution}
\end{figure}
Of the 36 interior pointwise intervals for the direct estimate minus the
linear-convolution prediction, 16 contain zero. The linear interpolant therefore
does not resolve the small convolution correction quantitatively on this grid.
In particular, its knots introduce slope discontinuities, which can create an
artificial contribution of order $\sigma_\eta$ where a smooth curve has a
centered correction of order $\sigma_\eta^2$. The substantial linear--PCHIP
and grid-coarsening sensitivities identify insufficient directional
interpolation resolution. The count of intervals is descriptive. Direct sampling in Section~\ref{sec:crossover-refinement} eliminates the interpolation step at ten size--coupling pairs.

\section{Directional drift and interpolation resolution}\label{app:directional-resolution}

These tables document size-selection and interpolation sensitivity for the calculations in Section~\ref{sec:directional-results}. The bootstrap intervals quantify disorder sampling under the declared extraction rule. Neither the fit-range variation nor the interpolation-method spread is included as a probabilistic error bar.

The small quadrature refinement difference controls only the integration of the chosen interpolant. It does not measure the overall error of the radial-convolution prediction. At a piecewise-linear knot, unequal one-sided slopes generate a local term proportional to $\mathbb E|\eta|=O(\sigma_\eta)$; a smooth mean curve instead has centered smoothing of order $\sigma_\eta^2$ under the stated curvature assumption. Refining radial quadrature cannot remove this angular-interpolation artifact. The nonzero Gaussian-ratio tails also retain some dependence on endpoint extensions.

 For example, at $N=10$, the operational width is $0.95081$ with sampling interval $[0.908,0.998]$, whereas PCHIP gives $0.88355$ and the coarsened grid gives $1.23901$. This sensitivity is separate from the quoted sampling interval.

\begin{table}[htbp]
\centering
\begin{tabular}{rcc}\hline
Sizes & Descriptive log--log slope & Pointwise $95\%$ interval\\\hline
10,14,18,22 & 1.611 & [1.518, 1.696] \\
10,14,18 & 1.479 & [1.352, 1.598] \\
14,18,22 & 2.028 & [1.905, 2.149] \\
\hline\end{tabular}
\caption{Sensitivity of the directional median-crossing drift summary to the
size range. These slopes are not identified with critical exponents.}
\label{tab:directional-drift-slopes}
\end{table}

\begin{table}[htbp]
\centering\small
\begin{tabular}{rccccc}\hline
$N$ & $\sigma_\eta$ & $\sigma_\eta/W_N$ & $\max|\Delta_{\rm pred}|$
 & Linear--PCHIP & Median CI half-width\\\hline
10 & 0.1173 & 0.1233 & 2.52e-03 & 1.95e-03 & 2.61e-04 \\
14 & 0.0778 & 0.0668 & 2.01e-03 & 1.64e-03 & 2.86e-04 \\
18 & 0.0588 & 0.0439 & 1.35e-03 & 1.13e-03 & 5.44e-04 \\
22 & 0.0474 & 0.0355 & 1.10e-03 & 8.84e-04 & 9.15e-04 \\
\hline\end{tabular}
\caption{Radial convolution compared with its finite-grid and sampling
resolution. Maxima and median interval widths use the interior grid. The last
column concerns the directly sampled Gaussian-minus-directional mean ratio.}
\label{tab:directional-radial-resolution}
\end{table}

\section{Nonresonant expansion of the elastic weight}
\label{app:charge-perturbation}

The occupation identity in
\eqref{eq:charge-occupation-dispersion} admits a direct perturbative
interpretation for a fixed quadratic spectrum. Let
$B^\circ|n\rangle=b_n|n\rangle$ in the chosen parity block and write
$q_a(n)=\langle n|Q_a|n\rangle\in\{-1,1\}$. The overall normalization of
$H^\circ_\kappa$ does not affect its eigenvectors.

\begin{proposition}[Fixed-sample elastic deficit]
\label{prop:charge-perturbative}
Suppose $B^\circ$ has simple spectrum in the block, and fix $A^\circ$.
As $\kappa\to\infty$,
\begin{equation}
 1-p_\infty
 =\frac{1}{mD\kappa^2}
 \sum_{n\ne l}
 \frac{|A^\circ_{ln}|^2}
      {(b_n-b_l)^2}
 \sum_{a=1}^{m}[q_a(n)-q_a(l)]^2
 +O(\kappa^{-3}).
 \label{eq:charge-nonresonant}
\end{equation}
The sum uses ordered pairs. The coefficient of each matrix element is
four times the occupation Hamming distance. The remainder is a
fixed-sample statement and may depend on the smallest gap of $B^\circ$.
\end{proposition}
\begin{proof}
Put $\epsilon=1/\kappa$ and apply the nondegenerate eigenvector expansion
to $B^\circ+\epsilon A^\circ$. Since every $Q_a$ is diagonal in this
basis, its expectation in the eigenvector continued from $|n\rangle$ is
\[
 \langle Q_a\rangle_n
 =q_a(n)+\epsilon^2\sum_{l\ne n}
 \frac{|A^\circ_{ln}|^2[q_a(l)-q_a(n)]}{(b_n-b_l)^2}
 +O(\epsilon^3).
\]
The first-order off-diagonal eigenvector correction contributes only at
second order to this expectation. Normalization supplies the term
proportional to $-q_a(n)$. Using
$2q_a(n)[q_a(l)-q_a(n)]=-[q_a(l)-q_a(n)]^2$, then summing
$1-\langle Q_a\rangle_n^2$ over $n,a$, proves
\eqref{eq:charge-nonresonant}. Finite-dimensional analytic perturbation
applies in a neighborhood of zero because all unperturbed eigenvalues
are separated.
\end{proof}

This expansion weights occupation-changing quartic matrix elements by
the inverse square of their quadratic detuning. A small quadratic gap
can therefore make a fixed-sample coefficient large. Averaging
\eqref{eq:charge-nonresonant} over a random quadratic spectrum requires
separate control of these denominators and of resonant samples. The
proposition does not justify an inverse-square law for the
disorder-averaged elastic deficit.

For a separate $N=10$ example, order the quadratic mode magnitudes
increasingly and assign the sign of the Pfaffian to the first mode,
with the other four positive. We use the independent quartic draw
in this frame. The smallest quadratic block gap is $0.0199263$ and
the coefficient of $\kappa^{-2}$ in \eqref{eq:charge-nonresonant}
is $36.8538$. Direct spectral dephasing gives
\begin{center}
\begin{tabular}{rrrrr}
\toprule
$\kappa$ & $366.863$ & $733.726$ & $1467.453$ & $2934.906$\\
$\kappa^2(1-p_\infty)$ & $34.5062$ & $35.6280$ & $36.2271$ & $36.5369$\\
\bottomrule
\end{tabular}
\end{center}
Here $\|A^\circ\|/(\kappa\min_{n\ne l}|b_n-b_l|)$ decreases from
$1/4$ to $1/32$. The supplement records the five signed frequencies
used here. The code regenerates the quartic draw with seed $2026111879$
and sample index $190001$.

\printbibliography[heading=bibintoc,title={References}]

\end{document}